\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage[a4paper,textwidth=158mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{ink}{RGB}{13,71,89}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Spectral height inequalities in arbitrary rank},
 pdfauthor={Wenxuan Chen},
 pdfsubject={Number theory},
 pdfkeywords={spectral heights, semistability, filtered vector spaces, successive minima, prime products}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\diag}{diag}
\newcommand{\upstream}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/#1/paper.pdf}{\emph{#2}}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\LARGE\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip9pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip10pt}
\renewcommand{\l@section}{\@tocline{1}{4pt}{1pc}{}{}}
\makeatother
\title{Spectral height inequalities in arbitrary rank}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{16 December 2026}
\begin{document}
\begin{abstract}
\normalsize
We extend the independent orders inequality of OpenAI from the projective
line to filtrations of a vector space of arbitrary finite rank over a
totally imaginary Galois number field. The spectral height bound holds
for every compatible choice of Hermitian metrics if and only if the
weighted filtrations are semistable. We also prove a volume comparison
for filtered jets with arbitrary semistable blocks in place of binary
symmetric powers. The proof uses the product formula,
local jet rules and calibration of OpenAI. Its main step controls the
successive minima of lattices whose local conditions move through
intervals of primes. As an application, fix \(m\ge 3\) and let \(A_i\)
be the product of the primes in \((iX,(i+1)X]\), for \(1\le i\le m\).
All \(m-1\) successive minima of the lattice of integer relations
among the \(A_i\) are \(\exp((1/(m-1)+o(1))X)\) as \(X\to\infty\).
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}

For a real number \(X>1\), form the products of the primes in the four
intervals \((X,2X], (2X,3X], (3X,4X]\) and \((4X,5X]\). Each product
has size \(\exp(X+o(X))\). A counting argument gives a nonzero integer
relation with coefficients of size at most \(\exp(X/3+o(X))\).
The determinant of
the lattice of relations controls the product of its three successive
minima. A lower bound for the first minimum requires control of
directions that can change with \(X\).

\begin{theorem}\label{thm:primes}
Fix \(m\ge3\) and put
\[
 A_i(X)=\prod_{iX<p\le(i+1)X}p\quad (1\le i\le m),\qquad
 L(X)=\left\{c\in\Z^m:\sum_{i=1}^m c_i A_i(X)=0\right\}.
\]
The products are over rational primes. Let \(\lambda_j(X)\) be
the least \(T\) for which \(L(X)\) contains \(j\) linearly
independent vectors of maximum norm at most \(T\). Then
\[
         \lim_{X\to\infty}\frac{\log\lambda_j(X)}{X}
                          =\frac1{m-1}\qquad(1\le j\le m-1).
\]
\end{theorem}

We obtain the lower bound by applying a spectral height inequality
to one line and \(m\) hyperplanes in dimension \(m-1\). We keep
the hyperplanes fixed. The line records the particular relation
being tested. A prime in the \(i\)th interval contributes when the
line reduces into the \(i\)th hyperplane. Repeating the line in a
short interval of high frequencies amplifies this contribution.
The height bound then accounts for the size of the relation.
Section~\ref{app:section} gives the argument, including a uniform
estimate for the sum of the logarithms of \(m\) greatest common
divisors.

\subsection{The main result}
OpenAI's independent orders theorem \cite[Theorem~10.2]{ASH}
allows the point of the projective line and its order of approximation
to vary with both the embedding and the frequency interval.
The balance condition there bounds the fraction of the total mass
carried by any one line by \(1/2\). Theorem~\ref{thm:main} allows
a decreasing sequence of subspaces of \(E^r\) at each embedding and
frequency, together with a weighted flag at each of finitely many
finite places. It bounds the total local gain, computed from the
actual lengths of the local images, by a sum of subspace heights and
an explicit quadratic expression in the centered orders.

There is a precise criterion for this bound to hold for all metrics
at infinity. The mass of every nonzero subspace divided by its dimension
must be at most the corresponding quotient for \(E^r\).
For instance, if the data consist of lines only and the finite flags
have weight zero, a \(k\)-dimensional subspace can carry at most
\(k/r\) of the total mass. This is the semistability condition for
weighted filtrations familiar from Diophantine approximation
\cite{EF,FW}. The new assertion is its sufficiency for the spectral
bound with local contacts between different frequencies. Its necessity
follows by contracting a subspace at infinity.

The volume comparison of \cite[Theorem~8.4]{ASH} already treats
blocks of unbounded dimension. Under \cite[Definition~8.3]{ASH},
each nonscalar block comes from a symmetric power of a space of
dimension two. For example, the three orders in a block of rank
three must be \(b+2a,b+a,b\). In \(E^3\) consider four equally
weighted intervals, each carrying one layer, with respective lines
\[
        E e_1,\quad E e_2,\quad E e_3,\quad E(e_1+e_2+e_3).
\]
A line carries at most a quarter of the mass and a plane at most
half. The data are strictly stable, while the order list
\((1,0,0)\) lies outside the preceding prescription.
Theorem~\ref{thm:volume} and Theorem~\ref{thm:rows} together allow
every block in the volume comparison to carry arbitrary semistable
filtrations. We retain the packet and triangularization hypotheses
of that comparison.

\subsection{The moving lattices}
In the parametric subspace theorem, successive minima of a twisted
height are governed by the slopes of a filtration
\cite[Theorem~16.1]{EF}. In our setting the places at which the
lattice changes include primes \(p\) with \(S/p\) in a fixed
interval. Both the set of primes and the subspace giving a shortest
row can vary with the scale \(S\). A covolume calculation on fixed
subspaces leaves open the possibility of an exceptional short row
pointing in a new direction at each scale.

To compare rows from different lattices, we group their directions
by the threshold on their logarithmic lengths. At each threshold
take the smallest fixed space containing the corresponding rows
outside a set of indices of upper Banach density zero. This gives
a single flag. Varying the heights of the windows along this flag
and applying the product formula gives a lower bound on the
\emph{sum} of the thresholds, with multiplicity. The opposite
bound follows from Minkowski's second theorem. This is the step
that permits different directions to be detected on disjoint sets
of scales. The resulting statement about successive minima,
Theorem~\ref{thm:rows}, allows exceptional indices. The spectral
bound itself has no such exception. We use it afresh for each
\(X\) in Theorem~\ref{thm:primes}.

\subsection{Inputs and proof}
We use the December 14 versions of \cite{ASH,EMW} throughout.
In particular the product formula, the arithmetic jet rules and
the calibration theorems of \cite[\S\S5--7]{ASH} are external
inputs. The proof does not assume a volume or height comparison in
arbitrary rank. We give the local identities in
Section~\ref{loc:section}. Sections~\ref{ap:section}--\ref{rec:section}
prove a recovery result for a finite alphabet. The readings may vary
from one frequency band to the next, and each pair of letters can be
separated on its own set of bands. Section~\ref{mn:section} uses this
result to compare the thresholds. Section~\ref{vol:section} then
proves the volume comparison. Sections~\ref{pk:section}
and~\ref{tr:section} construct the requisite packets and transfer
the comparison to the original space. The local volume and the
archimedean terms acquire the same factor
\(\binom{n+r}{r+1}\) on the \(n\)th symmetric power.

\section{The spectral height bound}\label{sec:statement}
\subsection{Filtrations and mass}
Let \(E/\Q\) be a finite totally imaginary Galois extension,
\(\mathcal G=\Gal(E/\Q)\), \(e=[E:\Q]\) and \(V=E^r\) a row space,
\(r\ge1\). Write \(\OO=\OO_E\). Unless otherwise indicated \(v\) runs
over the finite places of \(E\). For \(v\mid p\) use
\[
 n_v=[E_v:\Q_p]/e,\qquad
 \nu_v=-\log|\cdot|_v,\qquad \nu_v(p)=\log p,\qquad
 \delta_v=\nu_v(\mathfrak D_{E_v/\Q_p}),
\]
where \(\mathfrak D\) denotes the different. All logarithms are natural.

A slot is a pair \(s=(g,u)\in\mathcal G\times(0,\infty)\).
For functions on this space put
\[
 R(f)=\int f\,dR=\sum_{g\in\mathcal G}\int_0^\infty f(g,u)\,\frac{du}{u^2},
 \qquad B(f)=\sum_{g\in\mathcal G}\int_0^\infty f(g,u)\,\frac{du}{u}.
\]
At each slot choose a decreasing filtration by \(E\)-subspaces
\(V\supseteq V_{s,1}\supseteq V_{s,2}\supseteq\cdots\), eventually
zero. These filtrations are constant on the pieces of a common finite
interval partition and vanish off a compact subinterval of \((0,\infty)\).
Values at endpoints play no role. Repetitions are allowed.
The orders and their centered values are
\[
 q_{s,i}=\#\{j\ge1:\dim V_{s,j}\ge i\},\quad
 \mu_s=\frac1r\sum_{i=1}^r q_{s,i},\quad
 a_{s,i}=q_{s,i}-\mu_s,\quad a_s=(a_{s,1},\ldots,a_{s,r}).
\]
For each piece take a row basis \(X_{s,1},\ldots,X_{s,r}\) of
determinant one whose first \(\dim V_{s,j}\) rows span \(V_{s,j}\).
These are the rows \emph{before} applying \(g\). The space tested
at the place \(v\) is \(gV_{s,j}\), whereas the space used to compute
mass is \(V_{s,j}\).

At each \(v\) choose a complete flag \(0=H_{v,0}<\cdots<H_{v,r}=V\)
over \(E\), with \(\dim H_{v,i}=i\), and nonincreasing real weights
\(w_{v,1},\dots,w_{v,r}\) with sum zero. Only finitely many places
carry nonzero weights. An adapted basis \(F_v\) may be chosen over
\(E\) and unimodular at all places above \(p\) by weak approximation.
For an \(E\)-subspace \(Z\) put
\begin{align}
 \mathcal M(Z)
 &=\frac1e\int\sum_{j\ge1}\dim(Z\cap V_{s,j})\,dR(s)\notag\\
 &\quad+\sum_v n_v\sum_i w_{v,i}
    \bigl(\dim(Z\cap H_{v,i})-\dim(Z\cap H_{v,i-1})\bigr), \label{eq:mass}\\
 \Delta&=\frac{\mathcal M(V)}r=\frac{R(\mu)}e .\notag
\end{align}
We call the data \emph{semistable} if
\begin{equation}\label{eq:ss}
                   \mathcal M(Z)\le \Delta\dim Z
                   \quad\text{for every }Z\le V .
\end{equation}

\subsection{Heights and local gains}
Fix a Hermitian metric at each embedding of \(E\) in \(\C\), with
conjugate metrics at conjugate embeddings. For a basis of an
\(E\)-subspace \(U\), let \(x\) be its exterior product and put
\[
 H(U)=\frac1e\sum_{\iota:E\hookrightarrow\C}\log\|\iota x\|_\iota
            -\sum_v n_v\min_I \nu_v(x_I),\qquad H(0)=0 .
\]
Here the first norm is induced on the exterior power and \(x_I\)
are the Pl\"ucker coordinates. The product formula makes \(H(U)\)
independent of the basis. Set
\begin{align}
 \mathcal H_s&=\sum_{j\ge1}H(V_{s,j})-\mu_s H(V),
 &S_v&=\sum_i w_{v,i}\bigl(H(H_{v,i})-H(H_{v,i-1})\bigr),\notag\\
 \Phi&=\frac1e\int\mathcal H_s\,dR(s)+\sum_v n_v S_v . \label{eq:phi}
\end{align}

At \(v\mid p\) use the local volume \(D_v\) of
\cite[Definition~6.17]{ASH}, with rows \(X_{s,i}\), orders \(q_{s,i}\)
and flag basis \(F_v\) with weights \(w_{v,i}\). Its computation and
normalization are given in Section~\ref{loc:section}.
Write \(U_v\) for the integral against \(dR\) of the sum, over the layers at
each slot \(s=(g,u)\), of the minimum valuation of the maximal minors of
the corresponding prefix of \(gX_s\). Thus
\(\mathfrak d_v=D_v-U_v\) is the volume after saturating the layers.
Let \(C_v\) be the scalar contact form \eqref{loc:contacts}. Define
\begin{equation}\label{eq:gain}
 G_v=\frac1e\left(\mathfrak d_v-rC_v(\mu)
                   -\frac{\delta_v}{2}R(\|a\|^2)\right),
 \qquad \|a_s\|^2=\sum_i a_{s,i}^2 .
\end{equation}
All three terms vanish away from a finite set. Indeed for large
unramified \(p\) the representatives are integral and unimodular,
no two frequencies in the support have ratio a nontrivial power of
\(p\), and distinct labels at a common frequency have zero contact.

\subsection{The archimedean form}
The construction below fixes the convention for every cross term.
Join the labels \(g\) and \(cg\) for each complex conjugation \(c\)
of \(E\). A side of a component consists of the labels reached from
one of its vertices by paths of even length. The two sides may coincide.
Choose a nonnegative, compactly supported real step function \(b\) on
the slots such that
\[
 b_s\ge\max_i|a_{s,i}|,\qquad
 b_{g}(u)=b_{g'}(u)\quad\text{if \(g,g'\) belong to the same side}.
\]
Refine to a finite common partition including the support of \(b\);
write \(s=(g,I)\) also for a piece. Partition the pieces into classes
subject to the following conditions.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Each piece on which \(a_s=0\) is a class by itself.
\item The pieces of each remaining class lie in one component and
their filtrations admit a common complete flag refining all of them.
Use the same adapted basis on these pieces.
\item If a class \(\mathcal B\) uses more than one label, the vector
\(a_g(u)\mathbf{1}_{\{(g,u)\in\mathcal B\}}\) is independent of \(g\)
on each side of that component, at each \(u\).
\end{enumerate}
One can always take singleton classes and the common envelope
\(b_g(u)=\max_{g',i}|a_{g',i}(u)|\).

For a piece \(s=(g,I)\) let its reciprocal interval be
\(D_s=[l_s,h_s]\), of length \(m_s\). Write \(F(t)=t\log t\),
\(F(0)=0\). With \(\gamma\) Euler's constant, set
\[
 \alpha_s=\tfrac12\bigl((1-\gamma-\log(2\pi\exp(1)))m_s+
              F(h_s)-F(l_s)-F(m_s)\bigr).
\]
For each embedding \(\iota\), let \(c_\iota\) satisfy
\(\iota c_\iota=\overline\iota\). For distinct pieces
\(s=(g,I), z=(g',I')\) put
\[
 \kappa_{sz}=\frac1{2e}\sum_{\iota}\int_{D_s}\int_{D_z}
   \left(\frac{\mathbf{1}_{g=g'}}{|x-y|}
         +\frac{\mathbf{1}_{g=c_\iota g'}}{x+y}\right)dy\,dx .
\]
Terms with zero indicator are omitted. For equal labels, disjoint
interiors ensure integrability even at a shared endpoint.
Thus \(A_\Gamma(f)=\sum_s\alpha_sf_s^2-\sum_{\{s,z\}}\kappa_{sz}f_sf_z\)
is the scalar form of \cite[\S\S5.1, 8.1]{ASH}.
Write \(s\sim z\) for pieces in the same class and \(d_s=a_s/b_s\)
when \(b_s>0\), with \(d_s=0\) otherwise. All pairs are unordered
and consist of distinct pieces. Our form is
\begin{equation}\label{eq:arch}
\begin{split}
 \mathcal A_{*,b}(a)
   ={}&\sum_s\alpha_s\|a_s\|^2
       -\sum_{\{s,z\}:s\sim z}\kappa_{sz}\langle a_s,a_z\rangle\\
     &+\frac12\sum_{\{s,z\}:s\not\sim z}
              \kappa_{sz}b_sb_z\bigl(\|d_s\|^2+\|d_z\|^2\bigr).
\end{split}
\end{equation}
A zero centered order can still contribute to the last sum through
its envelope. Subdivision preserves the form if marked subpieces
inherit their class, by the subdivision identity of \cite[\S5.1]{ASH}.

\subsection{The criterion}
\begin{theorem}\label{thm:main}
For the data above the following assertions are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item The filtrations and the weighted flags are semistable.
\item For every permitted choice of classes and envelope and every
conjugation-compatible system of Hermitian metrics,
\begin{equation}\label{eq:main}
                e\sum_v n_v G_v\ \le\ e\Phi+\mathcal A_{*,b}(a).
\end{equation}
\item For one fixed permitted choice of classes and envelope,
\eqref{eq:main} holds for every conjugation-compatible system of
Hermitian metrics of determinant one.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of necessity]
It suffices to show that (iii) implies (i). Suppose \(Z\le V\)
violates \eqref{eq:ss}. Starting with the usual metrics, multiply
lengths on \(\iota Z\) by \(\exp(-t)\) and keep the orthogonal
complement unchanged at every embedding. For any fixed subspace \(U\),
\[
                  H_t(U)=-t\dim(U\cap Z)+O_U(1)
                       \qquad(t\to\infty).
\]
Indeed, extend a basis of \(U\cap Z\) to one of \(U\). The remaining
vectors project to independent vectors in the orthogonal complement.
Expanding the exterior product gives the formula, with the finite
terms unchanged. Substituting in \eqref{eq:phi} yields
\[
             \Phi_t=t\bigl(\Delta\dim Z-\mathcal M(Z)\bigr)+O(1)
                      \longrightarrow-\infty .
\]
Uniform rescaling at each embedding restores determinant one without
changing \(\Phi_t\), since \(\sum_i w_{v,i}=0\) and the layer heights
are centered. All other terms in \eqref{eq:main} are independent of
the metrics, a contradiction.
\end{proof}

The implication (ii) to (iii) is immediate. Section~\ref{tr:section}
will complete the proof of (i) to (ii).

\section{Local volumes and symmetric powers}\label{loc:section}

At a fixed place \(v\mid p\) we need two facts about the local
volume. First, the passage to \(\Sym^n V\) multiplies the contribution
of the centered orders by a single index \(J_n\), even when several
rows have positive order at the same slot. Second, the normalization
of \(G_v\) absorbs the change of the different when the coefficient
field is enlarged. We prove both facts at the level of individual
layers, using the rings and evaluations of \cite[\S\S 6.2, 6.6]{ASH}.

\subsection{Layers and changes of representatives}

Fix \(\iota_v:E\hookrightarrow\C_p\) inducing \(v\), and use the
additive valuation \(\nu_v(p)=\log p\) also on \(\C_p\). Let
\(A_{\mathrm{inf}}=W(\OO_{\C_p^\flat})\) be the Witt ring of the
valuation ring of the tilt, with Witt Frobenius \(\varphi\) and
Fontaine map \(\theta\). Write \(S_E=A_{\mathrm{inf}}\otimes_\Z\OO_E\).
For \(1\le u<p\), group the original slots \(s=(g,p^k u)\) by
their common \(u\). Write \(\tau=(g,k)\) for the resulting index and
use a subscript \(\tau\) for the data at \(s\). The evaluation
\[
 \theta_\tau:S_E\longrightarrow\OO_{\C_p},\qquad
 x\otimes y\longmapsto \theta(\varphi^k x)\,\iota_v g(y)
\]
is onto and its kernel has a regular generator \(\xi_\tau\).
For distinct indices the contact
\[
 c_{\tau\tau'}=p^{-k}\nu_v\bigl(\theta_\tau(\xi_{\tau'})\bigr)
\]
is finite and symmetric by \cite[\S 6.2]{ASH}. With unordered
pairs of distinct indices we thus have
\begin{equation}\label{loc:contacts}
 C_v(f)=\int_1^p\sum_{\{\tau,\tau'\}}
              f_\tau f_{\tau'}c_{\tau\tau'}\,\frac{du}{u^2}.
\end{equation}
The support condition makes the sum finite. In particular there is
no term pairing two layers at the same index.

Let \(X_s\) be the matrix with rows \(X_{s,i}\) and let \(F_v\)
be the flag basis, invertible over \(\OO_E\otimes_\Z\Z_p\).
Initially take \(d_i=uw_{v,i}\) in \((\log p)\Q\). For \(d\ge0\)
in this group let \(T_d\) be a Teichm\"uller lift of an element of
tilt valuation \(d\), with \(T_0=1\), and put \(T_{-d}=T_d^{-1}\).
The products \(T_dT_{d'}\) and \(T_{d+d'}\) differ by an integral
unit. We take the shifted basis matrices over the localization
of \(S_E\) at all nonzero Teichm\"uller brackets. It maps to every
\(S_E[1/p]/(\xi_\tau^M)\), while the free input coordinates
always range over \(S_E\). The initial columns have basis
\[
       B_0=F_v^{-1}\diag_i(T_{d_i}).
\]
Thus a column is \(B_0c\), with \(c\) ranging over \(S_E^r\).
The entries of the rows and the flag matrix act in the second
tensor factor, before evaluation by \(g\).

For clarity, the following computation of \(D_v\) uses
\cite[Definition 6.17, Lemma 6.18(a) and \S 9.1]{ASH}. Row \(i\) at
\(\tau\) requests the layers \(0,\ldots,q_{\tau,i}-1\), in that
order. Layers on different rows or at different indices can be
interleaved. On the kernel of the previous requests, layer \(j\)
has value
\[
          \theta_\tau\bigl(\xi_\tau^{-j}X_{\tau,i}B_0c\bigr).
\]
The notation denotes division of an output known to vanish modulo
\(\xi_\tau^j\). For fractional rows or negative shifts we do the
division in \(S_E[1/p]/(\xi_\tau^M)\), using \(M>j\) and retaining
precision \(M-j\). Here every nonzero bracket is invertible,
since it evaluates to a nonzero element of \(\C_p\) and the
reduction kernel is nilpotent. The free coefficients \(c\) are
still integral. Indeed a common translation of the shifts by \(z\)
and multiplication of the row by \(p^b\) leave all vanishing
conditions unchanged and add \(z+p^{-k}b\log p\) to the discounted
pivot. This agrees with the integral calculation since
\(S_E/(\xi_\tau^M)\) has successive layers \(\OO_{\C_p}\) and hence
injects into its localization at \(p\).

The pivot is the least valuation of a nonzero layer value.
The values form a principal fractional ideal of \(\OO_{\C_p}\).
In a basis of the current kernel, take a column attaining the
pivot and subtract its multiples from the other columns to kill
their values. The required ratios lift integrally through
\(\theta_\tau\). Multiplying the chosen column by \(\xi_\tau\)
then gives a basis of the new kernel. The sum of the pivots, each
multiplied by \(p^{-k}\) at its own index, integrated against
\(du/u^2\) on \([1,p)\), is \(D_v\). For a simultaneous request
at the same \(k\), if the joint image is
\(M\OO_{\C_p}^b\) with \(M\in\GL_b(\C_p)\), the contribution before
integration is \(p^{-k}\nu_v(\det M)\) by
\cite[Lemma 9.1]{ASH}. In the scalar case with row \(1\) and zero
shift, the successive kernel generators are products of the
parameters already imposed. Dividing out the factors from the
current index gives exactly \eqref{loc:contacts}.

The pointwise sum extends continuously to real shifts. Indeed,
monotonicity and common translation bound its variation by the
supremum of the shift changes times \(\sum_{\tau,i}q_{\tau,i}\).
A change between integral adapted bases of a given flag preserves
the input module. For a lower triangular change \(U\), conjugating
\(U^{-1}\) by the brackets gives entries
\((U^{-1})_{ij}T_{d_j}/T_{d_i}\) for \(j\le i\).
These lie in \(S_E\) because the weights are nonincreasing, and
the inverse matrix has the same property. This argument concerns
bases adapted to the same flag on every component above \(p\).

To describe the normalization of the rows, set
\(I_{s,j}=\{i:q_{s,i}\ge j\}\) and let \(X_{s,I_{s,j}}\) denote
the corresponding row submatrix. For a matrix of full row rank,
write \(\nu_v^\wedge\) for the minimum valuation of its maximal
minors, taking value zero for the empty matrix. Then
\begin{equation}\label{loc:saturated}
 U_v=\int\sum_{j\ge1}\nu_v^\wedge\bigl(g X_{s,I_{s,j}}\bigr)\,dR(s),
 \qquad \mathfrak d_v=D_v-U_v .
\end{equation}
In fact, for each \(s=(g,z)\) take the lattice
\((gV_{s,j})\cap\OO_{E,(v)}^r\), using the localization of
\(\OO_E\) at \(v\). The successive quotients are torsion free,
so a basis of the smallest nonzero lattice extends successively
to a basis of the whole ambient lattice. Applying \(g^{-1}\)
to these rows gives representatives before evaluation. At each
level a maximal minor of the evaluated basis is a unit. Passing
from this basis to \(gX_{s,I_{s,j}}\) multiplies all maximal
minors by the same determinant. Its valuation is therefore the
summand in \eqref{loc:saturated}. The change of rows rule
\cite[Lemma 6.18(b)]{ASH}, with
\(p^{-k}du/u^2=dz/z^2\) for \(z=p^k u\), proves that
\(\mathfrak d_v\) is exactly the volume for the saturated
representatives. For example, the first two rows of
\[
             \begin{pmatrix}1&0&0\\1&p&0\\0&0&p^{-1}\end{pmatrix}
\]
are separately primitive. With orders \((1,1,0)\) they contribute
\(\log p\) to the integrand of \(U_v\).

For fixed data only finitely many places can contribute to the
gain. Outside a finite set, \(p\) is unramified and exceeds the
ratio of the largest to the smallest endpoint of the support,
the shifts vanish, and all matrices \(X_s\) are integral and
invertible above \(p\). At a given \(u\) at most one \(k\) can then
occur. The different \(g\)'s at that \(k\) have pairwise zero
contact, so their parameter ideals are comaximal already over
\(S_E\). This follows by lifting the inverse of each evaluated unit.
The Chinese remainder theorem and the invertible matrices give
surjectivity on the prescribed layers. Thus
\(D_v=U_v=C_v(\mu)=\delta_v=0\) at such places.

\subsection{The local index}

For \(n\ge1\), put \(\mathcal I_n=\{m\in\Z_{\ge0}^r:
\sum_i m_i=n\}\) and
\[
 d_n=\binom{n+r-1}{r-1},\quad
 P_n=\binom{n+r-1}{r},\quad
 J_n=\binom{n+r}{r+1},\quad
 L_n=\binom{n+r-1}{r+1}.
\]
In particular \(J_n=P_n+L_n\). Throughout this section \(Q_s=\sum_i
q_{s,i}=r\mu_s\), and \(a_s=q_s-\mu_s(1,\ldots,1)\).
We use ordinary monomials in the row variables and the dual basis
for columns. The next theorem extends \cite[Lemma 9.3]{ASH}.
For a single line of order \(a\) in rank two, taking \(q=(a,0)\)
gives \(rC_v(\mu)=C_v(a)/2\) and \(J_n=n(n+1)(n+2)/6\).
In general the complementary matrix after one pivot has size
\(r-1\), and a step at one row must retain the layers already
imposed on every other row at the same index.

\begin{theorem}\label{thm:local}
Assume \(\det X_s=1\) and \(\sum_i w_{v,i}=0\).
Let \(t_s\) be a real step profile of compact support such that
\(\beta_s=n(t_s-\mu_s)\) is a nonnegative integer at every slot.
Use the rows and orders
\[
       X_s^m=\prod_i X_{s,i}^{m_i},\qquad
       q'_{s,m}=m\cdot q_s+\beta_s=nt_s+m\cdot a_s
       \qquad(m\in\mathcal I_n)
\]
in \(\Sym^n V\). Use the monomials of \(F_v\) with weights
\(m\cdot w_v\) in corresponding order. The volume
\(D_v^{(n,t)}\) of these specified representatives satisfies
\begin{align}
 D_v^{(n,t)}
   &=J_n\bigl(D_v-r C_v(\mu)\bigr)+d_n C_v(nt) \notag\\
   &=J_n\left(eG_v+U_v+\frac{\delta_v}{2}R(\|a\|^2)\right)
                +d_n C_v(nt),                                      \label{loc:transfer}\\
 \sum_{m\in\mathcal I_n}(q'_{s,m})^2
   &=J_n\|a_s\|^2+d_n(nt_s)^2.                                      \label{loc:squares}
\end{align}
No divisibility condition on \(p\) or \(n\) is needed.
\end{theorem}

\begin{proof}
For \(i\ne j\) in the mixed moment, the identities needed here
and at infinity are
\begin{equation}\label{loc:moments}
 \begin{aligned}
 \sum_m m_i &=P_n=nd_n/r,&
 \sum_m m_i m_j &= L_n,\\
 \sum_m m_i(m_i-1)&=2L_n,&
 \sum_m m_i^2 &=J_n+L_n .
 \end{aligned}
\end{equation}
Indeed, differentiate \(\prod_{i=1}^r(1-x_i z)^{-1}\) once or
twice in the indicated variables and take the coefficient of
\(z^n\) at \(x_i=1\) for all \(i\). Thus the matrix
\(\sum_m m m^{\mathsf T}\), with \(m\) written as a column, is
\(J_n\) times the identity plus \(L_n\) times the matrix of ones.
Applying the quadratic form to \(a_s\) and to the vector of ones
gives \eqref{loc:squares} and
\begin{equation}\label{loc:index}
                    d_n n^2=rJ_n+r^2L_n.
\end{equation}
For \(r=1\) both volumes are scalar contacts, which proves the
result in this case. Assume henceforth that \(r\ge2\).

\smallskip
\noindent\emph{A kernel invariant.}
For a square matrix \(B\) let \(\rho_n(B)\) have as its row \(m\)
the coefficients of the product of the rows of \(B\) with
multiplicities \(m_i\). For matrices of size \(r\),
\[
      \rho_n(BB')=\rho_n(B)\rho_n(B'),\qquad
      \det\rho_n(B)=(\det B)^{P_n}.
\]
The first identity is substitution. The second holds for diagonal
matrices by \eqref{loc:moments}, hence for diagonalizable complex
matrices and then over every commutative ring by polynomial
identity over \(\Z\). In particular every invertible integral
column operation induces an invertible integral change in the
symmetric power.

We first take \(\beta_s=0\). Work at a fixed \(u\) with shifts in the
value group. The initial basis in degree \(n\) can be taken to be
\[
       \rho_n(B_0)=\rho_n(F_v)^{-1}
            \diag_{m}\left(\prod_i T_{d_i}^{m_i}\right).
\]
The products give the required shifts, up to units. If the weights
are sorted, the same permutation is applied to the rows of the
flag and their shifts. Since \(\sum_i d_i=0\), \(\det B_0\) is an
integral unit.

Suppose the first \(j_{\tau,i}\) layers of each original row
have already been imposed, and let \(B\) be the current column
basis, including the initial change \(B_0\). We claim that
\(\rho_n(B)\) is a basis for the kernel in degree \(n\) with
\(m\cdot j_\tau\) layers imposed on row \(m\) at \(\tau\). The
claim concerns all indices at once. It holds at the start.
Also, putting \(h_\tau=\sum_i j_{\tau,i}\), the original
elimination gives
\begin{equation}\label{loc:det-basis}
          \det B=\varepsilon\prod_\tau\xi_\tau^{h_\tau},
                      \qquad \varepsilon\in S_E^\times .
\end{equation}

Request the next layer of one original row at \(\tau\). Number
this row first for the duration of the step. Permuting the rows
only changes the determinant of \(X_\tau\) by a sign. Put
\(j_i=j_{\tau,i}\), \(\xi=\xi_\tau\), and
\(\vartheta=\theta_\tau\). Move a pivot column to the first
position and clear the other values for this layer. Continue to
write \(B\) for the resulting basis, which preserves the claim by
the integral change of basis above. Divide \emph{each} row \(i\)
of \(X_\tau B\) by \(\xi^{j_i}\), and denote the resulting matrix
by \(T\). The precision \(M=n(h_\tau+1)+1\) suffices in the
thickening. Indeed after division by any \(\xi^{m\cdot j_\tau}\)
at least \(n\) powers of \(\xi\) remain, and division of the
determinant by \(\xi^{h_\tau}\) still permits evaluation.
We have
\begin{equation}\label{loc:step}
 \begin{gathered}
   \vartheta(T)=\begin{pmatrix}X&0\\ *&Y\end{pmatrix},
       \qquad x=\nu_v(X),\\
   z=\nu_v(X\det Y)
     =\sum_{\tau'\ne\tau}h_{\tau'}\,
                     \nu_v\bigl(\vartheta(\xi_{\tau'})\bigr).
 \end{gathered}
\end{equation}
Here \(X\) is a scalar and \(Y\) has size \(r-1\).
Equation \eqref{loc:det-basis} gives the last equality because
the row divisions cancel exactly the factors from \(\tau\).
Thus \(X\ne0\), \(Y\) is invertible over \(\C_p\), and \(x\) is
the original pivot before discounting.

\smallskip
\noindent\emph{The layers created by a single step.}
After removing the already attained powers
\(\xi^{m\cdot j_\tau}\), the output matrix in degree \(n\)
is \(\rho_n(T)\) modulo \(\xi^n\). Group the rows by \(i=m_1\)
and the columns by \(l=m'_1\), both in decreasing order.
A row in group \(i\) now needs \(i\) additional layers. We use
\begin{equation}\label{loc:divides}
        \rho_n(T)_{m,m'}\in\bigl(\xi^{\max(i-l,0)}\bigr).
\end{equation}
Among the \(i\) factors from the first row of \(T\), at most
\(l\) can give a first coordinate in such a term. All others are
divisible by \(\xi\) by \eqref{loc:step}.

For \(b=0,\ldots,n-1\), request layer \(m\cdot j_\tau+b\)
simultaneously for all \(m\) with \(i>b\). At the start of this
round a column in group \(l\) has acquired the factor
\(\xi^{\min(b,l)}\). This is true for \(b=0\). When \(l\le b<i\),
\eqref{loc:divides} gives total divisibility by \(\xi^i\), so the
column contributes zero on this layer. For \(l>b\) its factor
cancels \(\xi^b\). The active matrix is therefore the submatrix
of \(\rho_n(\vartheta(T))\) on \(i,l>b\). It is block lower
triangular with diagonal blocks
\[
                        X^i\rho_{n-i}(Y),\qquad i>b,
\]
where \(\rho_0(Y)=(1)\). On the diagonal the first row factors
must all supply the first coordinate and no other factor can do
so. Each block is invertible over \(\C_p\). Since the evaluated
active coefficients vary independently in \(\OO_{\C_p}\),
the new kernel requires exactly that every active coefficient
belong to \((\xi)\). This proves the assertion on the column
factors by induction on \(b\). At the end the factor on group
\(l\) is \(\xi^l\). These are precisely the factors of
\(\rho_n(\diag(\xi,1,\ldots,1))\), proving the kernel invariant
after the original pivot step.

\smallskip
\noindent\emph{Summing the determinants.}
Let \(D_i=\binom{n-i+r-2}{r-2}\). The block with first exponent
\(i\) occurs in \(i\) rounds, and has determinant valuation
\(iD_i x+(n-i)D_i(z-x)/(r-1)\) by the determinant identity in
rank \(r-1\). The simultaneous layer rule therefore gives a total
before discounting of
\[
 \begin{aligned}
 \sum_{i=1}^n i\left(i D_i x+
                \frac{(n-i)D_i}{r-1}(z-x)\right)
      &=\left(\sum_m m_1^2\right)x+
                         \left(\sum_m m_1m_2\right)(z-x)\\
      &=J_n x+L_n z .
 \end{aligned}
\]
By \eqref{loc:step}, after the factor \(p^{-k}\) is restored, the
\(z\) terms count each pair of original layers at distinct indices
once, when the later layer is imposed. The \(x\) terms give the
original volume. Integration gives
\[
     D_v^{(n,\mu)}=J_nD_v+L_n C_v(Q)
       =J_n\bigl(D_v-r C_v(\mu)\bigr)+d_n C_v(n\mu)
\]
by \eqref{loc:index}.

\smallskip
\noindent\emph{Adding the common orders.}
At a single index \(\tau\), now increase the order of every
monomial by one. Let \(\gamma_{\tau'}\) be the current mean order
at each index. The determinant of the current basis is a unit
times \(\prod_{\tau'}\xi_{\tau'}^{d_n\gamma_{\tau'}}\), initially
by \eqref{loc:det-basis} and \(P_n=nd_n/r\). Divide each
monomial output by its attained power at \(\tau\), using precision
\(1+d_n\gamma_\tau\). The resulting evaluated matrix has determinant
valuation
\[
              d_n\sum_{\tau'\ne\tau}\gamma_{\tau'}
                          \nu_v\bigl(\theta_\tau(\xi_{\tau'})\bigr)
\]
because \(\det\rho_n(X_\tau)=1\). Thus all columns acquire
one factor \(\xi_\tau\), preserving the determinant formula.
After discounting, this increment is \(d_n\) times the change
in the pair sum \eqref{loc:contacts} for the mean orders.
Repeating the procedure replaces \(C_v(n\mu)\) by \(C_v(nt)\).
The first identity in \eqref{loc:transfer} follows, and the
second is \eqref{loc:saturated} and the definition of \(G_v\).
For real shifts, approximate at each \(u\) by vectors of sum zero
in the value group. The induced monomial shifts converge as well.
The pointwise identities extend by continuity before integration.
\end{proof}

\subsection{Change of coefficient field}

Let \(F\subset E\), \(f=[F:\Q]\), \(d=[E:F]\) and
\(\Sigma=\operatorname{Hom}_{\Q}(F,E)\). We may allow \(F\) to be
nonnormal. Let \(K_\sigma\) be the completion of
\(\iota_v\sigma(F)\) inside \(E_v\). Put
\[
   \delta_{v,\sigma}=\nu_v(\mathfrak D_{K_\sigma/\Q_p}),\qquad
   \eta_\sigma=\delta_v-\delta_{v,\sigma}
              =\nu_v(\mathfrak D_{E_v/K_\sigma}).
\]
Assume the flag matrix lies in
\(\GL_r(\OO_F\otimes_\Z\Z_p)\). At \((\sigma,z)\), prescribe
independent \emph{evaluated} rows \(\lambda_{\sigma,i}(z)\in E^r\)
of positive orders \(q_{\sigma,i}(z)\). Every lift \(g\) of
\(\sigma\) uses \(g^{-1}\lambda_{\sigma,i}(z)\) before evaluation,
with the same orders. We allow zero orders when completing the
rows to a basis. The following calculation uses no determinant
normalization.

In \(S_F=A_{\mathrm{inf}}\otimes_\Z\OO_F\), use the evaluations
\(\theta_{\sigma,k}(x\otimes y)=
\theta(\varphi^k x)\iota_v\sigma(y)\) and kernel generators of
\cite[\S 10.2]{ASH}. At \(\tau=(\sigma,k)\), lift the evaluated
rows algebraically to \(S_F[1/p]/(\xi_\tau^M)\) for \(M\)
at least the largest requested order there. These lifts exist
and are unique because the reduction onto \(\C_p\) has nilpotent
kernel and the minimal polynomials over \(\Q_p\) have simple
roots. Equivalently one lifts an embedding of a finite separable
extension of \(\Q_p\) using a primitive element. Consequently
the lifts commute with reduction in \(M\) and with the maps to
the thickenings for the larger field. Denote the corresponding
integrated pivot sum by \(D_v^F\) and the contact form by \(C_v^F\).
Use superscript \(E\) for the given calculation on \(S_E\).

\begin{proposition}\label{loc:base-change}
With the preceding data one has
\begin{equation}\label{loc:relative}
     \frac{D_v^E}{d}-D_v^F
       =\frac12\sum_{\sigma\in\Sigma}\eta_\sigma
                     \int_0^\infty\sum_i q_{\sigma,i}(z)^2
                                             \,\frac{dz}{z^2}.
\end{equation}
The formula holds also for the saturated volumes
\(\mathfrak d_v^E,\mathfrak d_v^F\) if the evaluated filtrations
agree over each \(\sigma\). For
\(\mu_\sigma=\sum_i q_{\sigma,i}/r\) and
\(a_{\sigma,i}=q_{\sigma,i}-\mu_\sigma\) it gives
\begin{equation}\label{loc:invariant}
 G_v^E=G_v^F
   :=\frac1f\left(\mathfrak d_v^F-r C_v^F(\mu)
         -\frac12\sum_{\sigma\in\Sigma}\delta_{v,\sigma}
               \int_0^\infty\|a_\sigma(z)\|^2\,\frac{dz}{z^2}\right).
\end{equation}
In particular, when \(F\) is Galois and its data are pulled
back to \(E\), the gain at each place above a given place of
\(F\) equals the original gain there.
\end{proposition}

\begin{proof}
This extends the calculation for one row in
\cite[Lemma 10.3]{ASH}. We first justify the pivot calculation
over \(S_F\) with shifts in the value group. At a given index
the matrix of all active rows, applied to the initial basis, has
full row rank upon evaluation. A corresponding minor is a unit
in the thickening after inverting \(p\). For a request at layer
\(j\), prescribe the output \(\xi_\tau^j\) for that row and
zero for every other row there. The unit minor supplies a
solution. The parameters of distinct indices are pairwise
comaximal after inverting \(p\), since each has nonzero evaluation
at the other. By the Chinese remainder theorem the input can
therefore be chosen to vanish at every other active index to
the required precision. Clearing a power of \(p\) gives an
integral input with all earlier requests zero and the given
layer nonzero. On the current free kernel the images of its
basis generate the fractional ideal of layer values, by
surjectivity of evaluation. The pivot operation keeps the
kernel free. This proves that every permitted order of
requests can be used.

Choose a basis \(b_1,\ldots,b_d\) of
\(\OO_E\otimes_\Z\Z_p\) over \(\OO_F\otimes_\Z\Z_p\).
Such a basis exists since over each local factor the module is
finite and torsion free of rank \(d\). The initial inputs over
\(S_E\) are thus \(d\) independent copies of the inputs over
\(S_F\). At each step, impose the same next layer of the same
row at all the lifts \(\tau'=(g,k)\) of \(\tau=(\sigma,k)\)
simultaneously. The two valuations we need are
\begin{equation}\label{loc:parameter}
 \begin{aligned}
   \xi_\tau &=u_{\tau'}\xi_{\tau'}\quad\text{in }S_E,
   &\nu_v\bigl(\theta_{\tau'}(u_{\tau'})\bigr)&=\eta_\sigma,\\
   B_\sigma&=\bigl(\iota_v g(b_l)\bigr)_{g|_F=\sigma,\ 1\le l\le d},
   &\nu_v(\det B_\sigma)&=d\eta_\sigma/2 .
 \end{aligned}
\end{equation}
These are precisely the parameter and embedding calculations
in \cite[proofs of Lemmas 9.2 and 10.3]{ASH}. For the first,
the generator of the kernel of \(\theta\varphi^k\) on
\(A_{\mathrm{inf}}\) is a multiple of each of the two
parameters. The evaluated multipliers have valuations
\(\delta_{v,\sigma}\) and \(\delta_v\), respectively.
Cancellation uses regularity of \(\xi_{\tau'}\). For the second,
the maps act continuously on the respective local factors.
The matrix \(B_\sigma^{\mathsf T} B_\sigma\) represents the
trace form of \(E\otimes_{F,\iota_v\sigma}K_\sigma\) in the
chosen integral basis. Its determinant generates the
discriminant ideal, the norm of the different. All the local
factors have relative different valuation \(\eta_\sigma\) by
Galois symmetry of \(E/\Q\), and their degrees sum to \(d\).

Suppose that the current kernel over \(S_E\) still consists of
\(d\) copies of the smaller one. On these copies let \(y_l\)
be the layer values after division by \(\xi_\tau^j\). The
compatibility of the row lifts and \eqref{loc:parameter} give
the joint layer vector at the \(d\) lifts as
\[
         M_j(y_l)_{l=1}^d,\qquad
         M_j=\diag_{\tau'\mid\tau}
                 \bigl(\theta_{\tau'}(u_{\tau'})^j\bigr)B_\sigma .
\]
This matrix is invertible, so the new kernel is again the direct
sum of the \(d\) smaller kernels. If the smaller image is
\(y\OO_{\C_p}\), the joint image is \(M_j(y\OO_{\C_p})^d\).
The excess of the large pivot sum over \(d\) times the small one
is therefore
\[
         p^{-k}\nu_v(\det M_j)
               =p^{-k} d(j+\tfrac12)\eta_\sigma .
\]
All other rows enter only through the common ideal
\(y\OO_{\C_p}\). Summing \(j+\tfrac12\) from \(j=0\) to
\(q_{\sigma,i}-1\) gives \(q_{\sigma,i}^2/2\).
Integration with \(z=p^k u\) proves \eqref{loc:relative}. It also
transfers independence of the order of requests and continuity
in the shifts from \(S_E\). For the saturated version take a
common adapted basis of the evaluated saturated lattices at
each \((\sigma,z)\) and use \eqref{loc:saturated}. Two such
choices give equal volumes over \(E\) by the change of rows in
each layer. Since the correction in \eqref{loc:relative} depends
only on the orders, their volumes over \(F\) coincide as well.

For a real step profile \(h\) on the smaller set of slots,
denote its pullback by \(\widetilde h\). Applying
\eqref{loc:relative} to the scalar row \(1\) with zero shifts
gives
\[
       \frac{C_v^E(\widetilde h)}d-C_v^F(h)
        =\frac12\sum_\sigma\eta_\sigma
                    \int_0^\infty h_\sigma(z)^2\,\frac{dz}{z^2}.
\]
This first holds for nonnegative integral profiles and then for
all real profiles by polynomial identity on each finite
partition. In particular for \(F=\Q\) and \(h\) a function of
frequency alone, the scalar contact \(C_p^0\) on
\(A_{\mathrm{inf}}\) satisfies
\begin{equation}\label{loc:scalar}
      C_v^E(\widehat h)
          = e C_p^0(h)+\frac{e\delta_v}{2}
                    \int_0^\infty h(z)^2\,\frac{dz}{z^2},
                 \qquad \widehat h(g,z)=h(z).
\end{equation}
Subtracting the contact change for \(\mu\) with multiplier \(r\)
from the saturated volume change leaves the integrand
\(\sum_i q_{\sigma,i}^2-r\mu_\sigma^2=\|a_\sigma\|^2\)
with coefficient \(\eta_\sigma/2\). Each \(\sigma\) occurs \(d\)
times in the different term over \(E\), so this is precisely the
correction in \eqref{loc:invariant}. Finally, for an ordinary
pullback from a Galois field, the smaller computation uses the
original rows at the place below \(v\), by uniqueness of the
algebraic lifts. This proves the last assertion.
\end{proof}

\section{Simultaneous approximation at a finite place}\label{ap:section}

At a fixed prime we will approximate a finite list of local coefficients
by a single algebraic vector.  The relevant quantity is the sum of the
accuracies over its conjugates.  The conjugates can contribute very
different amounts to this sum.

Write $\mathsf h$ for the absolute logarithmic projective height, using
the maximum norm at every place.  Fix a prime $P$ and the additive
valuation $\nu$ on $\overline{\Q}_P$ with $\nu(P)=\log P$ and
$\nu(0)=+\infty$.  We view $\overline{\Q}$ inside $\overline{\Q}_P$.

\begin{theorem}\label{thm:approx}
Let $s\ge1$ and $M>0$.  There is an integer $d_0=d_0(s,M)$ such
that for all sufficiently large real $a$ and every
$\alpha\in\Z_P^s$ there exists $\beta\in\overline{\Q}^{\,s}$ of
degree $d=[\Q(\beta):\Q]\le d_0$ satisfying
\begin{equation}\label{ap:approx}
 \frac1d\sum_\tau B_\tau\ \ge\ M\bigl(a+\mathsf h(1:\beta)\bigr),
 \qquad
 B_\tau=\max\bigl\{0,\min_{1\le j\le s}\nu(\tau\beta_j-\alpha_j)\bigr\}.
\end{equation}
The sum runs over embeddings of $\Q(\beta)$ in $\overline{\Q}_P$.
The threshold for $a$ may depend on $s,M,P$.  Given also an embedding
of a number field $E$ in $\overline{\Q}_P$, we may choose $\beta$ so
that the same lower bound holds for the average over the
$[E(\beta):E]$ embeddings extending the given one.  All $B_\tau$
may be truncated at a sufficiently large finite value.
\end{theorem}

We use the method of auxiliary varieties and minimization in
\cite[\S4]{MassoldII} and \cite[\S4.1]{MassoldIII}.  We give the
details for the local valuation and the coefficient norms used here.
The auxiliary degrees will be fixed before $a$ tends to infinity.

\subsection{Heights of sections}

All varieties in this section are irreducible over $\Q$ in
$\mathbb P^s$.  They may split over $\overline{\Q}$.  For a variety
$T$ of dimension $k$ and degree $e$, let $\mathcal C_T$ be its
primitive integral Chow form and let $h(T)$ be the logarithm of its
largest absolute coefficient.  We recall the defining properties
of the form, as in \cite[\S1]{DKS}.  It has degree $e$ in each of
$k+1$ blocks of hyperplane coefficients and vanishes precisely when
the hyperplanes have a common point on $T$ over an algebraic closure.
It is irreducible over $\Q$.  For $k$ general hyperplanes
$U_1,\ldots,U_k$ the points $z_1,\ldots,z_e$ of their intersection
with $T$ give the factorization
\[
 \mathcal C_T(Z,U_1,\ldots,U_k)=A\prod_{i=1}^e (Z\cdot z_i).
\]
Here and below a point in a formula denotes a choice of homogeneous
coordinates.  The scalar $A$ compensates for these choices.

Let $V_m$ be the rational vector space of forms of degree $m$ in
$s+1$ variables, and let $V_m(\Z)$ be its lattice of forms with
integer coefficients.  Take the monomials orthonormal over $\R$.
Let $I_T(m)$ be the subspace vanishing on $T$ and let $q_T$ be
orthogonal projection onto its orthogonal complement, with $m$
understood.

\begin{lemma}\label{ap:cut}
Suppose $k\ge1$ and $f\in V_m(\Z)$, $m\ge1$, has nonzero
restriction to $T$.  For suitable positive integral multiplicities
$n_B$ on the irreducible components $B$ of $T\cap V(f)$ and some
$c\in\Z\setminus\{0\}$ one has, writing $U=(U_1,\ldots,U_k)$,
\begin{equation}\label{ap:prod}
 R_f(U):= A^m\prod_i f(z_i)
   =c\prod_B\mathcal C_B(U)^{n_B},
 \qquad \sum_B n_B\deg B=me.
\end{equation}
The product on the left remains valid for any finite section, with
the $z_i$ taken from the factorization of $\mathcal C_T$ in $Z$.
Moreover,
\begin{equation}\label{ap:cutheight}
 \log|c|+\sum_B n_B h(B)
 \le m h(T)+e\log\|q_T f\|+O_{s,m,e}(1).
\end{equation}
\end{lemma}

\begin{proof}
For general $U$ the product is independent of
the representatives and is invariant under permutations of the
points.  It belongs to $\Q(U)$ by Galois invariance.  For each
prime element of $\Z[U]$, extend its valuation to a splitting field
and choose each $z_i$ with largest coordinate of absolute value
one.  By multiplicativity of the Gauss norm in $Z$, $A$ is integral
at this valuation.  Thus $R_f\in\Z[U]$.  Scaling a block shows
that its degree in each block is $me$.

To specialize over $\C$, approach the given hyperplanes by general
ones and normalize the points to have maximum norm one.  For any
fixed number of polynomials of bounded degrees, the maximum norm
of the coefficients of their product is comparable to the product
of the individual norms.  This follows by compactness on the
product of the unit spheres, since a product of nonzero polynomials
is nonzero.  Consequently $A$ stays bounded and we can take a
convergent subsequence of the points and scalars.  For a finite
section, the resulting factorization is unique up to rescaling and
permutation.  Its support consists of all points of that section
by the incidence property of the Chow form.  This also proves the
specialization assertion over any field of characteristic zero,
by embedding the finitely generated field of the data in $\C$.
For a section of positive dimension the polynomial in $Z$ vanishes
identically, so the limiting $A$ is zero.  Such a section always
meets $V(f)$.  It follows in both cases that $R_f$ vanishes exactly
on the union of the hypersurfaces defined by the $\mathcal C_B$.
A general section misses $T\cap V(f)$, so $R_f\ne0$.  Factorization
over $\Q$, Gauss's lemma and the degrees in each block give
\eqref{ap:prod}.

On the complex unit polytorus of $U$ the bound for products gives
$|A|\ll_{s,e}\exp h(T)$ with the same normalization of the points.
At each point $f(z_i)=(q_Tf)(z_i)$, of absolute value at most
$O_{s,m}(1)\|q_T f\|$.  We obtain a bound for all coefficients of
$R_f$ by integration over the polytorus.  Applying the lower bound
for the norm of a product to the right side of \eqref{ap:prod}
gives \eqref{ap:cutheight}.
\end{proof}

\subsection{An arithmetic Hilbert function estimate}

Let $\delta(T)$ be the least positive integer $d$ such that $T$ is
an irreducible component of the common zero set of forms of degrees
at most $d$.  Writing $c=s-k$, we may use $c$ equations of degree
$d$.  Indeed we can raise degrees by multiplying by monomials and
then choose successive rational linear combinations avoiding all
components still containing $T$ of dimension greater than $k$.
At each step there are only finitely many proper linear subspaces
to avoid.  In particular $e\le d^c$ by B\'ezout.  Define
\[
 H_T(j)=\dim\bigl(V_j/I_T(j)\bigr),\qquad
 \mathcal H_T(j)=\log\operatorname{covol}
             \bigl(I_T(j)\cap V_j(\Z)\bigr),
\]
where the covolume is taken in the real span and equals one in
rank zero.  The integral kernel is saturated.  Completing a basis
to an integral basis of the ambient lattice gives
\begin{equation}\label{ap:covol}
 \operatorname{covol} q_T(V_j(\Z))=\exp(-\mathcal H_T(j)).
\end{equation}
Integral minors give $\mathcal H_T(j)\ge0$.  Also
$\mathcal H_T(j')\ge\mathcal H_T(j)$ for $j'\ge j$.  In fact,
multiplication by a power of a coordinate nonzero on $T$ is
injective on the quotient and has norm at most one in the quotient
norms.  Map a basis of the old projected lattice into the new one
and extend to full rank with projected monomials of norm at most
one.  The resulting sublattice has covolume at most that of the
old lattice, proving the assertion by \eqref{ap:covol}.

The ordinary Hilbert function satisfies
\begin{equation}\label{ap:hilbert}
 e\binom{j-c(d-1)+k}{k}\le H_T(j)\le e\binom{j+k}{k}
 \quad\bigl(j>c(d-1),\ d=\delta(T)\bigr).
\end{equation}
The upper bound holds for every $j\ge0$ by \cite[p.~306]{Chardin},
since $T$ is equidimensional and geometrically reduced. When $k=0$
it also follows directly by evaluating on the $e$ geometric points
after extending scalars.
For the lower bound use \cite[Corollaire~3]{CP} with the $c$
equations just chosen.  The prime ideal of $T$ contains the
intersection of the isolated primary components of codimension
$c$ of their ideal, since it is the radical of one such component.
For the ambient space both bounds follow by counting monomials.

\begin{lemma}\label{ap:arithhilbert}
There are constants $c_s>0$ and $C_s\ge 1$ such that, for
$j\ge C_s\delta(T)$,
\[
 H_T(j)\ge c_s e j^k,\qquad
 \mathcal H_T(j)\ge c_s j^{k+1}h(T)-O_{s,j}(1).
\]
The additive constant is independent of the defining coefficients
of $T$.
\end{lemma}

\begin{proof}
The first assertion follows from \eqref{ap:hilbert}.  We prove
the second by induction on the codimension, starting with
$h(\mathbb P^s)=0$.  Write $Y=T$, $d=\delta(Y)$ and
$m=4(s+1)d$.  First we show that
\begin{equation}\label{ap:base}
 d^{k+1}h(Y)\ll_s \mathcal H_Y(m)+O_{s,d}(1).
\end{equation}

Choose an integer $L>4(s+1)$ larger than twice the degree thresholds
in the induction hypotheses for lower codimensions.  There is a
variety $W$ strictly containing $Y$, of dimension $l$, such that
\begin{equation}\label{ap:larger}
 \deg W\ll_s e d^{k-l},\qquad
 d^{l+1}h(W)\ll_s \mathcal H_Y(m)+O_{s,d}(1).
\end{equation}
If $d<2L^{s+1}$ use the ambient space, enlarging the first implied
constant.  Otherwise set
$N_i=\lfloor d/L^{c+1-i}\rfloor$ for $1\le i\le c$.  Make $r$
cuts of degrees $N_1,\ldots,N_r$ so that all components containing
$Y$ have codimension $r$.  Start with $r=0$.  If for every such
component there is a form of $I_Y(N_{r+1})$ nonzero on it, one
rational linear combination cuts them all properly.  This cannot
continue for $c$ steps, as $N_c<d$.  Thus for some $r<c$ there
is a component $W$ containing $Y$ with
$I_W(N_{r+1})=I_Y(N_{r+1})$.  For $r>0$ we have
$N_{r+1}\ge LN_r\ge L\delta(W)$, and for $r=0$ the component is
the ambient space.  Since $N_{r+1}\asymp_s d$, applying the ordinary lower
bound to $W$ and the upper bound to $Y$ gives the degree bound
in \eqref{ap:larger}.  The kernels agree at this degree.  Apply
the induction hypothesis to $W$ and use monotonicity of
$\mathcal H_Y$ to obtain the height bound.

Cut from $W$ down to $Y$, each time retaining a component
containing $Y$.  At an intermediate variety $T'\supsetneq Y$ of
dimension $u$ and degree $g$ we have
$g\le m^{l-u}\deg W\ll_s e d^{k-u}$.  Some degree $d$ form vanishing
on $Y$ is nonzero on $T'$ by the definition of $d$.  Multiplying
it by forms of degree $m-d$ gives
\[
 \dim\bigl(I_Y(m)/I_{T'}(m)\bigr)\ge H_{T'}(m-d)
                  \ge H_Y(m-d)\gg_s e d^k .
\]
Here multiplication is injective in the coordinate ring of $T'$.
The projection by $q_{T'}$ of the integral lattice of $I_Y(m)$ has
log covolume $\mathcal H_Y(m)-\mathcal H_{T'}(m)$ by the same basis
argument as in \eqref{ap:covol}.  Minkowski's first theorem supplies
an integral form $f\in I_Y(m)\setminus I_{T'}(m)$ with
\[
 \log\|q_{T'}f\|
 \le C'_s\,\mathcal H_Y(m)/(e d^k)+O_{s,d}(1)
\]
for some $C'_s>0$.  By \eqref{ap:cutheight} one may take any
component $T''$ of $T'\cap V(f)$ containing $Y$, and
\[
 h(T'')\le m h(T')+O_s\bigl(\mathcal H_Y(m)/d^u\bigr)+O_{s,d}(1).
\]
Multiplying by $d^u$ and iterating, \eqref{ap:larger} gives
\eqref{ap:base}.  The intermediate degrees are bounded in terms
of $s,d$, so all additive constants here are uniform in $Y$.

To pass to $j\ge4m$, choose instead an integral lift $f$ of a
shortest nonzero vector of $q_Y(V_m(\Z))$.  By Minkowski's first
theorem, \eqref{ap:covol}, and $H_Y(m)\ll_s e d^k$,
\[
 \log\|q_Y f\|\le -c'_s\,\mathcal H_Y(m)/(e d^k)+O_{s,d}(1)
\]
for some $c'_s>0$.  Set $b=\lfloor j/(2m)\rfloor$, $n=j-bm$.
Choose $H_Y(n)$ monomials $M_i$ whose restrictions form a basis
in degree $n$.  The $f^b M_i$ remain independent on $Y$ and
\[
 \|q_Y(f^b M_i)\|\le \|(q_Yf)^b M_i\|\ll_{s,j}\|q_Y f\|^b .
\]
Complete their projections to full rank using projected monomials.
Comparing covolumes as before gives
\[
 \begin{aligned}
 \mathcal H_Y(j)
 &\ge c'_s\,H_Y(n)b\,\frac{\mathcal H_Y(m)}{e d^k}-O_{s,j}(1)\\
 &\ge c''_s (j/d)^{k+1}\mathcal H_Y(m)-O_{s,j}(1),
 \end{aligned}
\]
since $n\ge j/2$ and $b\gg_s j/d$.  Inserting \eqref{ap:base}
finishes the induction.
\end{proof}

\subsection{Sections through the local point}

Put $\boldsymbol\alpha=(1,\alpha_1,\ldots,\alpha_s)$.  For
$0\le i\le k$ use independent indeterminates $t_{ij}$ to form
the hyperplanes
\[
 U_i=\sum_{j=1}^s t_{ij}(X_j-\alpha_jX_0).
\]
Extend $\nu$ to rational functions of the indeterminates by the
Gauss valuation, taking the minimum of the coefficient valuations
on polynomials.  Define
\[
 A(T)=\nu\bigl(\mathcal C_T(U_0,\ldots,U_k)\bigr)\in[0,+\infty].
\]
This is infinite when $T$ contains the local point.  Extend $A$,
degree and $h$ additively to effective cycles of pure dimension.

For an unrestricted independent hyperplane $Z$, we have
\begin{equation}\label{ap:unit}
 \nu\bigl(\mathcal C_T(Z,U_1,\ldots,U_k)\bigr)=0 .
\end{equation}
Indeed for wholly unrestricted independent rows $Z,V_1,\ldots,V_k$
the valuation is zero by primitivity.  Replace $V_i$ by
$V_i-V_i(\boldsymbol\alpha)Z/Z(\boldsymbol\alpha)$.  Adding a
multiple of a row to another preserves the Chow form.  It preserves
its zero set, and the proportionality factor is constant since
a polynomial in the multiple with a polynomial inverse is constant.
The transformed rows through $\boldsymbol\alpha$ have integral
coefficients for the Gauss valuation, as $Z(\boldsymbol\alpha)$
is a unit.  A positive valuation in \eqref{ap:unit} would persist
after this substitution, a contradiction.

In particular $U_1,\ldots,U_k$ cut a finite section on $T$.  In
an algebraic extension of the valued field generated by the
coefficients of $U_1,\ldots,U_k$, choose the section points before
adjoining the variables of $Z$ and $U_0$. Extend the valuation to
these last two independent sets of variables by the Gauss rule.
Normalize the section points $z_i$
to have minimum coordinate valuation zero, and put
\[
 b_i=\min_{1\le j\le s}\nu(z_{ij}-\alpha_jz_{i0}).
\]
The factor $A$ in the Chow factorization is a unit by
\eqref{ap:unit}.  Taking $U_0$ with fresh indeterminates and using
multiplicativity gives
\begin{equation}\label{ap:sum}
 A(T)=\sum_i b_i,\qquad b_i\le A(W)\quad\text{whenever }T\subseteq W .
\end{equation}
For the inequality it suffices to consider $b_i>0$.  Then $z_{i0}$
is a unit.  Use new indeterminates in the definition of $A(W)$
and replace $\boldsymbol\alpha$ by $z_i/z_{i0}$.  The substituted
Chow form vanishes and the changes in its coefficients have
valuation at least $b_i$.  This proves the inequality even for a
section with multiple points.

For $f$ as in Lemma~\ref{ap:cut}, put $T_f=\sum_B n_B B$.  Evaluate
\eqref{ap:prod} at $U_1,\ldots,U_k$.  The unit factor gives
\begin{equation}\label{ap:localcut}
 A(T_f)+\nu(c)=\sum_i\nu(f(z_i))
 \ge \sum_i\min\{b_i,\nu(f(\boldsymbol\alpha))\}.
\end{equation}
For positive $b_i$ compare $f(z_i)$ and
$z_{i0}^m f(\boldsymbol\alpha)$.  For $b_i=0$ use integrality.
The loss $\nu(c)$ is at most $\log|c|$ and is thus controlled
by the same estimate \eqref{ap:cutheight} as the height of the section.

\subsection{An auxiliary form and the minimizing variety}

Choose an integer $L>\max\{C_s,2(s+1)\}$ with $C_s$ as in
Lemma~\ref{ap:arithhilbert}.  Let $D$ be a positive integer to be
chosen, and set $m_r=L^rD$ for $0\le r\le s$.  For $a\ge1$ put
$t(T)=a\deg T+h(T)$.

\begin{lemma}\label{ap:aux}
There exists $c_0>0$ depending only on $s$ with the following
property for all sufficiently large $a$ in terms of $s,D,P$.
For every $Y$ of positive dimension there exist $0\le r\le s-\dim Y$,
varieties $X_i\supseteq Y$ of dimension $u=s-r$ and an integral
form $f$ of degree $m=m_r$ such that
\[
 f|_Y\ne0,\qquad \log\|q_Y f\|\le 2am,\qquad
 \nu(f(\boldsymbol\alpha))\ge c_0D^{u+1}\min_i t(X_i).
\]
\end{lemma}

\begin{proof}
Start with the ambient space.  After $r$ steps we have equations
of degrees $m_0,\ldots,m_{r-1}$ vanishing on $Y$.  The components
$X_i$ of their intersection containing $Y$ all have dimension
$u=s-r$.  Their number and degrees are bounded in terms of $s,D$
by B\'ezout.  When $r>0$, $\delta(X_i)\le m_{r-1}$.

For $X=X_i$, average the number of points of $q_X(V_m(\Z))$ in
a ball of radius $\exp(am)/2$ over centers in a fundamental domain
of this lattice.  The mean is the volume divided by the covolume.
By \eqref{ap:covol} and Lemma~\ref{ap:arithhilbert} some ball
therefore contains a number of points whose logarithm is at least
\[
 am H_X(m)+\mathcal H_X(m)-O_{s,D}(1)
 \ge c_1 m^{u+1}t(X)-O_{s,D}(1)
\]
with $c_1>0$ depending only on $s$.  Choose one integral lift
of each lattice point in that ball.  Evaluate the lifts at
$\boldsymbol\alpha$ modulo $P^N$, with
\[
 N=\left\lceil c_1m^{u+1}t(X)/(3\log P)\right\rceil .
\]
There are more than $P^N$ points once $a$ is sufficiently large,
uniformly in $X$ since $t(X)\ge a$.  Two evaluations agree.
The difference $f_i$ of the lifts restricts nontrivially to $X$
and satisfies
\[
 \|q_Y f_i\|\le\|q_X f_i\|\le\exp(am),\qquad
 \nu(f_i(\boldsymbol\alpha))\ge c_1m^{u+1}t(X)/3 .
\]
Evaluation only uses the chosen lifts.

If there are $b$ components, one can choose
$f=\sum_i v_i f_i$ with $v_i\in\{0,\ldots,b\}$ nonzero on every
$X_i$.  For each $i$ at most one choice of $v_i$ is bad with the
other coefficients fixed, and $b(b+1)^{b-1}<(b+1)^b$.  Thus
$\|q_Y f\|\le b^2\exp(am)\le\exp(2am)$, and the valuation bound
holds with $c_0=c_1/3$.  If $f$ vanishes on $Y$, adjoin it to the
equations.  Each component containing $Y$ is cut in codimension one.
Any new component containing $Y$ lies in an old one containing
$Y$.  When $u=\dim Y$ the only possible component containing $Y$
is $Y$ itself.  Thus a form as claimed occurs by that step.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:approx}]
Fix $B=16L^s$, $\eta=c_0/B^s$ and choose $D$ large enough for
$\eta D\ge\max\{1,2M\}$.  For $a$ sufficiently large, minimize
\[
 S(T)=(BD)^{\dim T}t(T)
 \quad\text{subject to}\quad A(T)\ge\eta D S(T)
\]
over irreducible varieties.  The ambient space qualifies.  With
$S(T)\le a(BD)^s$ the degrees and heights of the primitive Chow
forms are bounded.  There are only finitely many such forms, and
they determine the varieties.  Thus a minimizer $Y$ exists, and,
writing $k=\dim Y$, we have $\deg Y\le (BD)^{s-k}$.

Suppose $k>0$.  Apply Lemma~\ref{ap:aux} and among the $X_i$
choose $X$ minimizing $S(X)$.  Then
$\nu(f(\boldsymbol\alpha))\ge\eta D S(X)$ since $u\le s$.
We claim
\[
 \sum_i\min\{b_i,\nu(f(\boldsymbol\alpha))\}\ge\eta D S(Y)
\]
for the section points of $Y$.  If $S(X)\ge S(Y)$, both
$\sum b_i=A(Y)$ and the truncation threshold are at least the
required lower bound.  If $S(X)<S(Y)$, minimality gives
$A(X)<\eta D S(X)$, so by \eqref{ap:sum} every $b_i$ is below the
threshold.

Extend $S,t$ by additivity to the section $Y_f$.  By
\eqref{ap:prod} and \eqref{ap:cutheight}, with $e=\deg Y$,
\[
 \log|c|+t(Y_f)\le ame+mh(Y)+2ame+O_{s,D}(1)\le 4m\,t(Y).
\]
The bound on $\deg Y$ allows a uniform choice of the threshold
for $a$.  Hence
\[
 \begin{aligned}
 S(Y_f)&\le\frac{4m}{BD}S(Y)\le\frac14 S(Y),\\
 A(Y_f)&\ge \eta D S(Y)-4m\,t(Y)
             \ge(\eta D-1/4)S(Y),
 \end{aligned}
\]
where the second estimate uses \eqref{ap:localcut} and $k\ge1$.
As $\eta D\ge1$, we have $A(Y_f)\ge\eta D S(Y_f)$.
By additivity some component of $Y_f$ must satisfy the constraint,
contradicting minimality.  This proves $k=0$.

At least one point of $Y$ has positive $b_i$, hence has nonzero
first coordinate.  Irreducibility over $\Q$ gives a single orbit
of affine points $(1:\tau\beta)$, of size $d=\deg Y\le(BD)^s$.
For a nonintegral affine vector the corresponding normalized $b_i$
is zero.  For an integral one the affine coordinates already have
the required normalization.  Consequently $A(Y)=\sum_\tau B_\tau$.
The primitive Chow form is a rational multiple of the product of
the $d$ linear forms with coefficients $(1,\tau\beta)$.  Taking
Gauss norms at finite places and using the product norm comparison
at infinity, the product formula gives
\[
 h(Y)=d\,\mathsf h(1:\beta)+O_{s,D}(1).
\]
The constraint for $Y$ now yields \eqref{ap:approx} for sufficiently
large $a$.  The absolute conjugates split into orbits over the
specified copy of $E$.  Choosing a representative in an orbit with
average at least the absolute average proves the assertion over
$E$.  If any precision is infinite, a sufficiently large finite
cutoff still gives both claimed inequalities.
\end{proof}

\begin{lemma}\label{ap:clear}
For any algebraic vector $\beta$ there is a nonzero algebraic integer
$c$ such that all $c\beta_j$ are integral and
\[
 \mathsf h(1:c:c\beta)\le\mathsf h(1:\beta)+1 .
\]
\end{lemma}

\begin{proof}
Let $K=\Q(\beta)$, $d=[K:\Q]$, and let $\mathfrak a\subseteq\OO_K$
be the ideal of all $x$ with $x\beta_j$ integral for every $j$.
The finite part of $\mathsf h(1:\beta)$ equals
$d^{-1}\log\mathrm N\mathfrak a$.  Minkowski's first theorem in
the lattice of $\mathfrak a^n$ gives a nonzero $c_n$ in that ideal
with $|\sigma(c_n)|\le C_K(\mathrm N\mathfrak a)^{n/d}$ at every
complex embedding.  Take $c=c_n^{1/n}$ for $n$ so large that
$C_K^{1/n}\le\exp(1)$.  The $n$th powers show that $c$ and $c\beta_j$
are integral.  At each archimedean embedding, adjoining $c$ and
replacing $\beta$ by $c\beta$ increases the local logarithmic
maximum by at most $1+d^{-1}\log\mathrm N\mathfrak a$.
The finite contribution is now zero, proving the bound.
\end{proof}

\section{Window comparisons used in the proof}\label{sec:windows}
We specify the inputs from the arithmetic tensor formalism.
This also fixes the normalizations in the passage between local
costs and heights. We use the test systems of \cite[\S\S4.2--4.5,
5.1]{ASH}, with the torsion and exact readings allowed there,
and their simultaneous construction in \cite[\S6]{EMW}.

\subsection{Readings}
A context has finitely many variables on finite alphabets, each
with a prescribed angular sector. A value is a function on the
assignments, of a type allowing dependence on variables whose sectors
are contained in its sector. The tests used in the product formula
have a body of taps, including separating taps. On a value of type
\(I\), a tap at height \(a\) reads the whole value there. An ordinary
window reads a field-valued function over an interval of positive
frequencies \([l,u]\), with a specified top. One can restrict either
reading to a subsector. The sector mass is denoted by \(\omega(I)\)
as in \cite[\S4.2]{ASH}. We take the endpoints from a common countable
dense set as in \cite[\S5.1]{ASH}.

With \(\Pi\) the cone value and \(s(F)\) the seed value of a probe,
the cost of appending \(F(x)\) in context \(\mathcal C\) is
\[
       \Pi(\mathcal C[F(x)])-\Pi(\mathcal C)-s(F).
\]
For a list, fresh seeds are disjoint and the increments telescope.
A reading is supplied if this cost vanishes also in every extension.
One may insert and then remove supplied readings in a comparison
(the cut rule). The symbol \(G\le F\) for probes means that supply
of \(F\) implies supply of \(G\). On a common port one can add
arguments with supplied readings, and use the homomorphism and
decoupling rules of \cite[\S4.3]{ASH}. In particular, for two
independent contexts with arguments \(x,y\) of the same type,
the cost of \(G(x+y)\) on their product is at least the cost of
\(G(x)\) on the first context. We use this only while the contexts
are independent.

A tap supplies all lower taps and allows evaluation at that level
of any function of the tapped variables of the permitted type. On
a full sector, raising a tap from \(a\) to \(a+h\), \(h\ge0\),
costs at most \(\omega(I)h\) times the entropy of its value on
uniform assignments. For a fresh uniform variable with just its
initial tap the cost is \(\omega(I)h\) times the logarithm of the
alphabet size. The same rules apply to exact taps on finite subsets
of lattices by the finite modulus approximation in \cite[\S5.1]{ASH}.

\subsection{Local values and the product formula}
Let \(F/\Q\) be a totally imaginary finite Galois field containing
the arguments of the windows. For a test \(T\), write \(C_F(T)\)
or simply \(C(T)\) for the value at scale zero, including the body.
At scale \(\kappa>0\) and a finite place \(w\) write \(W_{F,w}(T)\)
for a value in one local system, and \(\overline W_{F,w}(T)\)
for its mean. The local degree weight is denoted by \(n_w\).
All the assertions below use the choices fixed in
\cite[\S5.1]{ASH}. Local identities of readings are applied in a
single system before taking means.

For integral tests \(W_{F,w}(T)\le C_F(T)\), with equality for tests
of taps alone. The values are jointly convex in the sites of the
body and the tops of the readings. The zero scale value is positively
homogeneous in these parameters. If the other data are unchanged,
the recession inequality is
\begin{equation}\label{win:recession}
 W_{F,w}(\xi+\xi')\le W_{F,w}(\xi)+C_F(\xi').
\end{equation}
At actual frequency \(t\), replacing a window argument \(x\) by
\(Dx\) to clear a denominator raises its required top by
\(\kappa\nu_w(D)/t\) at positive scale and by zero at scale zero.
The comparison \eqref{win:recession} includes such tests.
With a tap at the floor, a local calculation only requires
integrality at the place in question.

Let \(\mathcal S\) contain all places of nonintegrality and be finite.
For window tops constant on each of finitely many rectangles the
product formula \cite[(5.1)]{ASH} gives
\begin{equation}\label{win:pf}
 \sum_{w\in\mathcal S}n_w\big(C_F(T)-\overline W_{F,w}(T)\big)
 \le \sum_{w\mid\infty}n_w
         \big(C_F(T'_w)-C_F(T)+F_w(T)\big).
\end{equation}
Here \(T'_w\) and the sum \(F_w(T)\) of the charges are specified
window by window. Taps are unchanged and have no charge. For an
ordinary window on \([l,u]\) with argument \(x\) of type \(I\)
the following are the two choices we need.
\begin{itemize}
\item In mode M, \(x\) is integral and the window covers the
whole sector. The top stays fixed and the charge is
\[
 \kappa\omega(I)(l^{-1}-u^{-1})
 \left(\tfrac12\log(1+\mathbb E|x|_w^2)+\psi(u/l)\right),
\]
where
\[
 \psi(s)=\frac{s(1-\gamma+\log(s/(s-1)))+\log(s-1)}{2(s-1)} .
\]
The expectation is over assignments.
\item In mode R, choose \(V_w\) such that \(|x|_w\le\exp(V_w)\)
uniformly. The top at \(t\) changes by \(\kappa V_w/t\), at charge
\(\kappa\omega(I)(\log 5)/l\).
\end{itemize}
We use the same mode at all infinite places for each window.
The joint estimate of \cite[Theorem~5.1]{ASH} is used separately
for groups of markers in Section~\ref{vol:section}.

\subsection{Units and local precision}
For \(b>0\), let \(T_b\) multiply frequencies by \(b\), dividing sites
and depths by \(b\). Use the common invariant mean over \(b\) of the
reported values \(b C_F(T_b)\) and \(b\overline W_{F,w}(T_b)\), as
in \cite[\S5.1]{ASH}. We retain the same symbols for these means.
This preserves \eqref{win:pf} and \eqref{win:recession}, and yields
\[
 C_F(T_b)=C_F(T)/b,\qquad
 \overline W_{F,w}(T_b)=\overline W_{F,w}(T)/b.
\]
In particular, at scale zero with a fresh variable tapped at zero,
a common dilation of frequency alone does not change the value.
In Sections~\ref{fx:section} and~\ref{rec:section} we divide all
costs on a single sector by its angular mass.

The relative frequency is \(t/\kappa\) at positive scale, and
the energy is this number times the height above the floor.
It is invariant under the preceding change of units.
We invoke the arithmetic jets of \cite[Theorem~6.8]{ASH}
on finite lists. To use orders at most \(J\) at \(w\mid p\),
take an integer \(n\) bounding every energy in units of \(\log p\),
then a precision \(L\ge J+n-1\) and a root index \(m>L\)
with \(p^{m-L}\ge n\). The resulting probes at greater precision
are pulls under reduction. In particular the first layer is an
ordinary window. If \(d_w\) denotes the valuation of a uniformizer
and a lift \(\sigma\) of residue Frobenius is chosen, a jet of
order \(j\) on a band supplies the first layer on the image band
obtained by multiplying frequencies by \(p\), with the argument
acted on by \(\sigma\), as long as the latter energy is at most
\(j d_w\). At order one this is an equality of probes. These
statements apply with the floor tap and on the corresponding
local factor as in \cite[Theorem~6.8(ii),(iii),(v)]{ASH}.

\section{Reading a fixed alphabet on a positive proportion of bands}
\label{fx:section}

We first show that a single injective algebraic function on a finite
alphabet gives the full cost of the alphabet at scale zero.  The number of
bands needed will depend on the size of the alphabet alone once the
band parameters are fixed.  This uniformity lets us use algebraic
approximations of arbitrarily large degree in the local argument.

Throughout this section we divide costs by the mass of the common
sector and use the dilation convention of Section~\ref{sec:windows}.
Fix $\delta>0$, a closed interval $J\subset [0,\delta]$ of length
$w>0$, a density $0<\gamma\le 1$ and an integer $b\ge 1$.  For a positive
integer $X$ put
\begin{equation}\label{fx:table}
 K\subseteq\{0,\ldots,X-1\},\qquad |K|\ge\gamma X,\qquad
 \mathcal U=\bigcup_{k\in K}\exp(k\delta+J),\qquad U=\exp(X\delta).
\end{equation}
The variable $y$ is uniform on a set $\mathcal Y$ of $s\le b$ letters,
independent of the other variables, with just its tap at zero.
We write $(x,h)$ for the ordinary windows on $x(y)$ with top $h$
on all the bands of \eqref{fx:table}.  Put $L=\log s$.

\subsection{Sampling a semilinear orbit}

\begin{lemma}\label{fx:orbit}
Given $b$ and $0<\eta\le 1$, there is a positive integer $M$ with the
following property for every sufficiently large integer $N$.
Suppose that $T$ is an invertible semilinear operator on a vector space
of dimension at most $b$ over a field, and $z$ is a vector. If
$S\subseteq[0,N)\cap\Z$ satisfies
\[
 \#\{n\in S:n\equiv a\bmod M\}\ge \eta N/M\qquad (0\le a<M),
\]
then the $T^nz$ with $n\in S$ span the entire orbit
$\{T^nz:n\in\Z\}$.
\end{lemma}

\begin{proof}
Assume $z\ne0$. First let $S'\subseteq[0,N)\cap\Z$ have size at
least $\rho N$, where $\rho>0$ is fixed.  Some nonempty subset of $S'$
spans, through its orbit vectors, a space invariant under $T^i$ for
some $1\le i\le C(b,\rho)$.  To see this, write $B$ for the span for
$S'$ and take $D=\lceil4/\rho\rceil$.  If $m(x)$ counts the occurrences
of $x$ in the translates $S',S'+1,\ldots,S'+D$, then
\[
 \sum_x m(x)(m(x)-1)\ge
 \frac{(D+1)^2|S'|^2}{N+D}-(D+1)|S'|.
\]
For $N\ge D$, averaging over ordered pairs of distinct translates
gives $1\le i\le D$ with $|S'\cap(S'-i)|\ge\rho^2 N/4$.
If $T^iB\ne B$, the vectors indexed by this intersection lie in
$B\cap T^{-i}B$, a proper subspace of $B$. Repeat on the intersection.
The dimension can decrease fewer than $b$ times, with the new lower
density bound at each step determined by the old one. This proves the
assertion.

Start with $M_0=1$, and for $0\le j<b$ let $M_{j+1}$ be a common
multiple of $M_j$ and all positive integers at most
$C(b,\eta/M_j)$.  Take $M=M_b$.  The hypothesis holds with any $M_j$
in place of $M$, by summing over classes.  Start with $B_0=0$.
If $B_j$ lies in the sampled span and is invariant under $T^{M_j}$
but misses an orbit vector, it misses all vectors in the corresponding
class modulo $M_j$.  That class contains at least $\eta N/M_j$
sampled indices.  The assertion just proved gives a nonzero subspace
spanned by some of these vectors and invariant under $T^{M_{j+1}}$.
Adding it to $B_j$ increases the dimension and preserves invariance
under $T^{M_{j+1}}$.  At most $b$ steps suffice.
\end{proof}

\begin{lemma}\label{fx:bands}
For $b\ge2$ and $X$ sufficiently large in terms of
$\delta,J,\gamma,b$, there are a rational prime $Q\le U$ and
$b-1$ unions $V_1,\ldots,V_{b-1}$ of bands from \eqref{fx:table},
with $\sup V_i<\inf V_{i+1}$, having the following property.
Let $k=\mathbb F_{Q^f}$ for any $f\ge1$ and let
$\varphi$ act on $k^s$ by raising each coordinate to the power $Q$.
For each $V_i$, each $1\le t<Q$ and each $z\in k^s$,
\begin{equation}\label{fx:span}
 \operatorname{span}_k\{\varphi^{-n} z:n\ge0,\ Q^nt\in V_i\}
   =\operatorname{span}_k\{\varphi^j z:j\in\Z\}.
\end{equation}
\end{lemma}

\begin{proof}
Put $a=b-1$ and $R=X\delta$.  Divide the ordered set $K$ into $a$
successive groups, discarding one index between groups so that each
group retains at least $\gamma X/(2a)$ members for large $X$.
Let $V_i$ be the bands of group $i$ and $A_i$ the union of the middle
halves of the intervals in $\log V_i$. Thus $A_i\subset[0,R]$ and
$|A_i|\ge cR$ for $c=\gamma w/(4a\delta)$.  Apply
Lemma~\ref{fx:orbit} with $\eta=c/8$ to obtain $M$. Choose a finite
set of primes, writing $T_Q=M\log Q$, so that
\[
 T_Q>2w,\qquad \sum_Q \frac{w}{8T_Q}>\frac{16a}{c^2}.
\]
This is possible by divergence of the sum of reciprocals of primes.
The list is fixed before $X$ is chosen, so all its primes are at most
$U$ for large $X$.

Suppose that for each prime on the list, some phase modulo $T_Q$
has fewer than $2\eta R/T_Q$ lifts in $\log V_i$ for some $i$.
Assign that prime to one such group. On the circle of length $T_Q$
choose an interval of length $w/8$ lying within distance $w/4$ of
the exceptional phase, using a fixed finite grid of possible centres.
Write $f_Q$ for its periodic indicator. For each phase in this
interval, translating its lifts in $A_i$ by the same amount of
absolute value less than $w/4$ gives distinct lifts of the exceptional
phase in $\log V_i$. Hence
\[
 R^{-1}\int_{A_i} f_Q(t)\,dt\le 2\eta\,\frac{w}{8T_Q}.
\]
One group has assigned primes with
$\lambda=\sum w/(8T_Q)>16/c^2$. Sum just over these primes and put
$F_*=\sum f_Q$.  Two distinct periods have irrational ratio by
unique factorization.  The average of each product $f_Qf_{Q'}$ for
$Q\ne Q'$ therefore tends to the product of its averages, as follows
by approximating the interval indicators from both sides by continuous
functions and then using trigonometric polynomials. Thus
\[
 \frac1R\int_0^R(F_*-\lambda)^2\,dt\le\lambda+o(1).
\]
The error is uniform because the prime list and all grids are finite.
On the other hand $R^{-1}\int_{A_i}(\lambda-F_*)\,dt\ge
(c-2\eta)\lambda$, contrary to Cauchy--Schwarz for large $R$.

We have found one $Q$ for which every phase has at least
$2\eta R/T_Q$ lifts in each group.  Take the phases
$\log t+j\log Q$ for $0\le j<M$.  The set of indices in
\eqref{fx:span} lies in $[0,N)$ with $N=\lfloor R/\log Q\rfloor+1$,
and contains at least $\eta N/M$ indices in each class modulo $M$.
Lemma~\ref{fx:orbit} applied to $\varphi^{-1}$ proves \eqref{fx:span}.
\end{proof}

\subsection{Recovering the residue classes one level at a time}

\begin{proposition}\label{fx:global}
Let $F/\Q$ be a totally imaginary finite Galois extension.
If $x:\mathcal Y\to F$ is injective and $X$ satisfies the bound in
Lemma~\ref{fx:bands}, then the value at scale zero satisfies
\begin{equation}\label{fx:globalcost}
 C_F(x,h)=hL\qquad (h\ge0).
\end{equation}
The bound for $X$ is independent of $F$ and $x$.
For $s=1$ the equality holds for every $X$.
\end{proposition}

\begin{proof}
We can assume $s\ge2$ and clear denominators by one nonzero integer,
which does not change the windows at scale zero. Use $Q,V_i$ from
Lemma~\ref{fx:bands}.  Choose any place $\mathfrak q\mid Q$ of $F$,
write $\nu(Q)=\log Q$, take a uniformizer $\pi$ with $d=\nu(\pi)$
and write $k=\mathbb F_{Q^f}$ for the residue field. We work in any
one of the local systems at positive scale $\kappa=1$.  Nothing
requires $Q$ to be unramified in $F$.

\smallskip
\noindent\emph{One residue class.}
Let $u$ take values in $\OO_{F_{\mathfrak q}}$ on $\mathcal Y$, with
residue vector $z\in k^s$.  Suppose that $u(y)$ is tapped at $a$
and that its windows on one $V_i$ are supplied to $a+D$, where
$D>0$ and $UD\le d$. Then the residue of $u(y)$ is tapped at $a+D$.
Indeed, partition $[1,Q)$ into finitely many intervals on which the
set of indices $n$ in \eqref{fx:span} is constant, ignoring endpoints.
Choose a lift $\sigma$ of $\varphi$ in the decomposition group at
$\mathfrak q$.  The equality for equal orders in
\cite[Theorem~6.8(iii),(v)]{ASH} carries the window on $u$ at
$Q^nt$ to the window on $\sigma^{-n}u$ at $t$ with the same top
and floor. The energy $Q^ntD$ is at most $d$. By \eqref{fx:span},
on each interval integral lifts of residue field coefficients supply
all the windows on $\sigma^j u$ at $t$, $0\le j<f$.
In fact the linear combinations agree modulo $\pi$ simultaneously
on all letters. The differences divided by $\pi$ are functions of
$u$ and so are tapped at $a$.  The scalar rule
\cite[Theorem~6.8(ii)]{ASH} at order one reduces the required
height above the floor by $d/t\ge D$ for a multiple of $\pi$.
This justifies replacing the combinations by the desired functions.

Moving the window on $\sigma^ju$ at $t$ down to $Q^{-j}t$ by the
same Frobenius equality supplies the window on $u$ there.
The resulting interval $[Q^{1-f},Q]$ is a full simple band for $Q^f$.
The first assertion of \cite[Theorem~6.8(vi)]{ASH} with order one
identifies this probe with the residue tap at $a+D$.  This assertion
is an equality of probes and applies to arbitrary input distributions.

All the local functions in this argument can be computed at a common
finite precision.  For the finitely many bounded energies used in
a comparison choose $n$ with $n\log Q$ at least their maximum, then
precision $l\ge n$ and root index $m>l$ with $Q^{m-l}\ge n$ as in
\cite[Theorem~6.8]{ASH}.  Increase $l$ if necessary to distinguish
the different values of each finite table. Local integral values
can be lifted to global integers of $F$ at this precision.
The decomposition group acts at the chosen place, and quotients
known to be integral are formed before choosing the lifts.

\smallskip
\noindent\emph{Successive residues.}
List the distinct valuations of the nonzero differences of the
letters as $a_1<\cdots<a_m$, all nonnegative. Let $\mathcal P_i(y)$
record the class of $y$ under
$\nu(x(y')-x(y))>a_i$, and let $\mathcal P_0$ be constant.
Each step strictly refines the preceding partition, since some pair
has difference of valuation exactly $a_i$. Thus $m\le s-1$, and
$\mathcal P_m$ determines $y$. Choose a representative in each class
and let $x_i(y)$ be its $x$ value. With $\lambda_i=\pi^{a_i/d}$,
\[
 x=x_0+\sum_{i=1}^m\lambda_i u_i,\qquad
 u_i=(x_i-x_{i-1})/\lambda_i\in\OO_{F_{\mathfrak q}}.
\]
Here $u_i$ is determined by $\mathcal P_i$. Within one class of
$\mathcal P_{i-1}$, distinct children have representatives whose
difference has valuation $a_i$. Consequently $\mathcal P_{i-1}$
and $u_i\bmod\pi$ together determine $\mathcal P_i$.

Take the first $m$ groups and choose
$\sup V_i<t_i<\inf V_{i+1}$ for $1\le i<m$.  Define
\[
 B_1=a_1,\quad B_{i+1}=B_i+\frac{a_{i+1}-a_i}{t_i},
 \qquad h_i=H-B_i,\qquad r_i(t)=h_i+\frac{a_i}{t}.
\]
On $V_i$, $r_i(t)\le r_1(t)\le H$ and $r_i(t)<r_j(t)$ for
every $j\ne i$.  Indeed
$r_{j+1}(t)-r_j(t)=(a_{j+1}-a_j)(1/t-1/t_j)$.
By compactness we may fix $D>0$, independent of $H$, with
\begin{equation}\label{fx:gap}
 UD\le d,\qquad
 r_i(t)+D\le r_j(t)\quad(t\in V_i,\ j\ne i),\qquad
 h_i+D\le h_{i-1}\quad(i>1).
\end{equation}
Let $H>B_m+D$.

Let $\mathcal R$ consist of the windows on $x$ with top $r_i(t)$
on $V_i$. For $0\le z\le H$ denote by $G(z)$ their joint value
with taps on each $\mathcal P_j$ at $(h_j-z)_+$.
With the initial tap at zero, a window on $\lambda_j u_j$ at top
$r_i(t)$ reads $u_j$ to $(r_i(t)-a_j/t)_+$ by the order one scalar
rule. This is $h_i$ when $j=i$ and at most $h_j-D$ otherwise.
Thus the extra taps at $z=0$ supply $\mathcal R$.
At $z=D$ we can subtract the constant and all terms with $j\ne i$
to obtain the windows on $u_i$ to $h_i$ on $V_i$. The tap on
$\mathcal P_i$ already gives $u_i$ at $h_i-D$. Raise the floor to
that level by \cite[Theorem~6.8(i)]{ASH}.  The preceding residue
argument supplies $u_i\bmod\pi$ at $h_i$. By \eqref{fx:gap},
$\mathcal P_{i-1}$ is available there too, so $\mathcal P_i$
is recovered at $h_i$.  It follows that
\[
 G(D)=G(0)\ge h_m L.
\]
The lower bound uses just the tap on $\mathcal P_m$, which determines
the fresh variable.

The function $G$ is nonincreasing and convex.  Indeed the cost is
convex and coordinatewise nondecreasing in the tap tops, and each
$(h_j-z)_+$ is convex.  The fixed window profiles can also be
approximated by rectangles, using the integrated bound for the
cost of a change of profile.  Thus $G(H)=G(0)$ by equality on the
first interval. At $H$ only the initial tap remains beside
$\mathcal R$. Raising its window tops to $H$ and including the
remaining bands gives cost at least $(H-B_m)L$.
Domination for integral tests now gives $C_F(x,H)\ge(H-B_m)L$.
The same argument works in the reported units of each dilation,
since the energies are unchanged.  By homogeneity at scale zero,
$C_F(x,h)\ge h(1-B_m/H)L$ for fixed $h\ge0$ and arbitrarily large
$H$.  The tap on $y$ at $h$ gives the opposite bound $hL$.
\end{proof}

\subsection{A fixed local alphabet}

Let $P$ be a rational prime splitting completely in the totally
imaginary finite Galois field $E$, and fix $v\mid P$ in $E$.
Identify $E_v=\Q_P$, with $\nu_P(P)=\log P$, and extend $\nu_P$
to $\overline{\Q}_P$. For all finite Galois extensions $F/\Q$
containing $E$ in a fixed algebraic closure use the same dilation
mean, at scale $\kappa=1$.  Let $\mathfrak u$ be an ultrafilter
containing every set $\{F:F\supseteq F_0\}$, which exists since
finite composita give the finite intersection property.  For a
local test $T$ put
\begin{equation}\label{fx:mean}
 W_F(T)=\sum_{\mathfrak p\mid v}\frac{n_{\mathfrak p}}{n_v}
       \overline W_{F,\mathfrak p}(T),
 \qquad W(T)=\lim_{F\to\mathfrak u} W_F(T),
 \qquad n_v=\frac{1}{[E:\Q]} .
\end{equation}
Here $n_{\mathfrak p}=[F_{\mathfrak p}:\Q_P]/[F:\Q]$, so that
$\sum_{\mathfrak p\mid v}n_{\mathfrak p}=n_v$.  No ramification
condition is imposed on $F/E$.

For $x:\mathcal Y\to\Z_P$ and tops in $[0,H]$, replace the entries
of $x$ by ordinary integers with errors of valuation greater than $UH$.
Any two choices give the same local windows at every $\mathfrak p\mid v$.
Indeed their difference is a multiple of a power of $P$ of valuation
greater than every energy, with the quotient available at the initial
tap. The scalar rule applies as above.  In particular
$0\le W_F(x,h)\le hL$ and the limit in \eqref{fx:mean} exists.
For each fixed local table the values are convex in $h$ and vanish at
zero, by using a single lift on each bounded interval. Thus their
ratios to $h>0$ are nondecreasing. The same conventions apply to
finitely many local functions and bands.

\begin{theorem}\label{thm:fixed}
For $X$ sufficiently large in terms of $\delta,J,\gamma,b$,
every table \eqref{fx:table} and every injection
$x:\mathcal Y\to\Z_P$ satisfy
\[
 \lim_{h\to\infty} \frac{W(x,h)}h=L .
\]
More precisely, for each $\epsilon>0$ there are a finite Galois
field $F_0\supseteq E$ and a height $H>0$ such that
\begin{equation}\label{fx:tail}
 L-\epsilon\le \frac{W_F(x,h)}h\le L
 \qquad(F\supseteq F_0,\ h\ge H).
\end{equation}
For fixed $X,E,P,v$ these choices can be made uniformly over $K$
and over all $x$ whose pairwise differences have valuations bounded
above by a prescribed finite constant.
\end{theorem}

\begin{proof}
Take $s\ge2$, the other case being immediate.  Write
$\mathcal Y=\{1,\ldots,s\}$ and $\alpha_j=x(j)$.
Choose $M>\max_{i\ne j}\nu_P(\alpha_i-\alpha_j)$, to be enlarged
below.  By Theorem~\ref{thm:approx}, using an additive parameter
at least one, there are an algebraic vector
$\beta=(\beta_1,\ldots,\beta_s)$ and finite real numbers $B_\iota$
indexed by the embeddings $\iota:K_0=\Q(\beta)\hookrightarrow
\overline{\Q}_P$ such that
\begin{equation}\label{fx:precision}
 \begin{split}
 0\le B_\iota &\le
       \max\{0,\min_j \nu_P(\iota\beta_j-\alpha_j)\},\\
 \sum_\iota B_\iota &\ge d M(1+A),\qquad
 d=[K_0:\Q],\qquad A=\mathsf h(1:\beta).
 \end{split}
\end{equation}
Here $\mathsf h$ is the absolute logarithmic projective height with
the maximum norm.  An infinite precision may be truncated at
$dM(1+A)$. For at least one embedding the precision exceeds every
$\nu_P(\alpha_i-\alpha_j)$ with $i\ne j$, so the $\beta_j$ are
distinct.  By Lemma~\ref{ap:clear} take a nonzero algebraic integer
$c$ such that all $c\beta_j$ are integral and
$\mathsf h(1:c\beta)\le A+1$.

Take $F_0$ to be a normal closure over $\Q$ of the compositum of
$E$ and $K_0(c)$. For any $F\supseteq F_0$ as in \eqref{fx:mean},
put $G=\Gal(F/\Q)$. For $g\in G$ use the integral alphabet
$z_g(j)=g(c\beta_j)$. Proposition~\ref{fx:global} applies with the
same $X$ for every $F,g$ and every choice of approximation. Set
\[
 D_\iota=\frac{B_\iota}{2U},\qquad H=\max_\iota D_\iota>0 .
\]
Apply mode M of the product formula \cite[\S5.1]{ASH} to $(z_g,H)$
with the finite places over $v$.  The argument is integral and
the windows have constant tops on the entire sector. The tops at
infinity are unchanged. By \eqref{fx:globalcost},
\begin{equation}\label{fx:loss}
 \sum_{\mathfrak p\mid v} n_{\mathfrak p}
   \bigl(HL-\overline W_{F,\mathfrak p}(z_g,H)\bigr)
       \le C_J(1+A),
\end{equation}
where $C_J$ is independent of $F,g,\beta,c,H$. Indeed at an
infinite place $u$ we have
\[
 \log\sqrt{1+\mathbb E_y |z_g(y)|_u^2}
 \le \tfrac12\log 2+\log\max\{1,\max_j|z_g(j)|_u\}.
\]
The weighted average of the second term is at most $A+1$ by
conjugation invariance of the height. The sum of
$l^{-1}-r^{-1}$ over the bands $[l,r]$ is at most one and all
ratios $r/l$ equal $\exp(w)$. Thus one can use
$C_J=1+\tfrac12\log 2+|\psi(\exp(w))|$, with $\psi$ as in mode M.
These bounds persist in the dilation mean.

For each $\mathfrak p\mid v$ fix an embedding
$\jmath_{\mathfrak p}:F\hookrightarrow\overline{\Q}_P$ inducing it.
Given $g$, put $\iota=(\jmath_{\mathfrak p}g)|_{K_0}$ and $D=D_\iota$.
We claim that
\begin{equation}\label{fx:recession}
 HL-\overline W_{F,\mathfrak p}(z_g,H)
 \ \ge\ D\left(L-\frac{\overline W_{F,\mathfrak p}(x,H)}{H}\right).
\end{equation}
For $D=0$ this follows from domination. Otherwise, the recession
inequality of \cite[\S5.1]{ASH}, with initial tap at zero, gives
\[
 \overline W_{F,\mathfrak p}(z_g,H)
    \le \overline W_{F,\mathfrak p}(z_g,D)+C_F(z_g,H-D)
    = \overline W_{F,\mathfrak p}(z_g,D)+(H-D)L.
\]
At top $D$ the largest energy is $UD$.  Since
$c'=\jmath_{\mathfrak p}(g(c))$ is integral,
\[
 \nu_P\bigl(\jmath_{\mathfrak p}(z_g(j))-c'\alpha_j\bigr)
      \ge \nu_P(c')+B_\iota\ge B_\iota>UD .
\]
The same inequality with the strict lower bound $UD$ holds for the
integer lifts of the $\alpha_j$ chosen through $H$. The difference
can be divided by a common uniformizer power of valuation greater
than $UD$ with integral quotient. Thus the windows on $z_g$ and
$c'x$ at $D$ coincide. The latter are supplied by those on $x$
at $D$, even if $c'$ is a nonunit. Convexity now gives
\[
 \overline W_{F,\mathfrak p}(z_g,D)
 \le \overline W_{F,\mathfrak p}(x,D)
 \le (D/H)\overline W_{F,\mathfrak p}(x,H),
\]
proving \eqref{fx:recession}.

For fixed $\mathfrak p$, the restrictions
$(\jmath_{\mathfrak p}g)|_{K_0}$ sample all $d$ embeddings equally
often.  Their mean $D$ is at least $M(1+A)/(2U)$ by
\eqref{fx:precision}.  The factor in parentheses in
\eqref{fx:recession} is nonnegative and independent of $g$.
Averaging \eqref{fx:loss} over $g$ therefore yields
\[
  \frac{M(1+A)}{2U} n_v
      \left(L-\frac{W_F(x,H)}H\right)\le C_J(1+A).
\]
Choose $M$ large enough that $2UC_J/(Mn_v)<\epsilon$.
Monotonicity of the ratio proves \eqref{fx:tail}. For each $h\ge H$
that estimate passes to the limit \eqref{fx:mean}.

Finally, the tuples with pairwise difference valuations bounded above
by a fixed constant form a compact subset of $\Z_P^s$.  Each choice
of $F_0,H$ works on the neighbourhood obtained by perturbing each
coordinate by an element of valuation greater than $UH$. This follows
at $H$ from the finite precision description and then at all larger
tops by monotonicity.  Take a finite subcover, the compositum of
the fields and the maximum of the heights.  There are only finitely
many $K$ for the given $X$, so the same argument finishes the proof.
\end{proof}

\section{Recovery from varying observations}\label{rec:section}

An observation can change at every frequency band. We prove that a
positive upper Banach density of bands distinguishing each pair of letters suffices
for recovery. The sets of bands for different pairs need not intersect.
This last point will allow us to use rows from different lattices.

We use the context, tap, supply and cost conventions of
\cite[Sections~4.2--4.5 and 5.1]{ASH}. Fix a permitted sector $I$ and
divide costs on this sector by its angular mass $\omega(I)$ throughout
this section. A full reading at height $h$ means a tap at $h$ across
$I$. We use the common dilation mean of \cite[Section~5.1]{ASH}.
For a set $A$ of nonnegative integers put
\[
 d^*(A)=\limsup_{X\to\infty}\ \sup_{m\in\Z_{\ge0}}
       \frac{\#(A\cap[m,m+X))}{X},
 \qquad X\in\Z_{>0}.
\]

\begin{theorem}[Recovery]\label{thm:recovery}
Let $E/\Q$ be a totally imaginary finite Galois extension, $\mathcal Y$
a nonempty finite alphabet and $\delta>0$. On each band
\[
 I_n=[\exp(n\delta),\exp((n+1)\delta)],\qquad n\in\Z_{\ge0},
\]
give a finite, possibly empty, list of functions
$x_{n,j}:\mathcal Y\to E$. Assume that for any distinct $y,y'\in\mathcal Y$,
\begin{equation}\label{rec:separation}
 d^*\big(\{n:\text{some }j\text{ has }x_{n,j}(y)\ne x_{n,j}(y')\}\big)>0.
\end{equation}
Given $h,\epsilon>0$ and $n_0$, one can select finitely many of these
functions on bands with $n\ge n_0$, independently of the context, with
the following property. In any context in which a value $y$ of type $I$
in $\mathcal Y$ is tapped at zero and the selected ordinary windows on
$x_{n,j}(y)$ are supplied up to height $h$, adding a tap on $y$ at $h$
costs at most $\epsilon h$ at scale zero. The same assertion holds
with floor $b$ and top $b+h$ by common vertical translation.
More precisely, if $A$ denotes the selected window list, in a
context $\mathcal C$ with the floor tap we have
\[
 c_{\mathcal C}(\mathsf T_{b+h}(y))
       \le c_{\mathcal C}(A(y))+\epsilon h .
\]
Here $c_{\mathcal C}$ is the normalized cost at scale zero.
\end{theorem}

For example, suppose $\mathcal Y$ is a finite subset of $E^r$ and we
read the rows of a basis of $U_n\le E^r$ on the input column. It
suffices that for each fixed hyperplane $Z$ of the row space one has
$d^*(\{n:U_n\not\subseteq Z\})>0$. Indeed, take the annihilator of
the difference of two letters. The same argument applies after a fixed
conjugation of the input.

\subsection{Passing from a box to a context}

Here are the cost rules we will use. A supplied list can be adjoined
and removed by the cut rule. Successive increments telescope. A tap at
zero on a finite value $u$ can be raised to $h\ge0$ at cost at most
$h\operatorname{Ent}(u)$, with entropy computed under the uniform law
on assignments. For a fresh uniform variable on $M$ letters with just
its tap at zero the cost is $h\log M$. For independent contexts costs
of separate lists add. These statements follow from
\cite[Sections~4.2 and 4.3]{ASH}. Addition of supplied arguments at
the same window is allowed. At scale zero, multiplication of a window
argument by a nonzero algebraic constant preserves the reading in both
directions, by the scalar rule and the denominator convention of
\cite[Sections~4.5 and 5.1]{ASH}.

For a finite list $A$ of windows on linear forms, let $C_M(A)$ denote
its cost at scale zero on a fresh uniform column $z$ in
$\{0,\ldots,M-1\}^r$ with just its tap at zero. Write $hA$ for the
list with its tops multiplied by $h$, and $s\cdot A$ for the list
with frequencies multiplied by $s$ and the tops transported without
change of value. For $h,s>0$,
\begin{equation}\label{rec:units}
 C_M(hA)=h C_M(A),\qquad C_M(s\cdot A)=C_M(A).
\end{equation}
The first identity is positive homogeneity. For the second, the
dilation convention divides the value by $s$ when it multiplies
frequencies by $s$ and divides tops by $s$. Apply the first identity.
We apply \eqref{rec:units} only to a fresh variable.

\begin{lemma}[Box comparison]\label{rec:box}
Let $Y$ be an integer column of type $I$ tapped at zero, with $r$
coordinates of absolute value at most $m$. Suppose a context
$\mathcal C$ supplies $A(Y)$, where the tops are in $[0,h]$. For
$M>2rm$ and $\alpha=rm/M$ put
\[
 e_M=\alpha(1+\log(1/\alpha)+r\log 3),
\]
with $e_M=0$ if $\alpha=0$. The additional cost at scale zero of
tapping $Y$ at $h$ is at most
\begin{equation}\label{rec:boxbound}
     hr\log M-C_M(A)+h e_M .
\end{equation}
The bound holds in every extension supplying the same data.
\end{lemma}

\begin{proof}
In the product with the fresh box variable $z$, first attach $A(z+Y)$
and then tap $z+Y$ at $h$. The first list is interchangeable with
$A(z)$ by addition and cut. After making this exchange we have separate
contexts, so decoupling \cite[Section~4.3]{ASH} bounds the second
increment below by the desired cost on $Y$ alone. We can take the
tap in a finite abelian group large enough to distinguish all possible
sums. Thus the joint increment is at least $C_M(A)$ plus the desired
cost.

For the other bound, reindex $z$ by $z'=(z+Y)\bmod M$ coordinatewise.
This is a permutation in the sector conditional on the variables of
smaller sectors, as allowed in \cite[Section~4.3]{ASH}. It fixes all
old variables. The floor taps of $z$ and $z'$ can be exchanged using
the floor tap of $Y$, which we may first adjoin explicitly. Write
$z+Y=z'+Mu$. A tap of $z'$ at $h$, followed by a tap of $u$ at $h$,
supplies both requested readings. The floor already supplies $u$.
Conditionally on the old variables, $z'$ is uniform, each $u_i$ lies
in $\{-1,0,1\}$, and $\Pr(u_i\ne0)=|Y_i|/M$. Thus $\Pr(u\ne0)\le\alpha$.
Splitting off the event $u\ne0$ bounds its entropy by $e_M$. The joint
increment is at most $hr\log M+h e_M$. These two comparisons hold
before averaging, with every depth divided by the dilation factor and
the cost multiplied back by that factor. Taking the common mean proves
\eqref{rec:boxbound}.
\end{proof}

\subsection{Splitting the frequency bands}

We shall use the following elementary choice of heights twice.
Restricting to finitely many possible subintervals lets us fix a
uniform cost estimate before choosing the heights.

\begin{lemma}\label{rec:split}
Let $d,X\ge1$ be integers, $\delta>0$, $J=[c,c+w]\subseteq[0,\delta]$
with $w>0$, and $\varnothing\ne K\subseteq\{0,\ldots,X-1\}$. Suppose
$D\ge0$ and
\[
 a_{1,k}=0,\qquad a_{j+1,k}-a_{j,k}\ge L\exp(X\delta)
      \quad(1\le j<d,\ k\in K),\qquad L>16d^2D/w.
\]
There are $0=B_1<\cdots<B_d$, subsets $K_j\subseteq K$ with
$|K_j|\ge |K|/(2d)$, and closed intervals $J_j\subseteq J$ of length
$w/(2d)$, such that
\begin{equation}\label{rec:dominance}
 B_j-a_{j,k}/t>D+B_i-a_{i,k}/t
 \quad (i\ne j,\ k\in K_j,\ \log t\in k\delta+J_j).
\end{equation}
Each $J_j$ can be chosen from the grid of such intervals with left
endpoint in $c+(w/(16d^2))\Z$.
\end{lemma}

\begin{proof}
For $z\in J$ write $f_{j,k}(z)=B_j-a_{j,k}\exp(-k\delta-z)$.
When $j>i$, $(f_{j,k}-f_{i,k})'\ge (j-i)L$. Thus each maximum region
for a fixed index $j$ is an interval, possibly empty or a point, and
ties occur at only finitely many points. On $B_1=0$ minimize
\[
 \frac{1}{|K|w}\sum_{k\in K}\int_J\max_j f_{j,k}(z)\,dz
                  -\frac1d\sum_j B_j .
\]
This continuous function is bounded below by
$(\max B_j-\min B_j)/d-\max_{j,k}a_{j,k}$, hence attains its minimum.
At a minimizer let $\lambda_{j,k}$ be the lengths of the maximum
regions. Differentiation in $B_j$ is justified by the bound $1$
on the difference quotients of the maximum and uniqueness almost
everywhere. The equations for $j>1$, then the sum over $j$, give
$\sum_k\lambda_{j,k}=|K|w/d$ for all $j$. In particular each $j>1$
strictly beats $j-1$ somewhere, giving $B_j>B_{j-1}$.

Put $q=16d^2$ and $u=w/q$. Trim $u$ from both ends of each region.
On what remains the derivative bound gives a margin at least $Lu>D$
over each other index, integrating from the appropriate end. At least
$\lambda_{j,k}/u-8d-3$ grid intervals of length $8du$ fit inside this
trimmed region, a valid lower bound also for empty regions. For fixed
$j$ the total over $k$ is at least $|K|(8d-3)$. Since
$(8d-3)/(16d^2-8d+1)\ge1/(2d)$, one of the $q-8d+1$ grid choices
has the required number of occurrences.
\end{proof}

\subsection{Uniformity for changing local subspaces}

Fix a completely split prime $P$ of $E$ and a place $v\mid P$.
Use $\nu_P(P)=\log P$ and the averaged cost $W$ at scale one of
\eqref{fx:mean}, with its common dilation mean and cofinal
limit over Galois extensions. All local windows below use the copy of
$\Q_P=E_v$ in each completion over $v$. Algebra with local integral
values in any fixed comparison can be performed with integer
representatives to sufficiently high precision. Indeed the energies
are bounded and a difference of valuation greater than the maximum
energy is supplied by the floor. In particular at frequency $t$ a
window of top $s$ on $\alpha x$, for $\alpha\in\Z_P\setminus\{0\}$,
on a value tapped at zero is equivalent to a window of top
$(s-\nu_P(\alpha)/t)_+$ on $x$. These facts follow from
\cite[Theorem~6.8(i)--(iii)]{ASH} for order one. The energy bounds
are unchanged by the common dilation. The local comparisons hold in
every system before either averaging or taking the cofinal limit.

Let $y$ be a fresh uniform variable on a nonempty finite set
$\mathcal B\subseteq\Z_P^r$ with only its tap at zero, and let
$B=\log|\mathcal B|$. For a row space $U\le\Q_P^r$, put
$U^\circ=U\cap\Z_P^r$. We say that $U$ separates $\mathcal B$ modulo
$P^a$ if the values on $\mathcal B$ of an integral basis of $U^\circ$
are jointly injective modulo $P^a$. This condition is independent of
the basis. For $K\subseteq\{0,\ldots,X-1\}$, a closed interval
$J\subseteq[0,\delta]$ of positive length and a family
$\mathbf U=(U_k)_{k\in K}$, let $f(\mathbf U,K,J,h)$ be the cost
$W$ of reading an integral basis of $U_k^\circ$ on $y$ up to $h$
on $\exp(k\delta+J)$ for each $k\in K$.

\begin{proposition}\label{rec:uniform}
Fix an integer $a\ge1$, $\delta,J$ as above, $0<\gamma\le1$ and $\epsilon>0$.
For all sufficiently large integers $X$ there is $h_0(X)>0$ such
that
\begin{equation}\label{rec:uniformeq}
 f(\mathbf U,K,J,h)>h(B-\epsilon)\quad(h\ge h_0(X))
\end{equation}
whenever $|K|\ge\gamma X$ and each $U_k$ separates $\mathcal B$
modulo $P^a$.
\end{proposition}

\begin{proof}
We may assume $|\mathcal B|>1$. For a fixed table $f$ is convex in
$h$, vanishes at zero and is at most $hB$. Indeed on each bounded
range of heights the same integral representatives work for the
whole range, and we may use convexity of the test value. Put
\[
 F(\mathbf U,K,J)=\sup_{h>0}f(\mathbf U,K,J,h)/h
                 =\lim_{h\to\infty}f(\mathbf U,K,J,h)/h.
\]
Translating every logarithmic band by $v'$ replaces $f(h)$ by
$e^{-v'}f(e^{v'}h)$ by the dilation convention. Thus $F$ is
translation invariant, and deleting observations cannot increase it.

The possible spaces belong to the disjoint union of the compact
Grassmannians over $\Q_P$ in dimensions $0,\ldots,r$. In a chart
obtained by projecting onto a unimodular minor one can choose
continuous integral bases of $U^\circ$. Separation modulo $P^a$
is open and closed, and the finite precision observation above
makes the cost at any fixed height locally constant in the table.
Consequently $F$ is lower semicontinuous. For each fixed $X$ the
admissible tables form a compact space, including the finite choice
of $K$. Once $F>B-\epsilon$ holds on this space, the increasing
open sets defined by \eqref{rec:uniformeq} cover it as $h$ increases.
This gives the uniform threshold $h_0(X)$.

We prove the strict bound for $F$ by descending induction on a
lower bound $d$ for the dimensions of the spaces, starting at $r$.
At each step we allow all $J,\gamma,\epsilon$ as in the statement.
Suppose there are counterexamples with $X\to\infty$ and
$F\le B-\epsilon$. Extend the tables to sequences on $\Z$, filling
all unused positions by an isolated symbol $*$. On the compact
metrizable product of the indicated alphabet take a weak limit $\mu$
along a subsequence of the empirical measures of the $X$ translates
that place indices $0,\ldots,X-1$ at zero. The two boundary terms
in the translation of each empirical average have weight $1/X$, so
$\mu$ is shift invariant. The probability that position zero is active
is at least $\gamma$. Write $\Omega=\operatorname{supp}\mu$.
For every $\xi\in\Omega$ and finite set $K$ of its active positions,
\begin{equation}\label{rec:support}
 F(\xi|_K,K,J)\le B-\epsilon .
\end{equation}
Indeed, restrictions of translates of counterexamples approximate this
restriction in the product topology. Activity persists in a neighborhood
of these finitely many positions. Apply translation invariance, deletion
and lower semicontinuity.

If a particular active space $U$ has positive probability $\rho$ at
zero, then for each $X'$ some point of $\Omega$ has at least $\rho X'$
occurrences of $U$ in $[0,X')$, by taking expectations. There exists
$u\in U^\circ$ with $y\mapsto uy$ injective on $\mathcal B$.
Each nonzero difference excludes a proper hyperplane of $U$, so
one can avoid their finite union and scale to an integral row.
On all these occurrences the basis readings supply the same $uy$.
For $X'$ sufficiently large Theorem~\ref{thm:fixed} gives $F=B$ on
this subtable, contradicting \eqref{rec:support}. This proves the
case $d=r$. In the induction step, positive probability of dimensions
at least $d+1$ likewise contradicts the induction hypothesis on a
positive proportion of positions, using a smaller error. Thus all
active spaces on $\Omega$ have dimension $d$, since dimension is locally
constant. There are no atoms among the active spaces at any position.

Choose $N$ so large that
\[
 L_N=|\mathcal B|\log(N+1)<N\epsilon/4.
\]
Apply the grid prescription of Lemma~\ref{rec:split} to $J=[c,c+w]$
with $N+1$ indices. Fix $X'$ large enough for the induction hypothesis
on every grid interval with density $\gamma/(2(N+1))$ and error
$\epsilon/4$. Let $D>0$ be a common height threshold. Take
$\xi\in\Omega$ with at least $\gamma X'$ active positions $K$ in
$[0,X')$. Every neighborhood of $\xi$ has positive measure and the
finitely many equality conditions at $k\in K$ each have measure zero.
Hence there are points of $\Omega$ arbitrarily close to $\xi$ whose
spaces differ from $\xi_k$ at every $k\in K$.

For $k\in K$ choose a splitting
$\Z_P^r=\xi_k^\circ\oplus T_k^\circ$. Projection onto the first
summand gives an isomorphism from the integral lattice of any
sufficiently close space. For a space different from $\xi_k$ write
the inverse of this projection as
\[
 u\longmapsto u+\alpha_{i,k}L_{i,k}(u),\qquad u\in\xi_k^\circ,
\]
where $i$ indexes the nearby point, and $L_{i,k}:\xi_k^\circ\to
T_k^\circ$ is integral with at least one unit entry. Here
$a_{i,k}=\nu_P(\alpha_{i,k})$ is the minimum valuation of the matrix
of the component in $T_k^\circ$ and tends to infinity on approach
to $\xi_k$. Set $a_{0,k}=0$ and fix
$L>\max\{D,16(N+1)^2D/w\}$. Choose successively $N$ such points
$\xi^{(i)}$ so that $a_{i,k}-a_{i-1,k}>L\exp(X'\delta)$ for all
$k\in K$. Lemma~\ref{rec:split} with indices $0,\ldots,N$ gives
$B_0=0<B_1<\cdots<B_N$, subintervals $J_i$ and sets $K_i$. We use
only the sets for $1\le i\le N$. For $k\in K_i$ and
$\log t\in k\delta+J_i$ we have
\begin{equation}\label{rec:margin}
 B_i-a_{i,k}/t>D+
 \max\bigl(\{0\}\cup\{B_j-a_{j,k}/t:1\le j\le N,\ j\ne i\}\bigr).
\end{equation}
Also $a_{i,k}/t>D$ on the whole original band for every $i\ge1$.

Fix $H>D+B_N$, and write $h_i=H-B_i$. On $N$ independent copies
$y_i$ read the graph bases on $K,J$ to $H$, each copy using its own
point $\xi^{(i)}$. Also tap $\sum_i y_i$ at $H$. Its possible values
are determined by the counts of the letters, so this tap costs at
most $HL_N$. These readings supply the following list $\mathcal R$.
Keep the graph readings on each copy up to $h_i$. For $k\in K_i$,
choose $u\in\xi_k^\circ$ such that $v_{i,k}=L_{i,k}(u)$ is primitive
in $T_k^\circ$. On the indicated subinterval for $i,k$ include the
window
\begin{equation}\label{rec:difference}
    \sum_{j=1}^N\alpha_{j,k}L_{j,k}(u)y_j
             \quad\text{up to }h_i+a_{i,k}/t .
\end{equation}
It is available by summing the graph readings for $u$ and subtracting
$u\sum_j y_j$. The requested top is below $H$ by \eqref{rec:margin}.

Let $G(x)$ be the joint cost of $\mathcal R$ and taps of $y_i$ at
$(h_i-x)_+$ for $0\le x\le H$. Joint convexity and monotonicity in
the tap heights give convexity in $x$. The taps at $x=0$ supply
$\mathcal R$, since on the subinterval in \eqref{rec:difference}
\[
 h_j+a_{j,k}/t>h_i+a_{i,k}/t+D\qquad(j\ne i).
\]
Hence $G(0)=B\sum_i h_i$. At $x=D$ one can still subtract all the
terms with $j\ne i$ in \eqref{rec:difference}. The scalar rule gives
a window on $v_{i,k}y_i$ to $h_i$. Since $a_{i,k}/t>D$, the tap at
$h_i-D$ also supplies the correction term of each retained graph row
to $h_i$. We therefore have basis readings to $h_i$ for
\[
 U^+_{i,k}=\xi_k+\Q_P v_{i,k}.
\]
Primitivity in the integral complement gives a basis of the full
saturated lattice. The space has dimension $d+1$ and inherits
separation modulo $P^a$.

Keep only these readings on $K_i,J_i$ and the respective taps at
$h_i-D$. The resulting lists are on separate copies. Translate their
floors to zero, using the common vertical translation rule
\cite[Sections~4.4 and 5.3]{ASH}. By the induction hypothesis at the
height $D$ chosen before any of the graph matrices,
\[
 G(D)\ge \sum_i\big((h_i-D)B+D(B-\epsilon/4)\big)
       =G(0)-ND\epsilon/4.
\]
Convexity gives $G(H)\ge G(0)-NH\epsilon/4$. On the other hand,
\eqref{rec:support} and the single sum tap give
$G(H)\le NH(B-\epsilon)+HL_N$. Divide by $NH$ and let $H$ tend to
infinity with all $B_i$ fixed. The resulting inequalities contradict
$L_N<N\epsilon/4$, completing the induction.
\end{proof}

\subsection{A rational flag from a set of observations}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
We first obtain a finite integer label distinguishing a specified
pair of letters. Fix $y_0\ne y_1$ and choose one distinguishing
function $x_n$ on each band in the set in \eqref{rec:separation}.
View $x_n$ as a vector in $E^{\mathcal Y}$. Choose a rational
subspace $U\le\Q^{\mathcal Y}$ of least dimension such that
\[
 A_0=\{n:\ x_n\text{ has been chosen and }x_n\in E U\}
\]
has positive upper Banach density. Here $E U$ denotes the scalar
extension. Choose a basis of $U$ consisting of integer functions and
write its values as a column $Y(y)\in\Z^r$, where $r=\dim U$.
Then $x_n(y)=\chi_nY(y)$ for $n\in A_0$, with $\chi_n\in E^r$
a row. The label $Y$ distinguishes $y_0,y_1$. By minimality,
\begin{equation}\label{rec:nohyperplane}
 d^*\{n\in A_0:\chi_n z=0\}=0\qquad(0\ne z\in\Q^r).
\end{equation}

Choose a completely split prime $P$ in $E$ and $v\mid P$, so that
we may view the rows in $\Q_P^r$. For each nonzero rational column
space $H\le\Q^r$ record the projective class of $\chi_n|_H$ over
$\Q_P$, or an isolated symbol for zero. The product of all these
record spaces is compact and metrizable, since there are only
countably many $H$. On intervals of integers of length tending to
infinity with a proportion at least $\rho_0>0$ in $A_0$, take a weak
limit of the empirical probability measures of the records on $A_0$.
For each $H$, the isolated zero has limiting probability zero by
\eqref{rec:nohyperplane} applied to a fixed nonzero vector in $H$.
Almost every limiting record is therefore nonzero simultaneously on
all these spaces.

Starting with $H_0=\Q^r$, define $H_j$ to be the rational vectors of
$H_{j-1}$ annihilated by the projective functional recorded there.
The dimension strictly decreases until $H_d=0$. This defines a
measurable rational flag. Membership of a given vector in a kernel
is a closed condition on its projective coordinate, and the rational
vectors are countable. Some fixed flag has probability $\rho_1>0$.
Choose rational complements $H_{j-1}=C_j\oplus H_j$, with bases
of $C_j$, and rewrite $Y$ in these coordinates, clearing common
denominators and adjusting the $\chi_n$ inversely. This preserves
all the readings and the distinguishing property.

Fix a box side $M\ge2$, to be chosen sufficiently large for
Lemma~\ref{rec:box} on this new integer label. Write
$r_j=\dim C_j$ and $\mathcal B_j=\{0,\ldots,M-1\}^{r_j}$.
For a record giving the chosen flag, normalize the functional on
$H_{j-1}$ to be integral and primitive in the chosen coordinates.
It vanishes on $H_j$, so its restriction to $C_j$ is primitive and
is injective on $\mathcal B_j$. A difference of distinct vectors
in the box is a nonzero rational vector of $C_j$. This injectivity
is witnessed at some finite precision. By increasing $a$ we may
require simultaneous injectivity modulo $P^a$ on all the boxes on
a set of records of probability at least $\rho_1/2$.

For an actual row $\chi_n$, let $s_{j,n}$ denote the minimum of the
valuations of its coordinates in block $j$. For each prescribed gap
$T>0$, the following properties hold simultaneously on sets with
proportion at least $\rho=\rho_0\rho_1/4$ on arbitrarily long intervals:
\begin{enumerate}
\item Each block is nonzero. After a common scalar normalization of
that block to a primitive row, it is injective modulo $P^a$ on
$\mathcal B_j$.
\item $s_{j+1,n}-s_{j,n}>T$ for $1\le j<d$.
\end{enumerate}
Indeed, on each $H_{j-1}$ require the block $C_j$ of its normalized
representative to be primitive and injective modulo $P^a$, and every
later block to have valuation greater than $T$. These are open
projective conditions, independent of the unit used in normalization.
They contain the set of limiting records just found. The lower bound
for open sets under weak convergence and the factor $\rho_0$ give the
claim. Compatibility of the different restrictions is used here only
for actual rows. In particular $\rho$ is independent of $T$.
For any preassigned integer $X$ and starting index $n_0$, we can
therefore find $n_*\ge n_0$ and $K\subseteq\{0,\ldots,X-1\}$ with
$|K|\ge\rho X/2$ such that $n_*+k$ has these two properties for
$k\in K$. Cut a sufficiently long witnessing interval into segments
of length $X$ after dropping the initial indices below $n_0$ and
discard the last incomplete segment.

\medskip
\noindent\emph{Estimating the cost on the box.}
Fix $\zeta>0$. On the fresh uniform box
$z=(z_1,\ldots,z_d)\in\prod_j\mathcal B_j$ put
$B_j'=r_j\log M$ and $B=r\log M=\sum_jB_j'$.
Use Proposition~\ref{rec:uniform} for each $\mathcal B_j$ with
precision $a$, density $\rho/(4d)$, error $\zeta/d$ and every
interval from the grid of Lemma~\ref{rec:split} for $J=[0,\delta]$.
Choose $X$ sufficiently large, then a common height threshold $D>0$.
Only now choose $L>16d^2D/\delta$ and use the preceding segment
selection with $T=L\exp(X\delta)$.

Translate the selected bands by $-n_*\delta$ in logarithmic frequency
on the fresh box. This preserves their joint cost at scale zero by
\eqref{rec:units}. On band $I_k$ normalize the entire row to have
minimum valuation zero. The result takes the form
\[
 X_k(z)=\sum_{j=1}^d \lambda_{j,k}u_{j,k}z_j,\qquad
 a_{j,k}=\nu_P(\lambda_{j,k})=s_{j,n_*+k}-s_{1,n_*+k},
\]
where $\lambda_{j,k}$ is a nonnegative power of $P$ and each
$u_{j,k}$ is primitive at $v$. To make the rows globally integral
clear the remaining denominators by a multiplier integral everywhere
and a unit at $v$, absorbing it in the $u_{j,k}$. Such a multiplier
exists by the Chinese remainder theorem. The normalization preserves
the modular injectivity in each block and the readings at scale zero.

Apply Lemma~\ref{rec:split} to these $a_{j,k}$ and denote its outputs
by $B_j,K_j,J_j$. Fix $H>D+\max_j B_j$ and put $h_j=H-B_j$.
For $k\in K_j$ on $\log t\in k\delta+J_j$ read $X_k$ to top
$h_j+a_{j,k}/t$. This top is at most $H$, by comparison with
the first index in \eqref{rec:dominance}, with equality for that
index itself. Denote the resulting list by $\mathcal R$.

At scale one, with the same average $W$ as above, let $G(x)$
be the joint cost of $\mathcal R$ and the taps on $z_j$ at
$(h_j-x)_+$ for $0\le x\le H$. Again $G$ is convex.
For $i\ne j$ on the designated subinterval of $k\in K_j$,
\eqref{rec:dominance} gives
\[
 h_i-D+a_{i,k}/t>h_j+a_{j,k}/t .
\]
Thus at $x=0$ the taps supply $\mathcal R$ and
$G(0)=\sum_j h_j B_j'$. At $x=D$ the taps still supply every
summand except possibly the $j$th in each specified window.
Subtract those summands and use the scalar rule on $\lambda_{j,k}$.
This gives the pure reading of $u_{j,k}z_j$ to $h_j$.
The pure readings together with the taps at $h_j-D$ form independent
lists across the blocks. After translating the floors to zero we have
the common height $D$ and at least $\rho X/(4d)$ positions per block.
The proposition therefore yields
\[
 G(D)\ \ge\ \sum_j\big((h_j-D)B_j'+D(B_j'-\zeta/d)\big)
          \ =\ G(0)-\zeta D.
\]
By convexity $G(H)\ge G(0)-\zeta H$.

Let $A$ denote the selected original windows on the box at height
one, before translation and normalization. At $x=H$ we have just
$\mathcal R$ with floor taps. The integral test with all the
normalized rows on their whole bands up to $H$ supplies this list.
Its cost at scale one is bounded by its cost at scale zero in
each auxiliary field by \cite[Section~5.1]{ASH}. The latter cost
is common to these fields. Indeed the geometric construction of
\cite[Section~6.3]{EMW} uses the same sensors for a fixed integral
test, with the same exhaustion, limit choices and geometric data.
Fix the geometric functional on $\overline{\Q}$ as in
\cite[Section~5.2]{EMW}. In the construction of \cite[Section~6.3]{EMW}
the two denominator clearings can be set to one for integral tests.
Use the union of the required finite prime sets when making the
choices. The polynomial contexts and their subtractions then agree
before the limit over rectangles.
An enlargement of the field leaves the geometric value of those
sensors unchanged. This applies before taking the common dilation
mean and then passes to the cofinal limit. By \eqref{rec:units}
and the scalar normalizations we conclude
\[
 H C_M(A)\ge G(H)\ge HB-\sum_j B_j B'_j-\zeta H .
\]
The selected rows, bands and $B_j$ are fixed as $H$ grows, so
$C_M(A)\ge B-\zeta$.

\medskip
\noindent\emph{Finishing in the given context.}
First choose $M$ with $e_M$ in Lemma~\ref{rec:box} as small as desired
for the fixed integer label $Y$. Choose $\zeta$ equally small.
The selected windows to height $h$ on $Y(y)$ are exactly the
corresponding $x_n(y)$ readings. By \eqref{rec:units} and
Lemma~\ref{rec:box}, tapping $Y(y)$ at $h$ costs at most
$h(\zeta+e_M)$ in every context supplying these readings and the
floor tap. No translation of the given context is required for
this estimate.

Choose the labels for the finitely many distinct pairs of letters,
allocating errors with sum at most $\epsilon$. Take the union of the
selected original lists. The comparison for each label still holds
after adjoining the earlier label taps. Their joint value distinguishes
all letters, hence supplies the tap on $y$ at $h$. Nonnegativity and
cut bound the cost of that tap alone by the sum of the increments.
For the cost comparison in the statement first attach the chosen
list explicitly. Its readings then occur in the extended context in
every system. Apply the preceding argument there, add the cost of
the list and use nonnegativity to discard it on the left. Thus the
comparison survives averaging without inferring pointwise supply
from vanishing mean cost.
If the alphabet has only one letter, its tap is already supplied.
\end{proof}

\section{Successive minima of the resonant lattices}\label{mn:section}

A basis of short rows is the input to the substitution argument of
\cite[\S8.3]{ASH}. We prove the required estimate in arbitrary rank.
Short rows at different scales can span a much larger space than those
at any one scale. We assign a height to each step of a fixed flag
formed from these rows. The product formula then bounds the sum of
the thresholds at which the flag grows.

\subsection{The lattice and its mass}

Fix a finite partition of an interval $[u_-,u_+]\subset(0,\infty)$
containing the supports of the filtrations, with all data constant on
the interior of each piece for each label. We allow additional cuts.
For a piece $I=[a_I,b_I]$ write $V_{g,I,j}$ for its $j$th layer and
choose an ordered row basis $D_i$ adapted to these layers, with orders
$q_i=\#\{j:\dim V_{g,I,j}\ge i\}$. The first $\dim V_{g,I,j}$ rows
span $V_{g,I,j}$.

Fix $\sigma\in\Gal(E/\Q)$, $\delta>0$, and put
\[
 \rho=\exp(\delta),\qquad S_n=\rho^n,\qquad
 w^-_{v,i}=\min\{w_{v,i},\rho w_{v,i}\}.
\]
Call $p$ resonant at $n$ if $[S_n/p,\rho S_n/p]\subset I$ for some
piece $I$. Use the data in its interior even when an endpoint agrees.
All such primes tend to infinity with $n$. We may omit a finite
initial segment. In particular the resonant primes are unramified
in $E$, lie below no weighted place and avoid the denominators of the
finitely many bases and their inverses, including their conjugates.

At a weighted place $v\mid p$ choose a basis $F_{v,i}$ over $E$
adapted to $H_{v,i}$ and invertible over the local integer rings at
all places above $p$. At each such place take the saturated lattices
of the flag and extend their bases successively. Approximate the
resulting rows simultaneously within the corresponding $E$-spaces
by weak approximation. Invertibility over the local integer rings is
an open condition. The simultaneous choice allows us to apply $\sigma$.

Define $\Lambda_\sigma(S_n)\subset E^r$ by the following conditions on
a row $\chi$ at the finite places, as in \cite[\S8.2]{ASH}.
\begin{itemize}
\item At a weighted place require
\[
 \chi=\sum_i z_i\,\sigma(F_{v,i}),\qquad
             \log|z_i|_v\le S_n w^-_{v,i},
\]
where $\log 0=-\infty$.
\item At $v\mid p$ with $p$ resonant, let $\phi_v$ be arithmetic
Frobenius and use the basis at $(\phi_v^{-1}\sigma,I)$. Require
\[
      \chi=\sum_i z_i\,\sigma(D_i),\qquad z_i\in p^{-q_i}\OO_v .
\]
\item At all other places require $\chi\in\OO_v^r$.
\end{itemize}
These local lattices define a full $\OO$-lattice by clearing
denominators and using the Chinese remainder theorem. A change between
adapted bases that is invertible over the local integer ring preserves
the conditions, since it preserves the row prefix at every strict drop
in the allowances.

Write $\ell_i(n)$ for the logarithm of the least radius containing
$i$ rows of the lattice independent over $E$, in the norm
$\|\chi\|_\infty=\max_{\iota:E\hookrightarrow\C,\,j}|\iota(\chi_j)|$.
To compute the mass actually used by this lattice, let
\[
 m_I(\delta)=(a_I^{-1}-\rho b_I^{-1})_+,\qquad
 h_{v,i}(Z)=\dim(Z\cap H_{v,i})-\dim(Z\cap H_{v,i-1})
\]
and put
\begin{equation}\label{mn:mass}
 \mathcal M_\delta(Z)=
 \frac1e\sum_{g,I}m_I(\delta)\sum_{j\ge1}\dim(Z\cap V_{g,I,j})
       +\sum_v n_v\sum_i w^-_{v,i}h_{v,i}(Z).
\end{equation}
Thus each piece is shortened to $[a_I,b_I/\rho]$, with reversed
intervals deleted. The weights $w^-_{v,i}$ need not sum to zero.
For every $Z$ we have
\begin{equation}\label{mn:massloss}
 0\le \mathcal M(Z)-\mathcal M_\delta(Z)=O(\delta)
 \qquad(\delta\downarrow0)
\end{equation}
uniformly in $Z$, since all intersection dimensions are bounded by $r$
and all $h_{v,i}(Z)$ are nonnegative.

We use the upper Banach density $d^*$ of Section~\ref{rec:section}.
Let $P_\delta$ be the least concave majorant of the points
$(\dim Z,\mathcal M_\delta(Z))$, as $Z$ runs over all $E$-subspaces
of $V$. There are only finitely many possible intersection tables.
Set $\lambda_{\delta,i}=P_\delta(i)-P_\delta(i-1)$.

\begin{theorem}[Minima and short rows]\label{thm:rows}
For every fixed $\sigma,\delta$ as above and every $\epsilon>0$,
\begin{equation}\label{mn:limit}
 d^*\left\{n:\max_{1\le i\le r}
   \left|\frac{\ell_i(n)}{S_n}+\lambda_{\delta,i}\right|
      >\epsilon\right\}=0 .
\end{equation}
At each strict interior vertex $d$ of $P_\delta$ there is a unique
$d$-dimensional space $Z_d$ attaining $P_\delta(d)$. Outside a set of
upper Banach density zero, $\ell_d(n)<\ell_{d+1}(n)$ and the lattice
rows of log norm at most $\ell_d(n)$ span $\sigma Z_d$.

If $\mathcal M(Z)\le\Delta\dim Z$ for every $Z$, then for each
$\eta>0$ and all sufficiently small $\delta>0$, outside a set of upper
Banach density zero there is an $E$-basis of $V$ in the lattice with
\begin{equation}\label{mn:short}
                 \log\|\chi\|_\infty\le S_n(-\Delta+\eta)
\end{equation}
for every row. The good indices have bounded gaps and can be chosen
simultaneously for finitely many fixed semistable blocks and labels.
Conversely, semistability follows if for one label and every $\eta>0$
there are arbitrarily small $\delta>0$ for which such bases occur at
unboundedly many indices.
\end{theorem}

\subsection{Volumes on fixed subspaces}

\begin{lemma}\label{mn:covol}
For a fixed $E$-subspace $Z$ of dimension $d$ let $\ell_i^Z(n)$ be
the logarithmic minima of $\Lambda_\sigma(S_n)\cap\sigma Z$ in the
same norm. For fixed $\delta$,
\[
       \sum_{i=1}^d \ell_i^Z(n)=-S_n\mathcal M_\delta(Z)+o(S_n).
\]
Also $\max_i|\ell_i(n)|=O(S_n)$.
\end{lemma}

\begin{proof}
A basis can be chosen simultaneously adapted to a fixed subspace and
a complete flag. More generally, for a flag $F_\bullet$ and a complete
flag $H_\bullet$, at step $i$ of the latter take a vector in
$F_a\cap H_i$ outside $H_{i-1}$ for the least possible $a$. For each
$a$ the chosen vectors in $F_a$ count exactly the increases of
$\dim(F_a\cap H_i)$, so they form a basis of $F_a$ at the end.
A partial flag may first be refined. We may clear fixed denominators.

Apply this to $Z$ and each local flag before conjugation. At a fixed
weighted place the triangular change of basis and its inverse have
bounded entries. The new lattice and the original one contain fixed
integer multiples of each other, independently of $n$, because the
allowances decrease in the flag order. At a sufficiently large resonant
prime both changes are integral and the lattices agree. The coordinates
in $\sigma Z$ inherit exactly the allowances at the indices where the
intersection dimension increases. Their sum in units of $\log p$ at a
resonant place is $\sum_j\dim(Z\cap V_{\phi_v^{-1}\sigma,I,j})$.
All comparisons with a single fixed basis of $\sigma Z$ cost $O_Z(1)$
in log covolume, since the list of matrices is finite and each is
invertible over the local integer rings away from a fixed finite set.

For any function $f$ of the label, Chebotarev's theorem for the fixed
field gives, when the interval is nonempty,
\[
 \sum_{\rho S_n/b_I\le p\le S_n/a_I}
      \log p\sum_{v\mid p}n_v f(\phi_v^{-1}\sigma)
   =\frac{S_n m_I(\delta)}e\sum_g f(g)+o(S_n).
\]
Indeed, the weighted average over $v\mid p$ is uniform on the Frobenius
conjugacy class before applying $\phi\mapsto\phi^{-1}\sigma$, a
permutation of the group. An isolated endpoint contributes at most
$O(\log S_n)$. Rounding the allowances at the fixed places costs
$O(1)$. The local indices thus give log covolume
$-e S_n\mathcal M_\delta(Z)+o(S_n)$ in the real space of dimension $ed$.

To apply Minkowski's second theorem, let $m_j$ be the real logarithmic
minima. Any $e(i-1)+1$ real independent rows have $E$-rank at least
$i$. Conversely the products of $i$ independent rows over $E$ with
an integral basis of $\OO$ give $ei$ real independent rows, increasing
their log norms by a bounded amount. Thus
\[
 \ell_i^Z(n)\le m_{e(i-1)+1}\le m_{ei}\le\ell_i^Z(n)+O_E(1).
\]
The fixed norm on the real span has a fixed unit ball. This proves the
formula for the sum. Finally, the fixed places require only integers
of log size $O(S_n)$ to clear denominators or put a multiple of the
standard lattice inside the given lattice. The resonant primes add at
most a fixed multiple of $\sum_{p\le S_n/u_-}\log p=O(S_n)$.
The two inclusions give the individual bounds.
\end{proof}

\subsection{A flag of frequently occurring rows}

Set $b_i(n)=\Delta+\ell_i(n)/S_n$. For $c\in\R$ define
\[
 U_n(c)=\sigma^{-1}\operatorname{span}_E
 \{\chi\in\Lambda_\sigma(S_n)\setminus\{0\}:
                   \log\|\chi\|_\infty\le S_n(-\Delta+c)\}.
\]
Let $F(c)$ be the least $E$-subspace such that
\begin{equation}\label{mn:frequent}
                   d^*\{n:U_n(c)\not\subseteq F(c)\}=0 .
\end{equation}
The condition is closed under finite intersections, so a candidate of
least dimension is contained in every candidate. The spaces $F(c)$
increase with $c$.

Choose $M>1+\Delta$ with $|b_i(n)|<M$ for all large $n$ and take a
finite grid on $[-M,M]$ including its endpoints, of mesh at most
$h\in(0,1)$. We have $F(-M)=0$ and $F(M)=V$. Record the grid values
where the dimension increases and write
\[
 c_1<\dots<c_k,\qquad 0=F_0\subsetneq F_1\subsetneq\cdots
   \subsetneq F_k=V,\qquad F_a=F(c_a).
\]
Repeat each $c_a$ with multiplicity $r_a=\dim(F_a/F_{a-1})$ to obtain
$d_1\le\dots\le d_r$. Delete the exceptional sets of
\eqref{mn:frequent} at all grid points and the finite initial segment,
retaining a set $\mathcal N$ whose complement has upper Banach density
zero. Rounding $b_i(n)$ up to the next grid point gives
\begin{equation}\label{mn:lower}
                    b_i(n)\ge d_i-h \qquad(n\in\mathcal N).
\end{equation}
For every $a$ and every proper $E$-subspace $W\subsetneq F_a$,
minimality gives
\begin{equation}\label{mn:separate}
 d^*\{n\in\mathcal N:U_n(c_a)\not\subseteq W\}>0 .
\end{equation}

\begin{proposition}[Sum of the thresholds]\label{mn:threshold}
For every such grid,
\begin{equation}\label{mn:sum}
            \sum_{i=1}^r d_i\ge r\Delta-\mathcal M_\delta(V).
\end{equation}
\end{proposition}

The rows witnessing \eqref{mn:separate} for different subspaces may
occur on disjoint sets of indices. We prove Proposition~\ref{mn:threshold}
using the product formula and arithmetic jets of
\cite[\S\S5.1, 6.4]{ASH} and the raw packets of
\cite[\S\S7.1--7.3]{ASH}. This step precedes the volume comparison.

\subsection{Narrower test bands and the leading term of calibration}

Fix $0<\eta<1/4$ and take an integer $N\ge2$ so large that, with
$\rho'=\exp(\delta/N)$ and $W_*=\max_{v,i}|w^-_{v,i}|$, we have
$(\rho'-1)W_*<\eta/4$. We keep the original lattice and replace only
the bands used to read its rows by
\[
                   I_n=[S_n,\rho'S_n].
\]
These bands have indices $Nn$ on the grid of step $\delta/N$.
Multiplication of indices by $N$ preserves positivity of upper Banach
density, as is seen by stretching the witnessing intervals by $N$.

Whenever $a_I\le b_I/\rho$, mark the original filtration of $I$ on
$[a_I,\rho'b_I/\rho]$ and put the orders equal to zero elsewhere.
This leaves positive length even when the shortened interval is a
point. For each prime resonant on this piece, the new marked interval
contains $I_n/p$. Write $Q'$ for the sum of the orders of this new
table and $Q_\delta$ for the sum on the shortened intervals in
\eqref{mn:mass}. Thus
\begin{equation}\label{mn:truncation}
 R(Q')\longrightarrow R(Q_\delta)\quad (N\to\infty),\qquad
 \mathcal M_\delta(V)=R(Q_\delta)/e+\sum_v n_v\sum_i w^-_{v,i}.
\end{equation}

At each label and marked piece choose integral basis rows adapted to
the layers, linearly independent over $E$. Use a separate packet for
each row of positive order, marked only on this piece at this label.
Add $r$ unmarked packets with the standard basis rows, so that all the
packet rows $L_1,\ldots,L_K$ together span $V$. Let $m\ge2$ be a power
of two at least as large as every order. Each packet has $m$ leaves
of equal share $\theta=1/m$. A row of order $q$ uses the first $q$
leaves. Thus the positive rows at each slot are independent, and
counting the marked leaves there gives $Q'$.

Choose a fixed finite nonempty set of rational primes containing those
below all weighted places, and let $\mathcal S_0$ consist of all
places above them. Fix
\[
                  t>2M+2W_*+10,\qquad U>2t+2M+2W_*+10.
\]
We give the calibration details since only the leading term in the
packet width is needed here.

Use the raw packets of \cite[\S\S7.1--7.3]{ASH} with these primes,
width $w=W_0\sim G^{100}$, batch size $b$ and parameter $G\to\infty$.
Take $K+r$ independent copies with the same tree and sectors, with
outputs $x_1,\dots,x_K,y_1,\dots,y_r$ in $\OO^b$. The outputs are the
finite shadows of \cite[Lemma~7.6]{ASH}. All row operations are made
at each batch coordinate. The outputs and leaves are tapped at zero.
As in \cite[Convention~7.2]{ASH}, subtract the background of taps,
divide by $b\omega_0$ where $\omega_0$ is the output sector mass, and
use the common dilation mean. The background has identical value at
zero and positive scale and is linear under scaling of its sites, so
this subtraction preserves the product formula and recession inequality.
Write $C(T)$ for the normalized value at scale zero and
$\overline W_v(T)$ for the corresponding mean at positive scale
$\kappa=1$. We take the actual marking scale to be one as well.

For each nominal leaf marking $[a,d]$ at label $g$, take the ordinary
window on the image under $g$ of each coordinate of that leaf over its
whole sector, on the band
\[
 [\theta a\exp(-\epsilon_G),\theta d\exp(\epsilon_G)],
 \qquad \epsilon_G=\exp(-(\log G)^2),
\]
with top $C_0 U$, where $C_0=3^{\log_2 m}$. For large $G$ this top
is below $T_M=G^{300}$. In every test keep these markers and taps on
all $x_i-L_i y$ to $U$. We call these readings the common part.
We use two consequences of this construction.

\begin{lemma}\label{mn:raw}
Let $T$ consist of the common part and taps on the rows of $Ay$ to
depths $t_i\in[0,U]$, where $A\in\GL_r(E)$ is fixed. Uniformly for
these depths and any fixed finite list of matrices,
\begin{align}
 C(T)&=ew\left(KU+\sum_i t_i\right)+o(w),\label{mn:width}\\
 \mathcal A_\infty&\le wR(Q')+o(w),\label{mn:arch}
\end{align}
where $\mathcal A_\infty$ is the total archimedean cost of the markers
in mode M of \cite[\S5.1]{ASH}.

After multiplying all sites and depths by any $s>0$, keeping frequencies
fixed, the common part supplies the jet of $L_i y$ of the indicated
label and order on every subinterval of its marked piece, at floor
zero and top $sU$ in each positive scale system.
\end{lemma}

\begin{proof}
The sector of each leaf has mass $\omega_l=(1+o(1))\omega_0$.
By the capacity bound for ordinary windows the normalized cost of all
markers is $O(1)$, since each contributes at most
$(\omega_l/\omega_0) C_0 U(\log(d/a)+2\epsilon_G)$ per batch.
By \cite[Lemmas~7.5 and 7.6]{ASH}, the logarithms of the absolute
values, truncated below at zero, are bounded at every embedding by
$\theta w+o(w)$ for each leaf coordinate and $w+o(w)$ for each
output coordinate. Thus any fixed row applied to the outputs, after
clearing fixed denominators, has at most $\exp(ew+o(w))$ values per
coordinate, by writing the algebraic integers in an integral basis.
Clearing denominators is an injective recoding for a tap. By the entropy
bound of \cite[\S4.2]{ASH}, raising a row tap from $u$ to $u'\ge u$
costs at most $(u'-u)(ew+o(w))$ in our units. This gives the upper
bound in \eqref{mn:width}.

Conversely, raising the $r$ taps on $Ay$ to $U$ supplies all $K+r$
outputs at $U$, by invertibility of $A$ and the difference taps.
Even with the markers deleted, the joint cost of these output taps is
$(K+r)Uew+o(w)$ by independence and the raw saturation estimate
\cite[Proposition~7.8]{ASH}. Subtracting the upper bounds for the
$r$ increases gives the lower bound in \eqref{mn:width}.

For mode M the root mean square term in the logarithm is bounded
using the leaf estimate above, and the function of the ratio of the
endpoints stays bounded for each fixed piece. Thus at every infinite
place the normalized cost for this marking is at most
\[
 \frac{\omega_l}{\omega_0}
 \frac{\exp(\epsilon_G)/a-\exp(-\epsilon_G)/d}{\theta}
                  (\theta w+o(w))
 = w\int_a^d \frac{du}{u^2}+o(w).
\]
Summing over markers and averaging over embeddings proves
\eqref{mn:arch}.

Finally \cite[Lemma~7.7]{ASH} applies to the scaled markers since
$sC_0 U\le s T_M$. For order $q$ the $q$ marked leaves supply the
jet on $x_i$ to $sC_0 U/C_0=sU$. The scaled difference tap supplies
the same jet on $x_i-L_i y$. Subtraction proves the last assertion.
\end{proof}

\subsection{Tests at the flag thresholds}

Choose an integral row basis $A_i$ adapted to $F_\bullet$.
Here and below an integral row basis need only be a basis over $E$
with entries in $\OO$. Put $\beta=(\Delta+M)(1-1/\rho')$.
For each $v\in\mathcal S_0$ choose an integral row basis $B_{v,j}$
simultaneously adapted to $F_\bullet$ and $H_{v,\bullet}$, in the
order of the latter, by the construction in Lemma~\ref{mn:covol}.
Write $a(v,j)$ for the least $a$ with $B_{v,j}\in F_a$. At unweighted
places use any complete flag and zero weights. We obtain three tests by
adding the following taps to the common part.
\begin{align*}
 T^0 &: \quad A_i y \ \text{to } t-d_i,\\
 T^- &: \quad y_i \ \text{to } t-\Delta+\beta+\eta,\\
 T^v &: \quad B_{v,j} y \ \text{to } t-c_{a(v,j)}+w^-_{v,j}+\eta .
\end{align*}
All depths are in $[0,U]$. Our aim at fixed sufficiently large $G$ is
\begin{equation}\label{mn:pf}
 \sum_{v\in\mathcal S_0} n_v\big(C(T^0)-C(T^v)\big)
       \le C(T^-)-C(T^0)+\mathcal A_\infty .
\end{equation}

For each $n\in\mathcal N$ and $a$ select a basis of $\sigma U_n(c_a)$
from the lattice rows in its definition. Each selected row satisfies
\begin{equation}\label{mn:selected}
 \chi\in\sigma F_a,\qquad \log\|\chi\|_\infty\le S_n(-\Delta+c_a).
\end{equation}
At most $r^2$ rows are selected per band. In place of the taps on
$A_i y$ take the ordinary windows on $\chi\,\sigma(y)$ over the whole
output sector on $I_n$, with top $t-c_a+u_n$. We use finite sets of
arbitrarily late bands, with the same $0\le u_n<\eta/4$ for all rows
and batch coordinates of band $n$. Call the resulting test $T(u)$,
retaining the common part.

\paragraph{Recovery at scale zero.}
Let $T^0(z)$ denote $T^0$ with its $r$ target depths all increased
by $z\ge0$. This test supplies every such window with $u_n\le z$ at
scale zero. Indeed $\sigma^{-1}\chi\in F_a$ and the taps on its
basis rows have depths at least $t-c_a+z$. Complete taps also give
their conjugates. The scalar rule at scale zero permits arbitrary
coefficients in $E$.

Conversely, for any $z\in[0,\eta/4)$ and any prescribed tolerance,
one can choose finitely many bands beyond any starting index so that,
given the windows with $u_n=z$, adding the target taps of $T^0(z)$
costs less than the tolerance in every context containing the initial
taps at zero. To see this fix a batch coordinate and a step $a$.
Regard the tuple $Y_a=(A_i y)_{i\le\dim F_a}$ at that coordinate as
a single letter of a finite alphabet. The difference of two distinct
letters defines a nonzero linear functional on $F_a$ by evaluation
on the basis $A_i$. By \eqref{mn:separate} applied to its kernel, on
a set of indices of positive upper Banach density some selected row
at step $a$ distinguishes the two letters, even after conjugation.
The same holds on the finer grid, with empty lists outside the indices
$Nn$. Theorem~\ref{thm:recovery} now restores the full tap on $Y_a$
to $t-c_a+z$ at arbitrarily small cost. A singleton alphabet needs
no windows. Take the union of the finite choices for all steps and
batch coordinates and add the bounds for their costs. Reading the
whole prefix at step $a$ repeats earlier rows only at lower depths.
This argument takes place after fixing $G$, so all alphabets and
the number of applications are fixed. In our normalization each
error in Theorem~\ref{thm:recovery} is multiplied by $\omega_0$
and divided by $b\omega_0$. We choose the individual tolerances so
that the sum after this rescaling is less than the given tolerance.

\paragraph{The infinite places.}
Use mode M for the markers and mode R of \cite[\S5.1]{ASH} for the
new windows. At fixed $G$ the outputs have bounded finite range.
Hence for frequency $x\in I_n$ the change to the top in mode R can
be taken to be
\[
 \frac{S_n(-\Delta+c_a)+O_G(1)}{x}
       \le -\Delta+c_a+\beta+\eta/4,
\]
since $1/\rho'\le S_n/x\le1$ and $|-\Delta+c_a|\le\Delta+M$.
For sufficiently late bands the altered windows are thus supplied by
$T^-$ at scale zero. The additional mode costs are
$O_G(\sum_n S_n^{-1})$, uniformly over the finite choices in a given
tail, and can be made arbitrarily small.

\paragraph{The fixed finite places.}
For $v\in\mathcal S_0$ write $\chi=\sum_j z_j\,\sigma(B_{v,j})$.
The change from the original weighted basis is triangular with fixed
coefficients. By the order of the weights,
\[
 \log|z_j|_v\le S_n w^-_{v,j}+O_v(1)
       \le x(w^-_{v,j}+\eta/4)+O_v(1)\qquad(x\in I_n).
\]
At unweighted places the same estimate follows from integrality.
For $z_j\ne0$ we have $a(v,j)\le a$ by \eqref{mn:selected}.
The input depth required by the ordinary window scalar rule
\cite[\S8.3]{ASH} is at most
\[
 t-c_a+u_n+x^{-1}\log|z_j|_v
       \le t-c_{a(v,j)}+w^-_{v,j}+\eta
\]
for all sufficiently late bands. Consequently $T^v$ supplies $T(u)$
at $v$. Its only windows are integral markers, so
\begin{equation}\label{mn:fixed}
                 \overline W_v(T(u))\le C(T^v).
\end{equation}
All auxiliary changes of basis are local to this verification. The
arguments in the product formula use the actual rows
\eqref{mn:selected}.

\subsection{Supply at the new primes}

Start sufficiently far out that all resonant primes lie outside the
fixed set, avoid the finitely many additional denominators and
determinants below, and satisfy
\[
                 z_p=\frac{m\log p}{p u_-}<\frac14 .
\]
For a given finite selection write $I(p)$ for the set of its indices
at which $p$ is resonant. Multiplying a test by $s>0$ below means
multiplying all background sites and reading depths by $s$ without
moving any frequencies.

\begin{lemma}\label{mn:resonant}
At $v\mid p$ the scaled test $z_p T^0$ supplies the windows of
$z_p T(u)$ on all bands in $I(p)$ with their perturbations $u_n$
set to zero.
\end{lemma}

\begin{proof}
Fix $n\in I(p)$ and $g=\phi_v^{-1}\sigma$. Choose a basis $D_j$
simultaneously adapted to the slot filtration and $F_\bullet$,
ordered by nonincreasing slot orders $q_j$. Only finitely many such
bases are needed. Clear the fixed denominators of their rows once and
take $p$ outside the primes dividing these multipliers and all fixed
change of basis denominators. The change from the original slot basis preserves
every prefix at a strict drop in order, and both it and its inverse
are integral at every place over sufficiently large $p$, also after
conjugation. Thus
\[
 \chi=\sum_j z_j\,\sigma(D_j),\qquad z_j\in p^{-q_j}\OO_v,\qquad
                     z_j\ne0\ \Longrightarrow\ D_j\in F_a .
\]
Write $b_0=z_p(t-c_a)$. The taps of $z_pT^0$ on the prefix $F_a$
give $D_jy$ and its conjugates through $b_0$ for each contributing
term. This suffices for $q_j=0$.

For $q_j>0$ the row $D_j$ is a combination of packet rows of order
at least $q_j$ on $I_n/p$. The coefficients have fixed denominators
prime to $p$. By Lemma~\ref{mn:raw}, linearity and monotonicity in
the order, we obtain the jet of index $g$ and order $q_j$ on $D_jy$
at floor zero through $z_p U>b_0+z_p$. We take this combination
before raising the floor, so the individual packet rows need not
belong to $F_a$.

Raise the floor to $b_0$ using the tap on $D_jy$. For $x\in I_n$
the extra height $H(x)=q_j\log p/x$ is at most $z_p$. At frequency
$x$ it has energy $q_j\log p$, precisely the allowance in the
unramified Frobenius rule of \cite[Theorem~6.8(v)]{ASH}. The jet at
$x/p$ supplies the first order window on $\phi_v g(D_jy)=\sigma(D_jy)$
at $x$, from floor $b_0$ through $b_0+H(x)$. Joining the tap at
$b_0$ gives the window from zero. The scalar rule supplies the window
on $p^{-q_j}\sigma(D_jy)$ to $b_0$. Multiplication by the integral
coefficients $p^{q_j}z_j$ and addition finish the proof.

For clarity, the arithmetic comparisons just made are at common
finite precision. At each place bound all energies, including those
from floor zero, by $n'\log p$ with $n'\ge1$ integral. One can take
$L'\ge m+n'-1$ and a root index $m'>L'$ with
$p^{m'-L'}\ge n'$, as in \cite[\S\S6.4, 8.3]{ASH}. These choices
may depend on the finite list and the place.
\end{proof}

\subsection{Summing the errors without a rate of recovery}

A single recovery tolerance multiplied by the number of chosen bands
need not be small. We use a sequence of tolerances and bound the
marginal cost of all later bands by one earlier recovery.

Keep $G,\eta,\delta,N$ and the grid fixed. Choose
\[
 0<\varepsilon<\eta/8,\qquad
 \varepsilon_j=4^{-j}\varepsilon,\qquad a_j=\varepsilon_j^2
                  \quad(j\ge1).
\]
Use recovery at scale zero to choose successive finite groups of bands
$\mathcal A_j$, each lying beyond all preceding ones. Given the windows
of group $j$ with perturbation $\varepsilon_j$, restoring the target
taps of $T^0(\varepsilon_j)$ costs at most $a_j$ in any enlarged
context. Each group can be required to start beyond an arbitrarily
large lower bound $X_j$ for $S_n$, chosen before the group. Take the
first bound large enough that the additional mode R costs are at
most $\varepsilon$.

Use the first $J$ groups. Let $\mathcal I$ be their union and $j(n)$
the group containing $n\in\mathcal I$.
Give each band its own perturbation in the interval
$\varepsilon_{j(n)}\le u_n\le2\varepsilon_{j(n)}$, and write
$f(u)=C(T(u))$. By the last recovery and the supply from prefix taps,
\begin{equation}\label{mn:sandwich}
 C(T^0)-a_J\le f(u)\le C(T^0(2\varepsilon_1)).
\end{equation}
For the derivative estimates extend $f$ by the same window formula
to $[0,2]^{\mathcal I}$. It is convex and nondecreasing in each
coordinate. At points of differentiability write $g_n=\partial_n f$.
Throughout $[0,1]^{\mathcal I}$ we have, almost everywhere,
\begin{equation}\label{mn:g}
                 g_n\ge0,\qquad \sum_n g_n\le C_1,
\end{equation}
with $C_1$ independent of $\varepsilon,J$ and the choices of groups.
Indeed the directional derivative is bounded by the cost of increasing
all perturbations by one. The enlarged test is supplied by $T^0(2)$,
and the original cost is bounded below by the cost of the common part.
On the perturbation box we also have
\begin{equation}\label{mn:tail}
       \sum_{j(n)>l}g_n\le 2a_l/\varepsilon_l
                                \qquad(1\le l<J).
\end{equation}
Increasing the perturbations in this tail by $\varepsilon_l/2$
leaves them at most $\varepsilon_l$. Group $l$ restores the taps
of $T^0(\varepsilon_l)$ at cost at most $a_l$, and these supply all
the increased windows. Convexity proves \eqref{mn:tail}.

Average the $u_n$ independently and uniformly over their intervals.
For any set $I$ of selected indices, its indicator $\mathbf1_I$
and $0\le b'\le1/2$, we have
\begin{equation}\label{mn:average}
 \mathbb E\big[f(u+b'\mathbf1_I)-f(u)\big]
 \le b'\mathbb E\sum_{n\in I}g_n(u)
      + C_1(b')^2\sum_{n\in I}\varepsilon_{j(n)}^{-1}.
\end{equation}
Indeed, integrate the directional derivative along
$u+x\mathbf1_I$ for $0\le x\le b'$. Local Lipschitz continuity and
Fubini's theorem justify this operation for almost every starting
point. The translated uniform law differs from the original law in
total variation by at most $x\sum_{n\in I}\varepsilon_{j(n)}^{-1}$,
by intersecting the two boxes. Now use \eqref{mn:g}.

For $I(p)\ne\varnothing$ put $e_p=\mathbf1_{I(p)}$ and
$\mathcal E_v(u)=\overline W_v(T(u))-f(u)$ for $v\mid p$.
The two estimates we use are
\begin{align}
 \mathcal E_v(u)&\le f(u+z_pe_p)-f(u),\label{mn:direct}\\
 \mathcal E_v(u)&\le z_pa_J+f(u+2\varepsilon z_pe_p)-f(u).
                                                 \label{mn:scaled}
\end{align}
For \eqref{mn:direct} multiply the arguments on the resonant bands by
$p^m$. The extra height needed to read the original argument is at most
$m\log p/x\le z_p$. All other windows are integral at $v$. One may
clear any remaining denominators away from $v$ by a scalar which is a
unit at $v$, for instance by weak approximation in the denominator
ideal. This does not affect supply at $v$ or at scale zero. Domination
for integral tests gives \eqref{mn:direct}.

For \eqref{mn:scaled} let $w'_n=u_n$ on $I(p)$ and $w'_n=0$ otherwise.
Form $R_p$ from $T(u)$ by replacing the resonant windows with the
target taps of $T^0$. Its other windows are integral at $v$.
Lemma~\ref{mn:resonant} shows that $z_p R_p$ supplies
$z_p T(u-w')$ at $v$. At scale zero the last group of $T(u)$ restores
the target taps before we delete the resonant windows. Thus
$C(R_p)\le f(u)+a_J$. Split the sites and tops of the same test as
\[
 T(u)=z_p T(u-w')+(1-z_p)T\left(u+\frac{z_p}{1-z_p}w'\right).
\]
The recession inequality of \cite[\S5.1]{ASH} bounds the positive
scale value of the sum by that of the first summand plus the value
at scale zero of the second. Using supply, integral domination and
homogeneity, we obtain
\[
 \mathcal E_v(u)\le z_pa_J+
 (1-z_p)\left[f\left(u+\frac{z_p}{1-z_p}w'\right)-f(u)\right].
\]
Since $z_p<1/4$ and $w'_n\le2\varepsilon_1$, monotonicity gives
\eqref{mn:scaled}.

For any selected $n$, resonance implies
$S_n/u_+\le p\le S_n/u_-$. Consequently
\begin{equation}\label{mn:count}
 \# I(p)\ll1,\qquad \sum_{p:\ n\in I(p)}z_p\ll1.
\end{equation}
The first bound uses the fixed geometric spacing, the second the
estimate $\sum_{p\le x}\log p\ll x$. Also
\begin{equation}\label{mn:squares}
 \sum_p z_p^2\sum_{n\in I(p)}\varepsilon_{j(n)}^{-1}
 \ll\sum_{j=1}^J\frac{(1+\log X_j)^2}{X_j\varepsilon_j}
 \le\varepsilon .
\end{equation}
For each group sum over all integers $p\ge X_j/u_+$ using the first
bound of \eqref{mn:count}. Choose $X_j$ large enough that its term
on the right is at most $2^{-j}\varepsilon$. This makes no assumption
on the number of bands needed for that group.

Fix $1\le l<J$. For primes resonant with at least one of the first
$l$ groups use \eqref{mn:scaled}. Their sum of $z_p$ is a finite
number $B_l$ independent of $J$. For all other new primes use
\eqref{mn:direct}. Average just the right sides by \eqref{mn:average},
using $\sum_{v\mid p} n_v=1$. The linear terms from the first set
of primes are bounded by a constant times
$\varepsilon\,\mathbb E\sum_n g_n$ by \eqref{mn:count}.
Those from the second set are bounded by a constant times
$\mathbb E\sum_{j(n)>l}g_n$. The quadratic errors are $O(\varepsilon)$
by \eqref{mn:squares}. By \eqref{mn:g} and \eqref{mn:tail} there is
therefore a choice of $u$ with
\begin{equation}\label{mn:allnew}
 \sum_{p:\ I(p)\ne\varnothing}\sum_{v\mid p}n_v \mathcal E_v(u)
       \le B_l a_J+O(\varepsilon)+O(a_l/\varepsilon_l).
\end{equation}
This choice requires no interchange of the averages defining
$\overline W_v$ with integration in $u$. The constants can depend
on the fixed packets and bandwidth but are independent of $J,l$ and
$\varepsilon$.

The product formula of \cite[\S5.1]{ASH} applies to $T(u)$, since
each window has constant top on its rectangle and the chosen places
contain all denominators. Its left side on the fixed places is at least
$\sum_{v\in\mathcal S_0} n_v(f(u)-C(T^v))$ by \eqref{mn:fixed}.
The new places contribute the negative of the sum in
\eqref{mn:allnew}. At infinity the right side is at most
$C(T^-)-f(u)+\mathcal A_\infty+\varepsilon$. Using
\eqref{mn:sandwich}, we obtain \eqref{mn:pf} with an additional
error on the right of at most
\[
 \left(1+\sum_{v\in\mathcal S_0} n_v+B_l\right)a_J
                  +O(\varepsilon)+O(a_l/\varepsilon_l).
\]
Let $J\to\infty$ first with the initial groups fixed, then
$l\to\infty$, then $\varepsilon\downarrow0$. This proves
\eqref{mn:pf} for each fixed sufficiently large $G$.

\begin{proof}[Completion of the proof of Proposition~\ref{mn:threshold}]
In the basis at each fixed place there are exactly $r_a$ rows with
$a(v,j)=a$. Thus the terms $t-c_a$ have identical sums in $T^v$
and $T^0$. Substitute \eqref{mn:width} and \eqref{mn:arch} into
\eqref{mn:pf}, divide by $ew$ and let $G\to\infty$. We obtain
\[
 -\sum_{v\in\mathcal S_0} n_v\left(\sum_j w^-_{v,j}+r\eta\right)
 \le \sum_i d_i-r\Delta+r\beta+r\eta+\frac{R(Q')}{e}.
\]
The lattice, flag, grid, and set $\mathcal S_0$ are independent of
$N$ and $\eta$. Letting $N\to\infty$ makes $\beta$ tend to zero.
Use \eqref{mn:truncation} and then let $\eta\downarrow0$ to obtain
\eqref{mn:sum}.
\end{proof}

\subsection{Concentration and the optimal flag}

\begin{proof}[Proof of Theorem~\ref{thm:rows}]
By Lemma~\ref{mn:covol} and Proposition~\ref{mn:threshold},
\[
 \sum_i b_i(n)=r\Delta-\mathcal M_\delta(V)+o(1)
                    \le\sum_i d_i+o(1).
\]
Using \eqref{mn:lower} for the other $r-1$ terms gives
\[
 d_i-h\le b_i(n)\le d_i+(r-1)h+o(1)\qquad(n\in\mathcal N).
\]
Put $\gamma_i=\inf\{c:\dim F(c)\ge i\}$. By monotonicity
$\gamma_i\le d_i\le\gamma_i+h$, whether or not the dimension has
already increased at the infimum. Taking a single sufficiently fine
grid for each tolerance proves
\begin{equation}\label{mn:gamma}
 d^*\{n:\max_i|b_i(n)-\gamma_i|>\epsilon\}=0,\qquad
 \sum_i\gamma_i=r\Delta-\mathcal M_\delta(V).
\end{equation}
For the sum one can choose an increasing sequence of indices avoiding
the respective exceptional sets for tolerances tending to zero.
This uses only finite unions of sets of upper Banach density zero.

Define a concave polygon $P^*$ by linear interpolation from
$P^*(d)=\sum_{i\le d}(\Delta-\gamma_i)$ for $0\le d\le r$.
For a fixed $d$-dimensional $Z$, we have $\ell_i(n)\le\ell_i^Z(n)$
for $i\le d$. Taking a sequence as above and applying
Lemma~\ref{mn:covol} gives $P^*(d)\ge\mathcal M_\delta(Z)$. Hence
$P^*\ge P_\delta$, with equality at $0,r$ by \eqref{mn:gamma}.

At a strict interior vertex $d$ of $P^*$ choose
$\gamma_d<c<\gamma_{d+1}$. Then $\dim F(c)=d$. By
\eqref{mn:gamma} with a tolerance smaller than both distances to $c$,
and by \eqref{mn:frequent}, outside a set of upper Banach density
zero we have
\[
          b_d(n)<c<b_{d+1}(n),\qquad U_n(c)=F(c).
\]
Here equality of the spaces follows from inclusion and the common
dimension $d$. The first $d$ minima are attained inside $\sigma F(c)$.
Using Lemma~\ref{mn:covol} on this fixed space and choosing indices
with arbitrarily small errors in \eqref{mn:gamma} gives
\[
           P^*(d)=\mathcal M_\delta(F(c))\le P_\delta(d).
\]
Thus $P^*$ and $P_\delta$ agree at all vertices of $P^*$ and hence
everywhere by concavity. In particular
$\gamma_i=\Delta-\lambda_{\delta,i}$, proving \eqref{mn:limit}.

For uniqueness observe that
\[
 \mathcal M_\delta(Z)+\mathcal M_\delta(W)
     \le\mathcal M_\delta(Z\cap W)+\mathcal M_\delta(Z+W).
\]
For a layer $H$ this follows from
$(Z\cap H)+(W\cap H)\subseteq(Z+W)\cap H$.
The weighted contributions are nonnegative combinations of such
intersection dimensions, obtained by taking successive weight
differences, plus multiples of dimension itself. Two distinct
$d$-spaces attaining the polygon at a strict vertex would therefore
give, with $k'=\dim(Z\cap W)<d$,
\[
        2P_\delta(d)\le P_\delta(k')+P_\delta(2d-k')<2P_\delta(d).
\]
This proves uniqueness. The spaces form a flag since each equals an
$F(c)$ at an intervening threshold. The finitely many exceptional
sets at the vertices may be united.

Under semistability, \eqref{mn:massloss} gives
$P_\delta(x)\le\Delta x$ on $[0,r]$. Its first slope is at most
$\Delta$ and all later slopes are no larger. Since
$\mathcal M(V)=r\Delta$, we obtain
\[
 0\le\gamma_1\le\cdots\le\gamma_r
       \le\sum_i\gamma_i=r\Delta-\mathcal M_\delta(V)=O(\delta).
\]
Taking $\delta$ sufficiently small and then using \eqref{mn:gamma}
with tolerance $\eta/2$ proves \eqref{mn:short}. A set of upper
Banach density zero contains no arbitrarily long consecutive intervals.
Finite unions still have density zero, giving the simultaneous
bounded gaps assertion.

Finally suppose a fixed $d$-space $Z$ has
$\mathcal M(Z)>d\Delta$. At any index admitting a basis as in
\eqref{mn:short}, extend rows realizing the $d$ minima of the
intersection with $\sigma Z$ by $r-d$ rows of that basis. The sum
of the logarithmic norms of any independent $r$ rows is at least the
sum of the logarithmic minima. Lemma~\ref{mn:covol}, divided by $S_n$,
therefore gives
\[
 -\mathcal M_\delta(V)
       \le -\mathcal M_\delta(Z)+(r-d)(-\Delta+\eta)+o(1).
\]
For sufficiently small $\eta$ and then all sufficiently small fixed
$\delta>0$ this is impossible along an unbounded sequence, by
\eqref{mn:massloss}. This proves the converse.
\end{proof}

\section{Volume comparison from short rows}\label{vol:section}

The passage from a basis of short rows to a volume inequality uses
only the order filtration of each block. We give the argument with
the hypotheses on that basis made explicit. This will allow us to
apply the comparison to a symmetric power of a space of arbitrary
dimension. We use the arithmetic jets and the calibration theorem
of \cite[\S\S 5--7]{ASH}.

\subsection{Presentations and the comparison}

Let \(E/\Q\) be a totally imaginary finite Galois extension, with
\(e=[E:\Q]\). A slot is \(s=(g,u)\) with \(g\in\Gal(E/\Q)\) and
\(u>0\). The integrals \(B\) and \(R\) use counting measure in \(g\)
and respectively \(du/u\) and \(du/u^2\) in \(u\). We write
\(\operatorname{avg}\) for the average over the \(e\) complex
embeddings. The slot data are constant on a common finite partition
into intervals, ignoring endpoints, and the order profiles have
compact support in \(0<u<\infty\).

Consider a column \(y\) of length \(r\) with ordered blocks \(y_h\)
of lengths \(r_h\). We recall the presentation of
\cite[Definition 8.1]{ASH}. There are \(k\ge1\) packet rows
\(L_i\in E^r\), and each has \(m\ge2\) leaves with the same shares
\(c_l=2^{-\lambda_l}\), where \(\lambda_l\in\Z_{>0}\) and
\(\sum_l c_l=1\). For the indicator \(d_{il}\) of a marked leaf put
\[
 q_i=\sum_l d_{il},\qquad
 B_i=B(q_i),\quad R_i=R(q_i),\quad R_{il}=R(d_{il}).
\]
At each slot the rows of positive order \(q_i\) are independent.
For \(j\ge1\) write \(V_j=\operatorname{span}_E\{L_i:q_i\ge j\}\).
Choose a new basis of \(V_1\), assigning positive integer orders so
that its rows of order at least \(j\) form a basis of \(V_j\) for
every \(j\). Let \(D_{\rm mult}\) be the product over \(j\) of the
determinants expressing these new bases in the packet bases, with
empty factors equal to one. Assign each new row to a block \(h\).
The row vanishes on later blocks, and the restrictions to \(h\) of
all rows assigned to \(h\) are independent. We call these restrictions
the leading rows and retain their orders.

Let \(H_h\) be the space of rows supported through block \(h\),
with \(H_0=0\). On block \(h\) the leading rows of order at least
\(j\) span the image of \(V_j\cap H_h\) in \(H_h/H_{h-1}\). Indeed,
the summands on the last block occurring in a nonzero combination
cannot cancel by independence. Thus if \(Q_h\) is the sum of the
orders on block \(h\), then
\begin{equation}\label{vol:prefix}
 Q_h=\sum_{j\ge1}\bigl(\dim(V_j\cap H_h)-\dim(V_j\cap H_{h-1})\bigr),
 \qquad \sum_h Q_h=\sum_i q_i .
\end{equation}
In particular every order is at most \(m\). Set
\[
 B_h=B(Q_h),\qquad \Delta_h=\frac{R(Q_h)}{er_h},\qquad
 R_*=\sum_i R_i=e\sum_h r_h\Delta_h .
\]
Here \(h\) indexes blocks and \(i\) indexes packets.

At each finite place \(v\) choose \(F_{vh}\in\GL_{r_h}(\OO_E)\)
with nonincreasing weights \(w_{vhj}\) of sum zero on each block.
Only finitely many places have nonzero weights. Denote by \(D_v(h)\)
the volume of \cite[Definition 6.17]{ASH} on the leading rows with
this basis and these weights. In particular the rows are specified
before applying \(g\), the shifts on the base band are \(uw_{vhj}\),
and the local length includes the adjustments for denominators
and signed shifts. We use the volume of the given rows, including
their scalings. The passage to saturated layers will be made
separately. Give the full row space conjugation-compatible Hermitian
metrics and give block \(h\) the quotient metrics on \(H_h/H_{h-1}\).
With \(\operatorname{GS}_j(F)\) the length of row \(j\) after
orthogonal projection off its predecessors, set
\[
 G_h=\operatorname{avg}\sum_j\log\operatorname{GS}_j(I_{r_h}),
 \qquad
 S_v=\sum_{h,j}w_{vhj}\operatorname{avg}\log\operatorname{GS}_j(F_{vh}).
\]
For \(D_E=e^{-1}\log|\operatorname{disc} E|\), the quadratic
forms of \cite[\S 8.1]{ASH} are given by
\begin{equation}\label{vol:energy}
 C(f)=\sum_v n_v C_v(f),\qquad
 \mathcal W(f)=A_\Gamma(f)+\tfrac12 D_E R(f^2)
                       +B(f)R(f)/e-C(f).
\end{equation}
Here \(n_v=[E_v:\Q_p]/e\) for \(v\mid p\).
In the notation of \cite[(5.2), (6.3), (6.17)]{ASH},
\(A_\Gamma(f)=A(f)-\tfrac12\log(2\pi\exp(1))R(f^2)\), and
\(C_v(f)\) weights the contact of two distinct aligned slots by
the product of their profile values, counting each pair once.

\begin{theorem}[Volume comparison for filtered jets]\label{thm:volume}
Suppose that each fixed block of the presentation has the following
short row property. For every \(\sigma\in\Gal(E/\Q)\), every
\(\eta>0\), and all sufficiently small \(\delta>0\), the lattice
of the block admits a basis as in \eqref{mn:short} for an unbounded
set of positive integers \(n\) with bounded gaps. The set may depend
on the block and on \(\sigma\).

Let \(I=\{i:R_i>0\}\). At each embedding \(\iota\) choose positive
numbers \(t_i\) for \(i\in I\), compatibly with conjugation, satisfying
\begin{equation}\label{vol:frame}
 \sum_{i\in I} t_i^2|\iota(L_i)y|^2\le \|y\|_*^2
                  \qquad (y\in\C^r),
\end{equation}
where the column norm is dual to the prescribed row norm at \(\iota\).
Then
\begin{equation}\label{vol:comparison}
\begin{aligned}
 \sum_v n_v\sum_h D_v(h)
 &\le \sum_h\Delta_h(B_h-eG_h)+e\sum_v n_v S_v\\
 &\quad+\sum_i\left(C(q_i)-\frac{B_iR_i}{e}
                    +\sum_l\frac{\mathcal W(d_{il})}{c_l}\right)\\
 &\quad+\int\operatorname{avg}\log|D_{\rm mult}|\,dR
            -\sum_{i\in I}R_i\operatorname{avg}\log t_i .
\end{aligned}
\end{equation}
In particular the conclusion holds when each block is semistable.
\end{theorem}

The choice \(t_i=1/(\sqrt{k}\,\|\iota(L_i)\|)\) gives the last
term of \cite[Theorem 8.4]{ASH}. More generally, if \(\Lambda>0\)
bounds the norm of the map sending the Euclidean basis vectors to
the active packet rows, duality gives \eqref{vol:frame} with
\(t_i=1/\Lambda\). A bound at each embedding suffices. This is the
version of \cite[Corollary 8.5]{ASH} used below.

\subsection{The lattice required by the substitution}

For clarity we identify the short row hypothesis with the input to
\cite[Proposition 8.8]{ASH}. Put \(\rho=\exp(\delta)\) and
\(S=\rho^n\). Enclose the order supports in \([a,b]\subset(0,\infty)\)
and include all packet and row changes among the partition cuts.
At the weighted places write a row as
\(\chi=\sum_j x_j\sigma(F_{vh})_j\) and impose
\[
 \log|x_j|_v\le S\min(w_{vhj},\rho w_{vhj}).
\]
A prime \(p\) is resonant if \([S/p,\rho S/p]\) lies in the
closure of one piece of the partition of \([a,b]\). Use the data
from the interior of this piece. For large \(S\) such primes are
unramified and avoid all fixed exceptional places. At \(v\mid p\)
put \(g=\phi_v^{-1}\sigma\), with \(\phi_v\) arithmetic Frobenius.
The required local lattice is
\begin{equation}\label{vol:poles}
 \OO_v^{r_h}+\sum_{r'}p^{-q(r')}\OO_v\,\sigma(r'),
\end{equation}
where \(r'\) runs over the leading rows of this block at the
indicated slot and \(q(r')\) is its order. Elsewhere the lattice
is \(\OO_v^{r_h}\).

To see the agreement with the lattice of Theorem~\ref{thm:rows},
complete the leading rows by coordinate rows of order zero. Only
finitely many bases occur. Outside finitely many primes they and
their inverses are integral at every conjugate place. In such a
basis \eqref{vol:poles} allows denominator \(p^j\) on a row of
order \(j\). A change to any other fixed adapted basis preserves
this description for all large \(p\), since each new row of order
\(j\) uses only old rows of order at least \(j\), and conversely.

A fixed refinement of the partition is harmless even if the
short row property was proved on the original partition. A prime
lost to a new cut \(x\) belongs to \([S/x,\rho S/x]\). Multiplying
every basis row by the product of \(p^m\) over all lost primes
restores integrality there and preserves every other lattice
condition. By the prime number theorem the logarithmic cost is
\(O(\delta S)+o_\delta(S)\) for finitely many fixed cuts. Start
with tolerance \(\eta/2\), choose \(\delta\) small enough, and
discard an initial segment. This yields the asserted tolerance
on the refined partition with bounded gaps. For semistable blocks
Theorem~\ref{thm:rows} gives the required bases directly, since a
set of upper Banach density zero cannot contain arbitrarily long
intervals of integers.

\subsection{Substitution of the auxiliary rows}

We first take integral packet rows spanning \(E^r\). We work in
the test formalism of \cite[\S\S 5.1, 6.4, 7.1]{ASH}. Thus
\(C(T)\) denotes the value of a test at scale zero, distinct from
the contact form \(C(f)\) on profiles, and \(\overline W_v(T)\)
is its mean value at the positive scale \(\kappa_0\) of the
calibration. We use the normalization of \cite[Theorem 7.4]{ASH}.
Here \(u\) is relative frequency, so the actual frequency is
\(\kappa_0u\). Test values are increments over the background
divided by \(A b\omega_0\), where \(A\) counts the output indices,
\(b\) is the batch size and \(\omega_0\) is the output sector mass.
The relevant feature of supply of a reading by a test is that
adjoining the reading then has zero incremental cost.

Take a nonempty finite set of rational primes with set of places
\(\mathcal S_0\) above them containing the supports of the weights,
the volumes, all \(C_v(q_i), C_v(d_{il})\), and the valuations of
all \(g(D_{\rm mult})\). Such a set exists by \cite[\S 6.6]{ASH}.
Choose decreasing positive increments \(b_h\) on the blocks, with
successive gaps large enough for \cite[Theorem 6.21]{ASH} at these
places. Require every gap, including the last gap to zero, to exceed
\(2+2\max |w_{vhj}|+2\max_h\Delta_h\). Choose \(U\) sufficiently
large for the same theorem with \(U>b_1+1+\max |w_{vhj}|\).
The symbol \(b_h\) here denotes the increment written \(t_h\) in
\cite[(8.9)]{ASH}.

Apply \cite[Theorem 7.4]{ASH} with increment bound \(U\), large
calibration parameter \(G\), and prefix index \(1\le L\le L_*\).
Use the base test on the outputs \(X=(x,y)\) and the primed
outputs \(X'=(x',y')\) of that theorem. At each index \(\alpha\)
and batch coordinate, an increment \(b'\) means a tap through
\(d_\alpha+b'\), starting from the basal depth \(d_\alpha\).
All three tests tap \(x'_i-L_i y'\) with increment \(U\).
The additional readings on \(y'_h\) are
\[
\begin{array}{c|cc}
 &\text{row basis}&\text{increment on row }j\\ \hline
 T^0&I_{r_h}& b_h\\
 T^-&I_{r_h}& b_h-\Delta_h\\
 T^v&F_{vh}& b_h+w_{vhj}.
\end{array}
\]
Write \(\mathcal A_\infty\) for the marker cost in the product
formula, using mode M on old markers and \cite[(5.3)]{ASH} on
each group of current markers as in \cite[\S 8.3]{ASH}.

\begin{lemma}\label{vol:neutral}
For every finite set \(\mathcal S\supseteq\mathcal S_0\) of finite
places one has
\begin{equation}\label{vol:pf}
 \sum_{v\in\mathcal S}n_v\bigl(C(T^0)-\overline W_v(T^v)\bigr)
 \le C(T^-)-C(T^0)+\mathcal A_\infty .
\end{equation}
\end{lemma}

\begin{proof}
We detail the use of short rows in the proof of
\cite[Proposition 8.8]{ASH}. Fix the calibration, \(L\), and
\(\mathcal S\). For \(0<\eta<1/3\) choose a common
\(0<\delta<\log 2\) for all pairs \((h,\sigma)\), small enough
that \((1-\rho^{-1})\max_h\Delta_h\le\eta\). For each pair keep
the bands on which the prescribed short bases exist.

\emph{Choosing the bands.}
There are arbitrarily large completely split primes \(P\) for
which one can select, for each pair, \(O_\delta(\log P)\) of its
bands with \(S\ge P\) covering the circle \(\R/(\log P)\Z\) in
logarithmic frequency. Indeed the union of the
\(\delta/8\)-neighborhoods of the good centers
\((n+1/2)\delta\) has positive lower density \(d\) for each pair.
If some point of the circle is at distance at least \(\delta/4\)
from all sufficiently late centers modulo \(\log P\), the periodic
indicator of an interval of length \(\delta/8\) about this point
vanishes on the tail of that union. For distinct primes the periods
have irrational ratio. Equidistribution on the product of the two
circles gives zero limiting covariance. A finite sum of the
indicators, of limiting mean \(\mu\), therefore has limiting
variance at most \(\mu\) and at least \(d\mu^2\).
It follows that \(\sum_P1/\log P\) over the exceptional primes
converges, also after taking the union over the finitely many
pairs. This sum diverges over completely split primes by
Chebotarev. For a remaining prime, cover the circle by choosing
one late center within \(\delta/4\) of each point of a mesh of
spacing at most \(\delta/4\). Each band has log radius \(\delta/2\).
The prime is common to all pairs but the selected bands may differ.

\emph{The value at scale zero.}
Replace the extra coordinate taps of \(T^0\) on block \(h\) by
the windows on \(\chi\,\sigma(y'_h)\) over each selected band at
top \(d_\alpha+b_h\), for each row of the corresponding basis.
Call the result \(T^*\). At scale zero a matrix over \(E\) and
its inverse have no valuation shifts. On each band these windows
are thus equivalent to the coordinate windows on \(\sigma(y'_h)\).
The coordinate argument of \cite[\S 8.3, pp.~152--153]{ASH}
now gives
\[
 0\le\epsilon_P=C(T^0)-C(T^*)=O(P^{-1}).
\]
In detail, in restoring one tap at top \(t\), adjoin an independent
variable with values in an integral basis box of side \(P\).
The \(e\) residue alphabets at the places above \(P\) are independent
by complete splitting. For each conjugate the covering gives a
full simple band by lifting one copy of each piece of the circle.
Choose a common precision for this finite list as in \cite[(6.11)]{ASH}.
Apply the first layer identity and the arbitrary energy formula in
the second part of \cite[Theorem 6.8(vi)]{ASH}, using part (iii) to
identify the windows. The lift of a residue can depend on all the
other residues. The joint cost is \(te\log P\) per unit mass at a
place over \(P\), hence
at least this cost at scale zero by domination. The tap on the box
gives the matching upper bound. The tap on the sum of the variable
and the coordinate supplies the box windows by subtraction.
After attaching the box windows first, decoupling bounds the
remaining cost from below by the missing cost of the coordinate
tap, as in the cited argument. The sum takes at most \((P+2M)^e\)
values if the fixed coordinate range is bounded by \(M\) in the
integral basis. The missing cost is therefore at most
\(te\log(1+2M/P)\) per unit mass. The number of taps restored
is fixed in this limit.

\emph{The fixed places and infinity.}
For an \(E\)-linear combination with coefficient \(c\ne0\),
the extra depth required on the corresponding summand at \(v\)
is \(\log|c|_v/u\) at relative frequency \(u\), by the scalar
rule of \cite[\S 8.3, p.~152]{ASH}. On the selected band
the flag coefficient bounds are at most \(uw_{vhj}\) in
logarithmic absolute value. Thus \(T^v\) supplies \(T^*\) at
\(v\in\mathcal S\), using integrality where the weights vanish.
At infinity the range of the primed outputs is fixed, so the
logarithmic size of the new argument is bounded by
\(S(-\Delta_h+\eta)+K\) for a fixed \(K>0\). Dividing by
\(u\in[S,\rho S]\) gives at most \(-\Delta_h+3\eta\) for large
\(P\). In mode R of \cite[\S 5.1]{ASH} the modified windows are
therefore supplied at scale zero by \(T^-\) with \(3\eta\)
added to its block increments. The additional fee is
\(O_\delta((\log P)/P)\). The marker bound is valid in the
presence of these windows by \cite[Theorem 5.1]{ASH}.

\emph{The resonant places.}
Let \(\mathcal H\) contain all places above primes resonant for
a selected band. For large \(P\) it is disjoint from \(\mathcal S\).
At \(v\mid p\) in \(\mathcal H\), multiply all depths and
background sites by
\[
 z_p=\frac{m\log p}{pa}<1
\]
without changing frequencies or \(\kappa_0\). We verify that
\(z_pT^0\) supplies \(z_pT^*\). The only point involving the
leading rows is the supply of each generator in \eqref{vol:poles}.
For a resonant band put \(J=[S/p,\rho S/p]\),
\(g=\phi_v^{-1}\sigma\) and \(d=z_p(d_\alpha+b_h)\).
A leading row \(r'\) of order \(q\) comes from an equality
\begin{equation}\label{vol:leading}
 r'y'_h+\sum_{h'<h}r_{h'}y'_{h'}
       =\sum_{i:q_i\ge q}a_i L_i y' .
\end{equation}
This is the layer \(q\) condition of the presentation. The
coefficients in these finitely many identities are integral
above all sufficiently large \(p\). Fixed global denominators
can be cleared by integers prime to \(p\).

By \cite[Theorem 7.4(1)]{ASH} the current markers supply the
order \(q_i\) jets on \(x'_i\) on \(J\) through
\(z_p(d_\alpha+U)\), since the marker top divided by its supply
constant exceeds \(d_\alpha+U\). The difference taps transfer
these to \(L_i y'\). The earlier blocks in \eqref{vol:leading}
are tapped through at least \(d+z_p\). The order and scalar
rules of \cite[Theorem 6.8(i),(ii)]{ASH}, together with
additivity, give the order \(q\) jet on \(r'y'_h\) through
\(d+z_p\), and the coordinate tap raises its floor to \(d\).
For \(u\in pJ\) the required height \(H(u)=q\log p/u\)
satisfies \(H(u)\le z_p\), since \(q\le m\) and \(u\ge pa\).
Its energy \(uH(u)=q\log p\) is exactly allowed by
\cite[Theorem 6.8(v), (6.12)]{ASH} at an unramified place.
Consequently at floor \(d\) we have
\[
 J_1(\sigma,pJ,d+H)
 \ \le\ J_q(g,J,d+H(p\,\cdot))
 \ \le\ J_q(g,J,d+z_p).
\]
The first layer reads \(\sigma(r'y'_h)\) by
\cite[Theorem 6.8(iii)]{ASH}. Together with the floor tap this
supplies the window for \(p^{-q}\sigma(r')\) at top \(d\).
All comparisons may be made at a common precision by
\cite[(6.11)]{ASH}, taking the order bound \(m\) and then a
sufficiently large energy bound for the finite list. The integral
completion of the leading rows described above supplies the
whole lattice. Nonresonant bands at this prime use just integral
coefficients. This proves the asserted supply.

By recession, homogeneity at scale zero and domination on the
integral test \(z_pT^0\), as in \cite[\S 8.3, p.~155]{ASH},
\[
 \overline W_v(T^*)\le z_p C(T^0)+(1-z_p)C(T^*)
                      =C(T^*)+z_p\epsilon_P .
\]
For a single band the primes lie in \([S/b,S/a]\), so
\(\sum_p z_p=O(1)\) there by partial summation. Since
\(\sum_{v\mid p}n_v=1\), the total loss from \(\mathcal H\)
is \(O_\delta(\epsilon_P\log P)=o(1)\), independently of the
largest chosen frequency. Apply \cite[(5.1)]{ASH} on
\(\mathcal S\cup\mathcal H\), which contains every possible
denominator of the new windows. Let \(P\) tend to infinity
first with \(\eta,\delta\) fixed, and then let \(\eta\) tend to
zero. The change of the finitely many block depths costs
\(O(\eta)\) on the fixed alphabets. This proves \eqref{vol:pf}.
\end{proof}

\subsection{The graph metric and the two sides of the comparison}

\begin{proof}[Proof of Theorem~\ref{thm:volume}]
Continue first with integral spanning rows. In the predictor
of \cite[(7.3)]{ASH} the difference forms are processed first.
The column norm restricted to their common kernel \(x_i=L_i y\)
is the graph norm
\begin{equation}\label{vol:graph}
 \|y\|_{*,{\rm gr}}^2
   =\|y\|_2^2+\sum_i \exp(-2B_i/e)|\iota(L_i)y|^2 .
\end{equation}
Take \(G_h,S_v\) for the moment in its dual row metric. We explain
why both estimates combined in \cite[(8.21)]{ASH} hold for these
blocks. All errors in what follows tend to zero as \(G\to\infty\),
after the limits in Lemma~\ref{vol:neutral}. Write
\(\langle\cdot\rangle_L\) for the mean over \(1\le L\le L_*\).
Let \(\bar W\) be the mean residual width, \(P_L\) the prefix
modulus, and \(\bar\ell_l\) the mean nominal log length of the old
bands on leaf \(l\), in the notation of \cite[\S 8.4]{ASH}.

\emph{The upper estimate.}
In the pure test the coefficient for a common increment on block
\(h\) in the predictor, with the pivot deduction, is
\[
 r_h e(\bar W-\log P_L)+eG_h-B_h .
\]
Indeed projection off the preceding blocks gives precisely the
quotient metric, and summing the coordinate pivot indicators of
\cite[(7.1)]{ASH} within the block telescopes to
\eqref{vol:prefix} integrated against \(dB\). The ordering of the
increments in both \(T^0,T^-\) follows from the prescribed gaps.
Part (3) of \cite[Theorem 7.4]{ASH} thus gives
\[
 \langle C(T^-)-C(T^0)\rangle_L
  =-(\bar W-\langle\log P_L\rangle_L)R_*
       +\sum_h\Delta_h(B_h-eG_h)+o(1).
\]
The marker estimate \cite[(8.14)]{ASH} uses only the marked leaves
and their second moments from \cite[(7.2)]{ASH}. In particular it
has no hypothesis on the leading rows. The dilation of the nominal
bands by \(c_l\) multiplies the reciprocal lengths and the kernel
by \(1/c_l\), and \(d_{il}^2=d_{il}\). Hence the estimate reads
\[
 \mathcal A_\infty\le
 \bar W R_*+\sum_{i,l}
 \frac{\mathcal W(d_{il})+C(d_{il})+R_{il}\bar\ell_l/e}{c_l}+o(1).
\]
Defining
\[
 \mathcal B_L=R_*\log P_L+
       \sum_{i,l}\frac{C(d_{il})+R_{il}\bar\ell_l/e}{c_l},
\]
we obtain the upper bound on the averaged right side of
\eqref{vol:pf}
\begin{equation}\label{vol:upper}
 \langle\mathcal B_L\rangle_L+
 \sum_h\Delta_h(B_h-eG_h)
      +\sum_{i,l}\frac{\mathcal W(d_{il})}{c_l}+o(1).
\end{equation}

\emph{The lower estimate.}
Put \(\mathscr L_v=C(T^0)-\overline W_v(T^v)\).
As in \cite[\S 8.5]{ASH}, let \(\mathcal S_1\) consist of all
places over primes at which a nominal old band meets \(p\)
times a current band on the same leaf of a packet. For fixed
\(G\) the set is finite, and for large \(G\) it is disjoint from
\(\mathcal S_0\). The reduced depth estimate of
\cite[Lemma 8.9]{ASH} uses calibration of the prior, recession,
and the range bounds on the outputs. It applies to \(T^0\) and
to the mixed tests below, with increments bounded by \(U\).
On \(\mathcal S_1\) the weights vanish. The comparison of old
and current markers in \cite[(8.16)]{ASH} therefore applies
directly, giving
\[
 \sum_{v\in\mathcal S_1}n_v\mathscr L_v
       \ge \sum_{i,l}\frac{R_{il}\bar\ell_l}{e c_l}-o(1).
\]
Here the factor \(1/e\) comes from the count for a prescribed
Frobenius element, and the marker comparison acts on each leaf
before any change of packet rows.

Fix \(v\in\mathcal S_0\). Take the mixed test \(Y\) on \(X'+Z'\)
with the difference and flag rows of \(T^v\), where \(T_Z\) is
the base on the independent reserve \(Z\) of the calibration.
The identity \cite[(8.17)]{ASH} is
\[
\begin{aligned}
 \mathscr L_v
 &= C(Y)-\overline W_v(Y)\\
 &\quad+\bigl(\overline W_v(Y)-\overline W_v(T^v)-C(T_Z)\bigr)\\
 &\quad-\bigl(C(Y)-C(T^0)-C(T_Z)\bigr).
\end{aligned}
\]
The prior estimate \cite[(8.18)]{ASH} bounds the first line below by
\[
 \sum_{i,l}\frac{C_v(d_{il})}{c_l}+R_*\nu_v(P_L)-o(1).
\]
It uses the contacts within each marked leaf and the overlap of
the packet jets with the prefix, as given by
\cite[Proposition 6.20]{ASH}. These are determined by the original
indicators.

For the second line, the common probe of
\cite[Theorem 6.21, (6.28)]{ASH} has capacity above the prefix
\begin{equation}\label{vol:overlap}
 \Pi_v=\sum_h\bigl(b_h B_h+D_v(h)\bigr)
       -\int\nu_v\bigl(g(D_{\rm mult})\bigr)\,dR-\sum_i C_v(q_i).
\end{equation}
The hypotheses for that formula are precisely independence of
the active rows, preservation of all \(V_j\), independence of the
leading restrictions within each block, and sufficiently separated
increments. In particular \cite[Lemma 6.18(b),(c)]{ASH} gives the
displayed determinant term and the block volumes for these rows.
The required prefix extension has a fixed number of extra digits
at \(v\), since the packet data and \(U\) are fixed. The depth
\(T_P-d_\alpha\) exceeds the threshold in Theorem 6.21 uniformly
in \(L,\alpha\) by the calibration bounds.

For completeness, the base on \(X'\) supplies the jets and the
prefix, hence the common probe. The mixed taps and the two
prefixes supply the same probe on \(X'+Z'\), so subtraction
supplies it on \(Z'\). It lies between the prefix and its fixed
extension. By \cite[Theorem 7.4(5), (7.4)]{ASH} the mean cost
of this intermediate reading on \(Z'\) is at least
\(\Pi_v-o(1)\) in \(L\)-average. Attaching it before the mixed
taps leaves the two factors independent. Decoupling then bounds
the remaining cost below by that of the taps with \(Z'=0\).
This is the exchange in \cite[(8.19)]{ASH}, giving a lower bound
\(\Pi_v-o(1)\) for the averaged second line.

For the third line, before its minus sign, the matrix of the
mixed test is
\[
 \begin{pmatrix}I_k&-L_\circ\\0&\bigoplus_h F_{vh}\end{pmatrix},
 \qquad L_\circ=(L_i)_{i=1}^k
\]
with \(L_i\) stacked as rows. It is integral, unimodular and fixed
as \(G\) grows. Its increments are nonincreasing in \([0,U]\).
Thus \cite[Theorem 7.4(3),(4)]{ASH} applies. In each block the
sum of the weights is zero, and the mean log determinant of
\(F_{vh}\) vanishes by the product formula for a unit. The terms
for the common increment cancel between the two predictors,
leaving \(eS_v\) and the pivot deduction from \(T^0\). Hence
\[
 \langle C(Y)-C(T^0)-C(T_Z)\rangle_L
           \le eS_v+\sum_h b_h B_h+o(1).
\]
This cancels the common increments in \eqref{vol:overlap}.
Summing over \(\mathcal S_0\) uses
\(\sum_v n_v\nu_v(P_L)=\log P_L\) and
\(\sum_v n_v\nu_v(g(D_{\rm mult}))
=\operatorname{avg}\log|D_{\rm mult}|\) at each slot. After adding
the estimate on \(\mathcal S_1\), the averaged left side of
\eqref{vol:pf} for \(\mathcal S=\mathcal S_0\cup\mathcal S_1\)
is bounded below by
\[
 \langle\mathcal B_L\rangle_L+\sum_v n_v\sum_h D_v(h)
 -e\sum_v n_v S_v-\int\operatorname{avg}\log|D_{\rm mult}|\,dR
 -\sum_i C(q_i)-o(1).
\]
Compare with \eqref{vol:upper}, cancel the common term and let
\(G\to\infty\). In the graph metric this gives
\begin{equation}\label{vol:graphbound}
\begin{aligned}
 \sum_v n_v\sum_h D_v(h)
 &\le \sum_h\Delta_h(B_h-eG_h)+e\sum_v n_v S_v\\
 &\quad+\sum_{i,l}\frac{\mathcal W(d_{il})}{c_l}
       +\sum_i C(q_i)+\int\operatorname{avg}\log|D_{\rm mult}|\,dR .
\end{aligned}
\end{equation}

\emph{Passage to prescribed metrics.}
We give the limiting argument of \cite[\S 8.6]{ASH}, keeping
track of the hypothesis on the blocks. Discard packets outside
\(I\), whose orders vanish. Fix the dual metric and \(t_i\) in
\eqref{vol:frame}. At each embedding take the positive semidefinite
square root \(A_\iota\) of the Hermitian form
\[
 \|y\|_*^2-\sum_{i\in I}t_i^2|\iota(L_i)y|^2 .
\]
The square roots are compatible with conjugation. For large \(H\)
choose \(a_i\in E^\times\) and an integral matrix \(A_H\) so that
\(a_i L_i\) is integral and, simultaneously at all embeddings,
\[
 \iota(a_i)=\exp(H+B_i/e)t_i+O(1),\qquad
 \iota(A_H)=\exp(H)A_\iota+O(1).
\]
Indeed one can round in the lattice of a fixed integer multiple
of \(\OO_E\) that clears the denominators, and round matrix entries
in \(\OO_E\). Adjoin the rows of \(A_H\) and \(I_r\) as packets
with empty markings and the original shares. The resulting rows
are integral and spanning even when \(I\) is empty. By
\eqref{vol:graph} the new squared graph norm on columns, multiplied
by \(\exp(-2H)\), converges to \(\|y\|_*^2\).

Keep the triangularized rows fixed. Each filtered space is
unchanged by the scaling of the active packet rows. Hence the
leading rows, the short row lattices, and all \(D_v(h)\) are
unchanged. In the product of determinants the new packet basis
contributes the extra factor \(\prod_{i\in I}a_i^{-q_i}\).
The integrated log determinant therefore changes by
\[
 -\sum_{i\in I} R_i\operatorname{avg}\log|a_i|
 =-H R_*-\sum_i B_iR_i/e
          -\sum_{i\in I}R_i\operatorname{avg}\log t_i+o(1).
\]
By continuity of the quotient metrics and Gram determinants,
the graph quantities are \(G_h-r_hH+o(1)\) and \(S_v+o(1)\)
in terms of the desired ones, the latter because each weight
sum is zero. The resulting \(eH\sum_h r_h\Delta_h=HR_*\)
cancels the first term of the change in log determinant.
Apply \eqref{vol:graphbound} for each fixed \(H\) before taking
\(H\to\infty\). The limit is \eqref{vol:comparison}.
\end{proof}

\section{Packet presentations for ordered lists}
\label{pk:section}

We construct the packets needed to apply the volume comparison to a
symmetric power. Two obstacles occur in rank greater than two.
Monomials associated with a single flag can change their relative order
from one interval to the next. Also, negation of the centered orders
need not permute the monomials. We use the partial order on monomials
given by the flag, and compute the contribution of the auxiliary lines
directly. The scalar constructions in \cite[\S\S 9.2--9.4]{ASH} will
be used without change.

\subsection{The four errors and the assertion}

Fix a totally imaginary finite Galois field \(E_0/\Q\) and the data of
Theorem~\ref{thm:main} over \(E_0\), with \(r\ge 2\), before imposing
semistability. Let the envelope \(b\) be rational. Take a nonnegative
integral step function \(t\) of compact support, common to all labels,
with
\[
       t(u)\ge \max_g\{b_g(u),\mu_g(u)\}.
\]
Fix a compact interval in \((0,\infty)\) containing all supports, and
a finite partition of it on which the data, including \(t\), are
constant. We call this interval the core. In refining the partition
we keep the classes of the marked pieces. An unmarked piece may be
split into separate unmarked pieces, since its centered vector is zero.

For an odd prime \(M\) unramified in \(E_0\), write
\(E=E_0(\zeta_M)\), \(e=[E:\Q]\), and pull back the data to \(E\).
We specify the classes after this extension below. For \(n>0\) divisible
by \(r\) put
\[
 \mathcal I_n=\{m\in\Z_{\ge 0}^r:{\textstyle\sum_i} m_i=n\},\qquad
 d_n=|\mathcal I_n|=\binom{n+r-1}{r-1}.
\]
The coefficient arising from second moments is
\[
 J_n=\binom{n+r}{r+1}=\frac{d_n n(n+r)}{r(r+1)} .
\]
Give \(U=\Sym^n(E^r)\) its quotient metric from the tensor power at
each embedding. For a piece \(s=(g,I)\), write \(X_{s,i}\) for the
rows of the chosen adapted basis before applying \(g\). The required
leading rows and orders, omitting orders zero, are
\begin{equation}\label{pk:target}
 X_s^m=\prod_i X_{s,i}^{m_i},\qquad
 q'_{s,m}=nt_s+v_{s,m},\qquad v_{s,m}=m\cdot a_s,\qquad m\in\mathcal I_n .
\end{equation}
Indeed, \(q'_{s,m}=n(t_s-\mu_s)+\sum_i m_iq_{s,i}\) is a nonnegative
integer.

Recall the accounting in \cite[Definition 9.4]{ASH}. A presentation
has a triangularization with the prescribed leading rows on \(U\)
and only scalar blocks besides \(U\). Use the orthogonal sum metric,
with unit scalar coordinates and leading row \(1\) on each active
scalar block. Denote the orders of the packets and the scalar blocks
by \(q_i^{\rm pkt}=\sum_l d_{il}\) and \(f_h\), respectively.
Write \(R_i=R(q_i^{\rm pkt})\), and let \(\Lambda\ge 1\) bound
the operator norm, at every embedding, of the map from the Euclidean
packet space taking the standard basis to the packet rows.
Write \(L_\infty\) for the integral against \(dR\) of the mean over
embeddings of the sum, over blocks and positive levels, of the log
volumes of the leading rows at that level. For a target value
\(\mathcal A_{\rm sym}\) the errors are
\begin{equation}\label{pk:errors}
\begin{aligned}
 \epsilon_{\rm disp}
   &=\sum_i\left(\sum_l\frac{\mathcal W(d_{il})}{c_l}
                             -\mathcal W(q_i^{\rm pkt})\right),\\
 \epsilon_{\rm res}&=\sum_{h\ {\rm scalar}}\mathcal W(f_h),\\
 \epsilon_\Gamma
   &=\sum_i A_\Gamma(q_i^{\rm pkt})
          -\sum_{h\ {\rm scalar}} A_\Gamma(f_h)-\mathcal A_{\rm sym},\\
 \epsilon_{\rm met}
   &=\int\operatorname{avg}\log |D_{\rm mult}|\,dR
                   +(\log\Lambda)\sum_i R_i-L_\infty .
\end{aligned}
\end{equation}

\begin{theorem}\label{thm:packet}
For each \(\varepsilon>0\), all sufficiently large \(M\) as above
and then all sufficiently large multiples \(n\) of \(r\), there is a
finite packet presentation of \eqref{pk:target} with
\begin{equation}\label{pk:budget}
  \mathcal A_{\rm sym}
      = d_n A_\Gamma(\widehat{nt})+J_n\mathcal A_{*,b}(a)
\end{equation}
such that
\[
 |\epsilon_{\rm disp}|+|\epsilon_{\rm res}|+
 |\epsilon_\Gamma|+|\epsilon_{\rm met}|\le\varepsilon e J_n .
\]
Here the hat denotes repetition at all labels of \(E\).
\end{theorem}

The proof occupies the remainder of this section. We abbreviate
\(d=d_n\) and \(J=J_n\).

\subsection{Components and scalar lines}

The graph on \(\Gal(E/\Q)\) has edges \(g,cg\) for complex conjugations
\(c\). Its components lie in pairs of fibres above \(h,-h\) in
\((\Z/M\Z)^\times\), with one side in each fibre. Each fibre has
cardinality \([E_0:\Q]\), since the minimal polynomial of
\(1-\zeta_M\) stays Eisenstein at the places over \(M\).
Every complex conjugation of \(E_0\) lifts to one of \(E\). Thus
restriction maps the subgroup generated by products of two complex
conjugations onto its counterpart for \(E_0\). In particular, a side
maps onto a side even when the two sides downstairs coincide.

For a class with just one label downstairs, make a separate copy for
each lift of that label. For a class with several labels, intersect its
inverse image with the individual components. These choices preserve
the class conditions. In the second case, on each side separately the
intervals of the class and the full vector \(a_s\) on them are common
to the labels of that side. The same holds for \(b_s\) throughout the
side, in both cases. At each embedding, an interacting pair of pieces
has either equal or conjugate labels. Each such pair downstairs has
\([E:E_0]\) lifts for a fixed lift of the embedding, with the same
class relation. In fact a conjugation acts nontrivially on \(E_0\), and
the two endpoints of an edge upstairs are in the same component.
Averaging over embeddings therefore preserves
\(\mathcal A_{*,b}(a)/e\) and \(A_\Gamma(\widehat{nt})/e\), with
the appropriate field degree in each denominator.

Here is the scalar input from \cite[Lemma 9.11 and Corollary 9.12]{ASH}.
One may supply a line of prescribed orders from packets, or absorb
such a line using fresh packets. Call these two operations a source
and a sink. The remaining outputs are scalar residue lines. Prescribe
zero outside the core of one component. On each side of the component
choose integral profiles \(0\le L\le H\) on the core partition. Each
label receives either \(L\) or \(H\) throughout the core. We use only
requests for which at most one side has \(L\ne H\).
For orders bounded by \(Cn\), with \(C\) fixed, and an integer
\(K\ge 1\), the bounds per operation in the common truncation limit are
\begin{equation}\label{pk:scalar}
\begin{aligned}
  \text{dispersion}&=O_{M,K}(n),\\
  \text{residue}&=O_M\bigl(K(1+n/K)^2\bigr),\\
  \sum_{\rm in} A_\Gamma-\sum_{\rm out} A_\Gamma&=O(n^2/M).
\end{aligned}
\end{equation}
The prescribed line enters the last difference on the output side
of a source and on the input side of a sink. The last bound is
uniform in \(M,K\) and in the truncation. The operations use common
dyadic shares and a common truncation of the null profiles. For fixed
\(M,K\) their packet counts, numbers of steps and operator norms
are bounded independently of \(n\) and the truncation, and each
packet has \(R_i=O_{M,K}(n)\). The determinant maps at positive
levels preserve volumes. The auxiliary packet profiles can extend
outside the core, but the prescribed lines are zero there.

\subsection{How a flag orders monomials}

For instance, the ordered vectors \((3,-1,-2)\) and \((2,1,-3)\)
give opposite comparisons of \(X_1X_3\) and \(X_2^2\). Multiplying
both by the same monomial preserves the reversal in every degree
\(n\ge 2\).
For \(m,m'\in\mathcal I_n\) put \(m'\succeq m\) if
\(\sum_{i\le k}m'_i\ge\sum_{i\le k}m_i\) for every \(k<r\).
A change between bases adapted to the same ordered flag is lower
triangular. It expands \(X_s^m\) only into monomials with indices
\(m'\succeq m\). Moreover
\[
 v_{s,m'}-v_{s,m}
    =\sum_{k<r}(a_{s,k}-a_{s,k+1})
                     \sum_{i\le k}(m'_i-m_i)\ge 0 .
\]
For any nondecreasing function of the score \(v_{s,m}\), the indices
at or above a given threshold therefore form an upper set. The
triangular change and its inverse preserve the span of every such set.
This works simultaneously for every piece of a class, although two
incomparable monomials may occur in opposite orders at different pieces.

For each class we can consequently use one algebraic basis of \(U\)
indexed by \(m\) for all these levels, with its Gram matrix arbitrarily
close to the identity at every embedding. Indeed, choose a basis of
\(E^r\) adapted to the common flag. Orthonormalize in flag order at
each embedding, compatibly with conjugation. Approximate the triangular
matrices by a single triangular matrix over \(E\) with nonzero diagonal,
using density of \(E\) in \(E\otimes_\Q\R\). For an orthonormal basis
of \(E^r\) at an embedding, multiplying the monomial of index \(m\)
by \((n!/\prod_i m_i!)^{1/2}\) gives a unit vector in the symmetric
quotient metric. In fact its symmetric representative is the mean of
\(n!/\prod_i m_i!\) orthogonal unit tensors. Approximate these positive
multipliers by rationals. All the required spans are preserved exactly
and the approximation is taken for fixed \(n\).

\subsection{Changing the orders}

Let \(D\) be a common denominator of \(b\). Choose a positive integer
\(J_0\) and put
\[
  H=D\left\lceil\frac{n}{D J_0}\right\rceil,\qquad
  L_*=\lceil n/H\rceil\le J_0,\qquad h_j=jH \quad(0\le j\le L_*).
\]
Here \(H\) is the mesh size. Write \([x]_\ell^u=\max(\ell,\min(u,x))\).
Start a separate copy of \(U\) on each component by supplying \(d\)
lines with common order \(nt_s\) there, zero elsewhere. These are
fixed profiles on either side. At each level either all lines are
present or none are, so we identify their sum with \(U\) in any
algebraic basis approaching orthonormality.

In round \(j\), the lists on the given component go through the three
states
\begin{equation}\label{pk:clipping}
\begin{aligned}
  &nt_s+[v_{s,m}]_{-b_sh_{j-1}}^{b_sh_{j-1}},\\
  &nt_s+[v_{s,m}]_{-b_sh_{j-1}}^{b_sh_j},\\
  &nt_s+[v_{s,m}]_{-b_sh_j}^{b_sh_j}.
\end{aligned}
\end{equation}
All entries are integers and nonnegative. Indeed \(h_{j-1}<n\) and
\(t_s\ge b_s\), and in the last round \(h_{L_*}\ge n\) gives
the target itself since \(|v_{s,m}|\le nb_s\).
All increases are performed one class at a time before any decrease
in that round. Then do the decreases, again one class at a time.

For one operation on a class \(\mathcal N\), select the indices \(m\)
that change somewhere in \(\mathcal N\) in this operation. Introduce
one new scalar line for each such index and let \(W\) be their
orthogonal sum. On every piece of \(\mathcal N\), give the incoming
line its new order in \eqref{pk:clipping} and the outgoing line the old
one, even if they agree at that piece. Elsewhere in the same component
on the core give both lines the order
\begin{equation}\label{pk:outside}
   nt_z-b_z h_{j-1}\quad\text{for an increase},\qquad
   nt_z+b_z h_j\quad\text{for a decrease}.
\end{equation}
Elsewhere both orders are zero. The first choice is at most every
current entry at \(z\), and the second is at least every current entry
there.

For an increase let \(\iota:W\to U\) identify the auxiliary coordinates
with the selected vectors in the basis of the class. Use the map
\[
     T:U\oplus W\longrightarrow U,\qquad T(v,w)=v+\iota w .
\]
The first block is \(\ker T=\{(-\iota w,w):w\in W\}\), with
coordinate \(w\), and the second is the quotient \(U\).
On each level take intersection for the kernel and image for the
quotient. Within the class the quotient receives the larger order of
each pair and the kernel receives the smaller. Outside it, any level
with a nonzero part of \(W\) contains all of \(U\), so intersection and
image preserve the original levels on \(W\) and \(U\). When \(W\) is
absent the map on the level is the identity.

For a decrease let \(\pi:U\to W\) be the coordinate projection for
that same class basis. Take the graph of \(\pi\) first and the quotient
second, using the map
\[
          (v,w)\longmapsto w-\pi v .
\]
The graph receives the smaller order and the quotient the larger.
Outside the class a level containing a nonzero part of \(U\) contains
all of \(W\), so the graph and quotient retain the old levels on \(U\)
and \(W\). With \(U\) absent the map on the level is the identity.
These facts justify the exchanges for arbitrary flags on the other
pieces.

We check the scalar requests for both the incoming and outgoing lines.
For a class on one label and an increase, use the first profile of
\eqref{pk:outside} as the low profile on both sides. The high profile
agrees with it except on the class intervals on the chosen side,
where it is the requested new or old order. Only the chosen label
takes the high profile. For a decrease use the second profile of
\eqref{pk:outside} as the high profile, modifying the low profile on
those intervals and giving it just to the chosen label. This varies
at most one side. For a class on several labels, the intervals and
the full vector \(a_s\) are common on each side, as are the clipping
bounds. Hence for each fixed \(m\) both requests are constant across
the labels on each side, and one can set the low and high profiles
equal. All requests are bounded by \(Cn\) with \(C\) independent of
\(J_0,M,K,n\), since \(h_{L_*}< n+H\) and \(H\le n+D\).
Thus \eqref{pk:scalar} applies. Each outgoing \(W\) splits at every
slot in the same scalar coordinates. Send these to separate sinks and
continue the construction with \(U\) alone.

\subsection{Triangularization and the metric}

At the end, take the sum of the component copies of \(U\) as a
quotient onto one \(U\). A positive level is active in at most one
copy, where this quotient acts isometrically. Its kernel has order
zero and can be placed in scalar coordinates. These operations give
a single increasing flag on the packet space by the refinement rule
of \cite[\S 9.3]{ASH}. More explicitly, to combine selected blocks
from independent constructions, place all their preceding blocks
first, then the sum of the selected blocks and then all successors,
keeping the order within each construction. At a split, the two
outputs are refined separately. Fresh inputs for subsequent operations
come from disjoint packets, so a block already separated from \(U\)
never needs to be combined with it again.

If \(F_i\) is this increasing flag and \(P[k]\) the packet level of
order at least \(k\) at one slot, the induced level on the \(i\)-th
block is
\[
         (P[k]\cap F_i)/(P[k]\cap F_{i-1}).
\]
Lifting each adapted row of order \(k\) into \(P[k]\cap F_i\)
therefore gives bases on all positive levels simultaneously, as in
\cite[Lemma 9.10]{ASH}. In particular we can choose the actual rows
\eqref{pk:target} on the final symmetric block and \(1\) on each
active scalar block. This is the triangularization with the required
leading restrictions.

The coordinate maps in an exchange are
\[
  (v,w)\mapsto(w,v+\iota w),\qquad
  (v,w)\mapsto(v,w-\pi v).
\]
As the class bases approach orthonormality their norms have upper
limits at most \(2\). On a level within the class the determinant
map from the two output levels to the input level has limiting volume
ratio one. Indeed, in each selected pair with both coordinates present
the change has absolute determinant one, and with just one present
that coordinate maps to the surviving output with coefficient one.
Unselected coordinates are unchanged. Outside the class the full
space conditions just proved give a triangular change up to permutation
or the identity on the level. These preserve the volume for any flag
on that piece. The initial identifications also have volume ratios
tending to one. With \(m_0\) components, recording the sum and the
coordinates of the first \(m_0-1\) copies in bases approaching
orthonormality gives limiting norm at most \(\sqrt{1+m_0}\).

The determinant maps multiply under refinement. For every fixed
finite truncation and fixed orders it follows that
\[
   \int\operatorname{avg}\log |D_{\rm mult}|\,dR-L_\infty
                  \longrightarrow 0
\]
as the algebraic bases approach the specified orthonormal bases.
This uses only finitely many slots of constancy and levels. The
positive level volumes in the scalar operations are already exact.
The \(d\) initial sources and the sources or sinks in a given
exchange act in parallel on orthogonal sums. Their norms take the
maximum, and for fixed \(J_0,M,K\) the number of successive maps is
bounded independently of \(n\) and the truncation. Consequently
\(\Lambda\) in \eqref{pk:errors} may be chosen independently of both
for all sufficiently close approximations.

\subsection{The contribution of two pieces}

Write \(A_\Gamma(f)=\sum_s\alpha_s f_s^2-
\sum_{\{s,z\}}\kappa_{sz} f_sf_z\) on the core, where the pairs are
unordered and distinct and \(\kappa_{sz}\ge0\). In this computation
the scalar lines at the exchanges have zero orders off the core.
Let \(Q_{\rm lines}\) be the sum of the last differences in
\eqref{pk:scalar}. If \(w^{\rm in},w^{\rm out}\) denote individual
incoming and outgoing auxiliary orders, put
\[
 \mathcal B=d A_\Gamma(\widehat{nt})
      +\sum_{\rm auxiliary\ lines}
         \bigl(A_\Gamma(w^{\rm in})-A_\Gamma(w^{\rm out})\bigr).
\]
An initial line is an output of a source. Each auxiliary input is
also an output of a source and each auxiliary output an input to a
sink. Since distinct components have no interactions, cancellation
gives
\begin{equation}\label{pk:balance}
   \epsilon_\Gamma=Q_{\rm lines}+\mathcal B-\mathcal A_{\rm sym}.
\end{equation}
This computes \(\mathcal B\) without matching monomial indices
between unrelated flags.

For the lists at two pieces the moment identities are
\begin{equation}\label{pk:moments}
 \sum_m v_{s,m}=0,\qquad
 \sum_m v_{s,m}v_{z,m}=J\langle a_s,a_z\rangle .
\end{equation}
Indeed \(\sum_m m_i=dn/r\) by symmetry. The generating functions for
\(\sum_m m_i(m_i-1)\) and \(\sum_m m_i m_j\) for \(i\ne j\) are
\(2x^2/(1-x)^{r+2}\) and \(x^2/(1-x)^{r+2}\), respectively.
Thus in the matrix \(\sum_m mm^{\mathsf T}\) the diagonal entries
exceed all other entries by \(J\), and each \(a_s\) has sum zero.

At a single piece the changes of squares telescope from the initial
list to the final one. The same holds for a product at two pieces
of the same class, since every selected index is exchanged at both.
By \eqref{pk:moments} the resulting factors multiplying \(\alpha_s\)
and \(-\kappa_{sz}\) are respectively
\[
  d(nt_s)^2+J\|a_s\|^2,\qquad
  dn^2t_st_z+J\langle a_s,a_z\rangle .
\]

Now fix pieces \(s,z\) in distinct classes with \(\kappa_{sz}>0\).
They belong to the same component. Write \(D^+_{s,m,j}\) for the
increase and \(D^-_{s,m,j}\) for the magnitude of the decrease
in \eqref{pk:clipping}, taking either to be zero if no change occurs.
When the class of \(s\) changes, the auxiliary order at \(z\) is
given by \eqref{pk:outside}. The terms proportional to \(nt_z\)
cancel on summing over \(m,j\), by the first identity in
\eqref{pk:moments}. The same cancellation holds at the other end.
After removing the common term \(-\kappa_{sz}dn^2t_st_z\), the
contribution is \(\kappa_{sz}(T_{sz}+T_{zs})\), where
\[
 T_{sz}=b_z\sum_{m,j}
                  \bigl(h_{j-1}D^+_{s,m,j}+h_jD^-_{s,m,j}\bigr).
\]
If \(b_sb_z=0\) this contribution vanishes. Otherwise fix \(m\) and
write \(v=v_{s,m}\), \(y=|v|/b_s\) and
\(D_j=\min(y,h_j)-\min(y,h_{j-1})\). For \(y\in[h_{k-1},h_k]\)
put \(\delta(y)=(y-h_{k-1})(h_k-y)\), a definition consistent
at endpoints. Then
\[
 \sum_j (h_{j-1}+h_j)D_j=y^2+\delta(y),\qquad
 \sum_j (h_j-h_{j-1})D_j=Hy .
\]
The first follows by telescoping the complete mesh intervals and
evaluating the last partial interval. The second uses the constant
mesh size. When \(v>0\) the increments \(b_s D_j\) are charged at
the left endpoints, and when \(v<0\) at the right endpoints. Thus
this index contributes to \(T_{sz}\) the quantity
\[
   \frac{b_z}{2b_s}v^2-\frac{b_zH}{2}v+
                         \frac{b_sb_z}{2}\delta(y).
\]
The linear term sums to zero over all \(m\), without a symmetry
assumption on the distribution of the scores. Adding the contributions
from both ends gives
\begin{equation}\label{pk:mesh}
 0\le T_{sz}+T_{zs}
   -\frac{J}{2}\left(\frac{b_z}{b_s}\|a_s\|^2+
                      \frac{b_s}{b_z}\|a_z\|^2\right)
       \le \frac{d b_s b_z H^2}{4} .
\end{equation}
In particular this retains the second square when \(a_s=0<b_s\).

At a fixed embedding the kernel pairs only pieces with the same
label or conjugate labels. There are \(e\) labels and \(e/2\)
conjugate pairs. The core partition is fixed and the integrals
for distinct intervals with a common endpoint are finite, since
\(1/(x+y)\) is integrable on a bounded square at the origin after
translation and reflection at that endpoint. Hence
\(\sum_{\{s,z\}}\kappa_{sz}b_s b_z=O(e)\), uniformly in \(M\).
The diagonal, the pairs in one class and \eqref{pk:mesh} now give
\[
             \mathcal B=\mathcal A_{\rm sym}+O(edH^2).
\]

\subsection{Choice of the parameters}

The core partition, the profiles and the original field are fixed
before \(J_0\) is chosen. The mesh changes only the orders on these
pieces. Each pair of opposite cyclotomic fibres contains at most
\(2[E_0:\Q]\) labels, so its number of core pieces is bounded
independently of \(M\). Each class needs at most \(d\) new lines
per operation. Including the initial sources, the number of sources
and sinks is therefore \(O(eJ_0d)\). Fix \(J_0,M,K,n\), first take
the limit in the basis approximations for each truncation and then
let the common truncation tend to infinity. Equations
\eqref{pk:scalar}, \eqref{pk:balance} and the volume estimates give
the following estimates for the upper limits.
\begin{equation}\label{pk:limits}
\begin{aligned}
 |\epsilon_{\rm met}|+|\epsilon_{\rm disp}|
     &=O_{J_0,M,K}(dn),\\
 |\epsilon_{\rm res}|&=O_M\bigl(eJ_0dK(1+n/K)^2\bigr),\\
 |\epsilon_\Gamma|&=O(eJ_0dn^2/M)+O(edH^2).
\end{aligned}
\end{equation}
For the first line there are \(O_{J_0,M,K}(d)\) packets, each with
\(R_i=O_{M,K}(n)\). The last line has constants independent of \(K\).

Divide by \(eJ\) and take the upper limit as \(n\) tends to infinity
through multiples of \(r\). Since \(H\le n/J_0+D\) and
\(J=dn(n+r)/(r(r+1))\), the normalized total is bounded by
\[
            O(J_0^{-2})+O(J_0/M)+O_M(J_0/K).
\]
Choose \(J_0\), then \(M\), then \(K\) sufficiently large, in that
order, to make this bound strictly less than \(\varepsilon\).
For each sufficiently large admissible \(n\), choose a sufficiently
large finite common truncation and finally sufficiently accurate
algebraic bases. Further subdivisions introduced by the scalar
packets leave the core forms unchanged by additivity of the interval
integrals and the subdivision identity for \(A_\Gamma\). This proves
Theorem~\ref{thm:packet}.

\section{Transfer to the spectral height inequality}\label{tr:section}

We prove the sufficiency assertion in Theorem~\ref{thm:main}.
Assume the filtrations are semistable and fix the metrics, classes
and envelope in that theorem.
We use Theorem~\ref{thm:rows} only on the original space \(V=E^r\).
It gives the following property for each automorphism \(\sigma\) and
each \(\eta>0\). For all sufficiently small \(\delta>0\), the resonant
lattice at \(S=\exp(k\delta)\) contains an \(E\)-basis of rows with
\begin{equation}\label{tr:bound}
       \log\|\chi\|_\infty\le S(-\Delta+\eta),
       \qquad \Delta=R(\mu)/e ,
\end{equation}
on an unbounded set of indices \(k\) with bounded gaps.
This is the short row hypothesis of Theorem~\ref{thm:volume}.
Indeed, a set of exceptional indices of zero upper Banach density
contains no arbitrarily long intervals.
We explain how to transport \eqref{tr:bound} through all the choices
made in constructing a packet presentation.

For \(r=1\), local saturation gives the scalar contact \(C_v(\mu)\),
all the weights vanish and the centered orders are zero. Both sides
of the inequality vanish. Throughout the proof let \(r\ge2\).

\subsection{Enlarging the field and refining the partition}

Use the adapted flag basis at \(v\mid p\) chosen in
Section~\ref{mn:section}, unimodular at every place over \(p\).
Two such choices differ by a lower triangular transformation
invertible over \(\OO_E\otimes_{\Z}\Z_p\). It preserves the coefficient
bounds for the nonincreasing weights, as does its inverse, also after
applying \(\sigma\). This explains the use of all the places over \(p\)
in choosing a basis for a single flag.

Under a finite Galois enlargement \(E'/\Q\) containing \(E\), pull
back the data by restriction of automorphisms, embeddings and places.
If \(\sigma'\) restricts to \(\sigma\), each basis in
\eqref{tr:bound} also works for \(\sigma'\) once \(S\) is large enough.
In fact, the resonant primes then avoid ramification in both fields,
and the Frobenius at \(v'\) restricts to the Frobenius at \(v\).
The pole allowances therefore agree on the original rows. The same
holds for the flag bounds, and the maximum norm at infinity is
unchanged. Independence persists under scalar extension, while
\(R(\mu)\) and \(e\) both acquire the factor \([E':E]\).

We can thus arrange that every flag of nonzero weight admits an
adapted basis in \(\GL_r(\OO_{E'})\). For each such flag take
the successive quotients of \(H_{v,i}\cap\OO_E^r\). They are
projective modules of rank one, represented by fractional ideals
\(\mathfrak a\). For each of the finitely many ideals choose
\(h\ge1\) and \(z\in E^\times\) with \(\mathfrak a^h=(z)\), using
finiteness of the ideal class group. Adjoin an \(h\)-th root of
each such \(z\) and take a Galois closure over \(\Q\). Each extended
ideal is generated by the corresponding root, since the group of
fractional ideals is torsion free. The saturated submodules and their
quotients commute with extension of scalars, as one sees by splitting
the inclusions locally. Lifting a generator at each step now gives
the asserted basis. At a place of zero weight both the integral
lattice and the shifted input are independent of the flag, so we
can use the coordinate basis there.

The inequality descends with no change in its normalized terms.
Proposition~\ref{loc:base-change} preserves \(G_v\) at each lift,
and the weights of the places above \(v\) sum to \(n_v\).
Absolute heights are preserved by the product formula.
For the archimedean form, copy a class confined to one automorphism
separately at each lift. For a class with several automorphisms,
take its inverse image in each connected component upstairs.
Every complex conjugation lifts, so the subgroup generated by even
products of conjugations maps onto the corresponding subgroup
downstairs. The conditions on classes and envelopes persist.
At each extended embedding every pair at a single label and every
conjugate edge has exactly \([E':E]\) lifts, with membership in a
common class preserved. For a conjugate edge this uses \(cg\ne g\)
in the totally imaginary field \(E\). The same multiplicity applies
to the diagonal terms. Thus \(\mathcal A_{*,b}(a)/e\) and \(\Phi\)
are unchanged, as in the enlargement argument of
\cite[\S10.3]{ASH}. We write \(E,e\) for the field and degree in use.

We will also refine the common interval partition. A new endpoint
\(u_0\) can remove a resonance only at primes in
\([S/u_0,\exp(\delta)S/u_0]\). Multiply each old basis row by the
product of these primes, each raised to the maximum old order, over
all new endpoints. This removes the poles at the lost resonances
and only improves the bounds at the other finite places.
For a fixed finite refinement the prime number theorem bounds the
logarithm of the multiplier by
\(O(\delta S)+o_\delta(S)\), where \(\delta\) is fixed in taking
\(S\) to infinity. Thus \eqref{tr:bound} persists by first decreasing
its tolerance and then decreasing the upper bound on \(\delta\).
A marked piece retains its class upon subdivision. Internal pair
terms then combine with the diagonal terms by the subdivision
identity for \(A_\Gamma\), and internal terms of a piece with
\(a_s=0\) vanish. Hence the target form is unchanged as well.

\subsection{The symmetric block}

First let the envelope \(b\) have rational values. For
\(\varepsilon>0\) apply \cite[Corollary~9.7]{ASH} to the integer
profile \(\lceil 2\max_g\{b_g(u),\mu_g(u)\}\rceil\). This gives a
nonnegative integer step function \(t\) of compact support with
\begin{equation}\label{tr:trace}
        t(u)\ge\max_g\{b_g(u),\mu_g(u)\},
        \qquad |W_{\Q}(t)|<\varepsilon .
\end{equation}
Write \(\widehat f(g,u)=f(u)\) for a common profile. We use
\(\mathcal W(\widehat f)=e W_{\Q}(f)\) from \cite[\S9.1]{ASH}.
Indeed \(A_\Gamma(\widehat f)=e A_{\rm real}(f)\) by counting the
labels and conjugate pairs, and the different term in the common
scalar contact \eqref{loc:scalar} cancels the discriminant in
\(\mathcal W\).

Choose adapted rows \(X_{s,i}\) of determinant one on each piece,
refining the filtrations in each class by the prescribed common
flag. For a positive multiple \(n\) of \(r\), recall that
\[
 d_n=\binom{n+r-1}{r-1},\qquad
 J_n=\binom{n+r}{r+1}=\frac{d_n n(n+r)}{r(r+1)}.
\]
In \(\Sym^n V\) take every monomial \(X_s^m\), \(|m|=n\), with order
\begin{equation}\label{tr:orders}
 q'_{s,m}=nt(u)+m\cdot a_s=m\cdot q_s+\beta_s,
 \qquad \beta_s=n(t(u)-\mu_s)\in\Z_{\ge0}.
\end{equation}
The mean order is \(nt(u)\). At a finite place take the monomials
of the integral flag basis with weights \(m\cdot w_v\), arranged in
nonincreasing order. These monomials form an integral basis since
taking the symmetric power of the inverse gives an integral inverse.
The weights sum to zero by symmetry.

Apply Theorem~\ref{thm:packet} with \(t\) fixed, making its
cyclotomic enlargement and choosing a sufficiently large multiple
\(n\) of \(r\). It supplies \eqref{tr:orders} as the
leading orders of one block, with only unit scalar blocks besides it.
With the target \eqref{pk:budget}, the sum of the four errors
in \eqref{pk:errors} is at most \(\varepsilon eJ_n\).
Fix this finite presentation, including its final partition, before
choosing the tolerances in \eqref{tr:bound}.

\begin{lemma}\label{tr:symrows}
The symmetric block satisfies the short row hypothesis with
\(\Delta_n=R(\widehat{nt})/e\).
\end{lemma}

\begin{proof}
Fix \(\sigma\). On a band where \eqref{tr:bound} holds with tolerance
\(\eta_0\), take all monomials of degree \(n\) in the resulting
basis rows. At a resonance the local basis \(\sigma X_s\) is
unimodular for large \(S\), since there are only finitely many
basis matrices. In its monomial basis the coefficient of
\(\sigma(X_s^m)\) has pole order at most \(m\cdot q_s\), by expansion
and the ultrametric inequality. At a weighted place the corresponding
coefficient bound follows from
\[
  \sum_i m_i\min(w_{v,i},\exp(\delta)w_{v,i})
    \le \min(m\cdot w_v,\exp(\delta)m\cdot w_v).
\]
At every other place the coefficients are integral. The logarithm
of the maximum norm is at most \(nS(-\Delta+\eta_0)+n\log r\),
since there are at most \(r^n\) terms in any coefficient.

On the same partition take the scalar lattice with pole orders
\(\beta_s\) at the resonances and integral conditions elsewhere.
There is a nonzero scalar \(z\) on every sufficiently high band
with
\[
 \log\|z\|_\infty
      \le -S R(\beta)/e+O(\delta S)+o_\delta(S).
\]
Indeed, the local indices give normalized log covolume
\(-\sum_{p\ {\rm resonant}}\log p\sum_{v\mid p}n_v
\beta(\phi_v^{-1}\sigma,S/p)+O_E(1)\).
The prime count and the scalar minimum calculation in the proof of
\cite[Lemma~8.6]{ASH} give the stated estimate. The implicit constant
may depend on \(n\) and the fixed presentation.

Multiplying every monomial by \(z\) gives pole orders bounded by
\(m\cdot q_s+\beta_s\) as required in \eqref{tr:orders}.
These rows remain a basis, and
\(n\Delta+R(\beta)/e=\Delta_n\). For any desired tolerance
\(\eta>0\) choose \(n\eta_0<\eta/3\), then take \(\delta\) small
and \(S\) sufficiently large. The original set of good bands loses
at most a finite initial segment. This proves the assertion.
\end{proof}

\subsection{The common factor in the volumes and heights}

Write \(D_E=e^{-1}\log|\operatorname{disc}E|\), so
\(D_E=\sum_v n_v\delta_v\). Theorem~\ref{thm:local} gives
\begin{align}
 D_v^{(n,t)}
    &=J_n\left(eG_v+U_v+\tfrac12\delta_v R(\|a\|^2)\right)
        +d_n C_v(\widehat{nt}),                                    \label{tr:finite}\\
 \sum_{|m|=n}(q'_{s,m})^2
    &=d_n(nt(u))^2+J_n\|a_s\|^2.                                  \label{tr:squares}
\end{align}
Here \(D_v^{(n,t)}\) uses the actual leading rows, with \(U_v\)
accounting for the representatives before saturation.

Give \(\Sym^n V\) the quotient metric from \(V^{\otimes n}\).
Denote by \(G_{\rm sym}\) the mean log volume of its coordinate
basis, by \(L_\infty\) the integral of the mean log volumes of its
leading rows summed over the positive levels, and by
\(S_v^{(n)}\) its weighted flag term. We claim
\begin{align}
 L_\infty-e\Delta_nG_{\rm sym}-J_n\sum_v n_v U_v
      &=J_n\int\mathcal H_s\,dR(s),                                \label{tr:heights}\\
 S_v^{(n)}&=J_n S_v,                                               \label{tr:flags}
\end{align}
where
\(\mathcal H_s=\sum_j H(V_{s,j})-\mu_s H(V)\).

At a fixed embedding, let \(\lambda_i\) be the log lengths of an
ordered basis after orthogonal projection off the preceding rows.
For the monomials the corresponding numbers are
\[
       \lambda'_m=\sum_i m_i\lambda_i+
                   \frac12\log\frac{\prod_i m_i!}{n!}.
\]
To see this, order the monomials by decreasing order or weight as
appropriate. Break ties so that replacing an index by a smaller one
moves a monomial earlier. Gram--Schmidt on the original basis
changes a monomial only by adding earlier ones. The monomials in
orthogonal rows are orthogonal for the quotient metric. The lift
of least norm is the average of \(n!/\prod_i m_i!\) distinct
orthogonal tensors of the same norm, which gives the formula.

If \(\sum_i x_i=0\), the factorial terms cancel by permutation
symmetry and the moment identity \eqref{loc:moments} yields
\begin{equation}\label{tr:gs}
        \sum_{|m|=n} (m\cdot x)\lambda'_m
                    =J_n\sum_i x_i\lambda_i .
\end{equation}
Take \(x=a_s\) for the basis \(X_s\). Since
\(\det(\Sym^n X_s)=(\det X_s)^{nd_n/r}=1\),
the mean of \(\sum_m\lambda'_m\) is \(G_{\rm sym}\).
The common order \(nt(u)\) therefore contributes
\(e\Delta_nG_{\rm sym}\) to \(L_\infty\).
The remaining sum on the right of \eqref{tr:gs} uses
\(\sum_i q_{s,i}\lambda_i\), the sum of the log volumes of the
positive levels, minus \(\mu_s\sum_i\lambda_i\).
Subtracting the integrated finite valuations gives the absolute
heights. In that subtraction \(g\) permutes the finite places with
their weights, so the correction is exactly \(J_n\sum_v n_v U_v\).
The full basis has zero finite correction. This proves
\eqref{tr:heights}. Taking \(x=w_v\) in the flag basis proves
\eqref{tr:flags}, since the prefixes of a globally unimodular basis
are primitive at every finite place.

\subsection{Cancellation and passage to the limit}

Apply Theorem~\ref{thm:volume} using Lemma~\ref{tr:symrows}
and the scalar calculation for the remaining blocks. In
\eqref{vol:frame} take the common weight \(\Lambda^{-1}\), where \(\Lambda\)
bounds the operator norm of the packet map at every embedding.
The determinant and frame terms then sum to \(L_\infty\) plus the
metric error. We detail the remaining terms to track the factors of
\(e\) and the signs of the contacts.

By \eqref{vol:energy}, a packet of order \(q\) contributes
\(A_\Gamma(q)+D_E R(q^2)/2\) plus its dispersion to
\eqref{vol:comparison}. At each slot the positive orders are preserved as
a multiset in the triangularization. Hence we may sum the squares
over the blocks instead of the packets. For the sum of the
\(A_\Gamma\) terms use \eqref{pk:budget} plus the corresponding sum
over the scalar blocks and the archimedean error.
For a unit scalar block of order \(f\), subtracting its contact from
the right hand side now leaves
\[
   \frac{R(f)B(f)}e+A_\Gamma(f)+\frac{D_E}{2}R(f^2)-C(f)
   =\mathcal W(f).
\]
The sum of these contributions is the residue error.
The symmetric block has \(B\)-integral \(d_nB(\widehat{nt})\).
Using \eqref{tr:squares} and the bound for the four errors gives
\begin{equation}\label{tr:comparison}
\begin{aligned}
 \sum_v n_v D_v^{(n,t)}
 &\le \frac{d_n}{e}R(\widehat{nt})B(\widehat{nt})
              -e\Delta_nG_{\rm sym} + e\sum_v n_v S_v^{(n)}\\
 &\quad +L_\infty+d_n A_\Gamma(\widehat{nt})+J_n\mathcal A_{*,b}(a)\\
 &\quad +\frac{D_E}{2}
       \left(d_n R\big((\widehat{nt})^2\big)+J_n R(\|a\|^2)\right)
              +\varepsilon eJ_n .
\end{aligned}
\end{equation}

Substitute \eqref{tr:finite} into \eqref{tr:comparison}.
The term in \(J_n\delta_v\) cancels
the term in \(J_nD_E\) after summation. All terms with the factor
\(d_n\) combine to give
\(d_n\mathcal W(\widehat{nt})=d_n e n^2 W_{\Q}(t)\).
Using \eqref{tr:heights} and \eqref{tr:flags} and dividing by \(eJ_n\)
we obtain
\[
 \sum_v n_v G_v
 \le \Phi+\frac1e\mathcal A_{*,b}(a)
          +\varepsilon+\frac{d_n n^2}{J_n}W_{\Q}(t).
\]
Since \(d_n n^2/J_n=r(r+1)n/(n+r)\le r(r+1)\), the last two terms
are at most \((1+r(r+1))\varepsilon\) by \eqref{tr:trace}.
All other terms are unchanged from the original field.
Letting \(\varepsilon\) tend to zero proves the desired inequality
for the fixed rank \(r\).

For real envelopes approximate the positive values from above by
rationals on each side and interval, leaving the zero values fixed.
The finitely many pair terms converge individually. The orders and
all local data stay fixed, so the inequality passes to the limit.

\subsection{Recovery of the inequality on the projective line}\label{tr:binary}

Let \(r=2\). Use a line \(\Lambda_s\) of order \(A_s\) at each
marked slot, so \(q_s=(A_s,0)\). Take flag line \(\alpha_v\) with
weights \((w_v/2,-w_v/2)\) and use metrics of determinant one.
For a line \(L\), semistability reads
\[
 \frac1e R\big(A\,\mathbf 1_{\Lambda_s=L}\big)
          +\sum_{\alpha_v=L} n_v w_v
       \le \frac12\left(\frac{R(A)}e+\sum_v n_v w_v\right).
\]
Indeed the flag contribution to \(\mathcal M(L)\) is
\(w_v(\mathbf 1_{\alpha_v=L}-1/2)\) before weighting by \(n_v\).
This is precisely the stability condition in
\cite[Theorem~10.2]{ASH}. We have
\[
 \mathcal H_s=A_s H(\Lambda_s),\qquad S_v=w_v H(\alpha_v),
\]
\[
 G_v=\frac1e\left(\mathfrak d_v-\tfrac12 C_v(A)
                             -\tfrac14\delta_vR(A^2)\right).
\]
Here \(\mathfrak d_v\) is the volume of the primitive line requests.
For a scalar envelope \(b^{\rm lin}\ge A\), take \(b=b^{\rm lin}/2\).
Since \(a_s=A_s(1/2,-1/2)\), every diagonal and pair term of
\(\mathcal A_{*,b}(a)\) is half the corresponding term of the
scalar form \(A_{*,b^{\rm lin}}(A)\). The class conditions agree
because a complete flag in dimension two is specified by its line.
Consequently the assertion becomes
\[
 \sum_v n_v\big(G_v-w_v H(\alpha_v)\big)
    \le \frac1e\int A_s H(\Lambda_s)\,dR(s)
                +\frac1{2e}A_{*,b^{\rm lin}}(A),
\]
which recovers the independent orders inequality with its original
normalization.

\section{Integer relations among products of primes}\label{app:section}

We prove Theorem~\ref{thm:primes} by applying
Theorem~\ref{thm:main} separately to each proposed relation.
The key estimate controls the primes in a moving interval that
divide a specified coordinate or a sum of coordinates. In the
spectral inequality we put the kernels of these forms at bounded
frequencies. A line at frequency near \(X\) then records the
divisibilities, with one contribution from each of its layers.

Fix \(m\ge3\), set \(r=m-1\), and write
\[
 A_i=\prod_{iX<p\le(i+1)X}p,\qquad
 D=\prod_{i=1}^{m} A_i,\qquad
 L_i(y)=
 \begin{cases}
   y_i & (1\le i\le r),\\
   y_1+\cdots+y_r & (i=m).
 \end{cases}
\]
All constants in this section may depend on \(m\). We take \(X\)
real and sufficiently large.

\begin{proposition}\label{app:gcd}
For every primitive \(y\in\Z^r\),
\begin{equation}\label{app:gcd-bound}
 \sum_{i=1}^m\log\gcd(A_i,L_i(y))
    \le \frac{r-1}{r}\log D +\log\|y\|_2
                           +O_m(X^{3/4}\log X).
\end{equation}
Here \(\gcd(A_i,0)=A_i\), and the error is uniform in \(y\).
\end{proposition}

\begin{proof}
\emph{The filtration and its stability.}
Use \(E=\Q(\sqrt{-1})\), the ordinary Hermitian norms, and zero
weights at all finite places, with \(F_v=I_r\). Give both automorphisms the same
data. Use the intervals
\[
      I_i=[1/(i+1),1/i),\qquad I=\bigcup_{i=1}^m I_i
                                      =[1/(m+1),1).
\]
At frequency \(t\in I_i\) take one layer \(K_i=\ker L_i\)
of dimension \(r-1\).
Each \(I_i\) has mass \(1\) for \(dt/t^2\).
For \(0<k<r\), let \(Z\) be a \(k\)-dimensional subspace of
\(E^r\). Any \(r\) of the \(m\) forms are independent. At most
\(r-k\) forms vanish identically on \(Z\), since they belong to
its annihilator. The mass from the intervals \(I_i\) therefore
satisfies
\[
 \mathcal M_0(Z)=\sum_i\dim(Z\cap K_i)\le mk-(k+1),\qquad
 \frac{k}{r}\mathcal M_0(E^r)-\mathcal M_0(Z)\ge 1-\frac{k}{r}.
\]
The last inequality uses \(\mathcal M_0(E^r)=m(r-1)\).

Put
\[
 h=X^{-1/4},\qquad q=\lfloor X^{1/2}\rfloor,\qquad
 J=[X,(1+h)X],\qquad
 \ell=\int_J\frac{dt}{t^2}=\frac{h}{(1+h)X}.
\]
On \(J\) take \(q\) layers equal to \(Ey\). Elsewhere outside
the \(I_i\) and \(J\) take no layers. This adds at most
\(q\ell=o(1)\) to the mass of any \(Z\), whereas the preceding
margin is at least \(1/r\). Thus the data are semistable for all
large \(X\), with the threshold independent of \(y\).

\smallskip
\noindent\emph{The height and the archimedean form.}
Let \(Q_0=(r-1)\mathbf{1}_{I}\) and
\(Q=Q_0+q\mathbf{1}_J\) be the total orders per label before and
after adding \(Ey\). All spaces have integral saturated bases
over \(\Z\). In particular \(H(Ey)=\log\|y\|_2\) and
\(H(E^r)=0\). The heights \(H(K_i)\) are fixed.
By Proposition~\ref{loc:base-change} (also \cite[Lemma~9.2]{ASH}
for these rational data), descend the
finite calculations to \(F=\Q\), with one label. Denote the
resulting saturated volume by \(\mathfrak d_p\). Formula
\eqref{loc:invariant} gives the same gain
\(\mathfrak d_p-C_p^0(Q)/r\) at every \(v\mid p\), since the
different over \(\Q_p\) is now trivial. The local degree weights \(n_v\) over
\(p\) sum to \(1\). The average of the two identical height
contributions is \(\sum_i H(K_i)+q\ell\log\|y\|_2\).

Take singleton classes and envelope \(1\) on the \(I_i\), \(q\)
on \(J\) and zero elsewhere, on both labels. We claim that
the archimedean form is \(O_m(1)\). In reciprocal coordinates
the low intervals are \([i,i+1]\), so their terms are fixed.
The new interval has length \(\ell\) and right endpoint
\(b=1/X\). For \(g(x)=x\log x\) the diagonal expression uses
\[
 g(b)-g(b-\ell)-g(\ell)
     =\ell\log(b/\ell)+(b-\ell)\log\bigl(b/(b-\ell)\bigr)
     \ll \ell\log(2/h).
\]
The two new pieces have conjugate labels, so their mutual
kernel \(1/(x+x')\) is \(O(X)\). All kernels between new and
old pieces are bounded. The corresponding coefficients from
the centered orders are bounded by a constant times the product
of the two envelope values. Consequently the new terms have
absolute sum
\[
         O_m\bigl(q^2\ell\log(2/h)+q^2X\ell^2+q\ell\bigr)=o(1).
\]
Theorem~\ref{thm:main} now yields
\begin{equation}\label{app:global}
     \sum_p\left(\mathfrak d_p-\frac1r C_p^0(Q)\right)
              \le q\ell\log\|y\|_2+O_m(1).
\end{equation}

\smallskip
\noindent\emph{A prime dividing one of the forms.}
At \(p\) normalize \(\nu_p(p)=\log p\) and work in
\(A_{\mathrm{inf}}\) with the evaluations
\(\theta_k=\theta\varphi^k\) and parameters \(\xi_k\)
of Section~\ref{loc:section}. Use the base band \([X,pX)\).
This change from \([1,p)\) preserves the integrals by
\cite[Lemma 6.18]{ASH}. Indeed, passing from \(u\) to \(p^j u\)
transports inputs by \(\varphi^j\), which gives the same
evaluations at indices \(k-j\) and multiplies the discounted
pivots by \(p^j\), canceling the change in the measure.
In this ring
\begin{equation}\label{app:contact}
   p^{-k}\nu_p(\theta_k(\xi_l))=p^{-\max(k,l)}\log p
                    \qquad(k\ne l)
\end{equation}
by \cite[\S 2.2]{ASH}. We may compute the local volume by
requesting the low layers first. Every pivot is nonnegative
since the rows are integral and there are no shifts.

Let \(\mathcal B\) consist of the primes in the union of
\([jX,j(1+h)X]\) for \(1\le j\le m+1\). Counting integers gives
\begin{equation}\label{app:endpoints}
        \sum_{p\in\mathcal B}\log p \ll_m X^{3/4}\log X .
\end{equation}
For \(p\mid A_i\) with \(p\notin\mathcal B\), every \(t\in J\)
satisfies \(t/p\in I_i\). Hence the high line at index \(0\)
is paired with the hyperplane \(K_i\) at index \(-1\).
Suppose also that \(p\mid L_i(y)\). On the kernel of the low
requests, each column \(c\in A_{\mathrm{inf}}^r\) satisfies
\[
                    yc\in(\xi_{-1},p).
\]
Indeed choose an integral row \(z\) with \(L_i(z)=L_i(y)/p\),
which exists since \(L_i\) has a coefficient \(1\).
Then \(y-pz\) belongs to \(K_i\cap\Z^r\), whose basis rows have
already been imposed modulo \(\xi_{-1}\).

By \eqref{app:contact}, \(\theta_{-1}(\xi_0)\) has valuation
\((\log p)/p\). Its \(p\)-th power divides \(p\) in
\(\OO_{\C_p}=A_{\mathrm{inf}}/(\xi_{-1})\). Since \(q\le p\),
\[
            p\in(\xi_{-1},\xi_0^p)
                     \subseteq(\xi_{-1},\xi_0^q),\qquad
            yc=\xi_{-1}u+\xi_0^q v
\]
for some \(u,v\in A_{\mathrm{inf}}\). At layer \(j<q\) of \(y\)
we already have \(yc\in(\xi_0^j)\). The element
\(\theta_0(\xi_{-1})\) is nonzero, so multiplication by
\(\xi_{-1}\) is injective modulo \(\xi_0\).
Reducing and canceling \(\xi_0\) successively gives
\(u\in(\xi_0^j)\). It follows that the layer value
\(\theta_0(yc/\xi_0^j)\) is divisible by \(\theta_0(\xi_{-1})\),
of valuation \(\log p\) by \eqref{app:contact}. This contribution
has discount \(1\). After summing all \(q\) layers and integrating
on \(J\) we obtain \(\mathfrak d_p\ge q\ell\log p\).
The \(A_i\) are squarefree and pairwise coprime. By
\eqref{app:endpoints} and nonnegativity at every prime,
\begin{equation}\label{app:lower}
   \sum_p\mathfrak d_p
      \ge q\ell\left(\sum_i\log\gcd(A_i,L_i(y))
                                -O_m(X^{3/4}\log X)\right).
\end{equation}

\smallskip
\noindent\emph{The scalar subtraction.}
Two frequencies in \(J\) cannot differ by a nontrivial power of
\(p\), and \(\sum_p C_p^0(Q_0)=O_m(1)\) since only \(p\le m+1\)
can pair two low frequencies. Each remaining pair consists of
\(t\in J\) and \(t/p^a\) for \(a\ge1\). Its contact in our
base band is \(\log p\) by \eqref{app:contact}. Counting each
pair once gives
\[
 C_p^0(Q)-C_p^0(Q_0)
    = q(r-1)\log p\sum_{a\ge1}
          \int_J\mathbf{1}_I(t/p^a)\,\frac{dt}{t^2}.
\]
For \(a=1\) and \(p\notin\mathcal B\) the integral is
\(\ell\,\mathbf{1}_{p\mid D}\). For \(a\ge2\) we need
\(X\le p^a\le(m+1)(1+h)X\), so \(p\ll_m\sqrt X\), with
\(O_m(1)\) possible exponents for each \(p\). The sum of their
logarithmic weights is \(O_m(\sqrt X\log X)\). Thus
\[
 \sum_p C_p^0(Q)
       =q\ell(r-1)\bigl(\log D+O_m(X^{3/4}\log X)\bigr)+O_m(1).
\]
Combine this with \eqref{app:global} and \eqref{app:lower},
and use \((q\ell)^{-1}\ll X^{3/4}\). This proves
\eqref{app:gcd-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:primes}]
Take a nonzero \(c\in\Z^m\) with \(\sum_i c_iA_i=0\).
Set \(x=(c_1A_1,\ldots,c_rA_r)\), which is nonzero, and write
\(x=g y\) with \(g>0\) integral and \(y\) primitive.
Every \(A_i\) divides \(g L_i(y)\), including \(i=m\) by the
relation. As the \(A_i\) are pairwise coprime,
\[
         \prod_{i=1}^m\frac{A_i}{\gcd(A_i,L_i(y))}\ \mid\ g .
\]
Hence Proposition~\ref{app:gcd} implies
\[
    \frac1r\log D
       \le \log g+\log\|y\|_2+O_m(X^{3/4}\log X)
       \le \log\|c\|_\infty+\max_i\log A_i+O_m(X^{3/4}\log X).
\]
The prime number theorem gives \(\log A_i=X+o(X)\) for each
\(i\). Since \(m=r+1\), this bounds the logarithm of the first
successive minimum below by \(X/r-o(X)\).

The normal \(A=(A_1,\ldots,A_m)\) is primitive. Its relation
lattice in \(A^\perp\) has Euclidean covolume \(\|A\|_2\).
Indeed a basis of the lattice, together with an integral vector
having scalar product \(1\) with \(A\), forms a basis of \(\Z^m\).
The height of this last vector above \(A^\perp\) is \(1/\|A\|_2\).
The section of the unit cube \([-1,1]^m\) by \(A^\perp\)
contains the Euclidean unit ball in that hyperplane and lies
in the ball of radius \(\sqrt m\). By Minkowski's second theorem
the successive minima for the maximum norm satisfy
\[
        \sum_{j=1}^r\log\lambda_j
                   =\log\|A\|_2+O_m(1)=X+o(X).
\]
Subtracting the lower bounds for the first \(r-1\) terms gives
\(\log\lambda_r\le X/r+o(X)\), proving the assertion for all
\(r\) minima. Each estimate applies to the given real \(X\).
\end{proof}

\section*{Acknowledgment}
OpenAI Codex was used to develop the arguments, check the calculations
and references, and draft the manuscript. The proofs in this paper
have not been formalized. The spectral height results used from
\cite{ASH} are outside the scope of the accompanying
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/docs/385.md}{Lean release}.


\begin{thebibliography}{99}
\setlength{\itemsep}{5pt plus 1pt minus 1pt}
\bibitem{Chardin}
M.~Chardin,
\href{https://www.numdam.org/item/BSMF_1989__117_3_305_0/}{Une majoration de la fonction de Hilbert et ses cons\'equences pour l'interpolation alg\'ebrique},
\emph{Bull. Soc. Math. France} \textbf{117} (1989), 305--318.

\bibitem{CP}
M.~Chardin and P.~Philippon,
\href{https://webusers.imj-prg.fr/~marc.chardin/publications/textes/11.RI.pdf}{R\'egularit\'e et interpolation},
\emph{J. Algebraic Geom.} \textbf{8} (1999), 471--481.
\href{https://webusers.imj-prg.fr/~marc.chardin/publications/textes/11.Err.pdf}{Erratum},
\emph{ibid.} \textbf{11} (2002), 599--600.

\bibitem{DKS}
C.~D'Andrea, T.~Krick and M.~Sombra,
\href{https://doi.org/10.24033/asens.2196}{Heights of varieties in multiprojective spaces and arithmetic Nullstellens\"atze},
\emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4) \textbf{46} (2013), 549--627.

\bibitem{EF}
J.-H.~Evertse and R.~G.~Ferretti,
\href{https://doi.org/10.4007/annals.2013.177.2.4}{A further improvement of the quantitative Subspace Theorem},
\emph{Ann. of Math.} (2) \textbf{177} (2013), 513--590.

\bibitem{FW}
G.~Faltings and G.~W\"ustholz,
\href{https://doi.org/10.1007/BF01231559}{Diophantine approximations on projective spaces},
\emph{Invent. Math.} \textbf{116} (1994), 109--138.

\bibitem{MassoldII}
H.~Massold,
\href{https://arxiv.org/abs/0711.1667v2}{Diophantine approximation of non-algebraic points on varieties II. Explicit estimates for arithmetic Hilbert functions},
arXiv:0711.1667v2.

\bibitem{MassoldIII}
H.~Massold,
\href{https://arxiv.org/abs/0711.3645v1}{Diophantine approximation on varieties III. Approximation of non-algebraic points by algebraic points},
arXiv:0711.3645v1.

\bibitem{ASH}
OpenAI,
\upstream{Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026}{Absolute spectral height inequalities on the projective line},
preprint, 14 December 2026, commit
\href{https://github.com/openai/math/commit/d8a83e95f2784780115951f4e26343f0de305676}{\texttt{d8a83e95f2}}.

\bibitem{EMW}
OpenAI,
\upstream{The-Erdos-Mollin-Walsh-conjecture-and-gaps-in-powerful-progressions-December-14-2026}{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions},
preprint, 14 December 2026, same commit.
\end{thebibliography}
\end{document}